\documentclass[11pt,a4paper]{article}
\newcommand{\qexp}{\max\bigl\{1-2\alpha,\tfrac{1-\alpha}2\bigr\}} 

\newcommand{\amid}{\tfrac13}     

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[margin=2.4cm,top=2.1cm,bottom=2.1cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,enumitem,xcolor,multicol}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\hypersetup{pdftitle={Exact Range Longest Increasing Subsequence Queries under Point Assignments: Conditionally Optimal Exponents},pdfkeywords={longest increasing subsequence, LIS, dynamic data structures, range queries, online matrix-vector conjecture, conditional lower bounds, Lean 4},pdfauthor={Joshua Andersson}}
\usepackage[nameinlink,capitalise]{cleveref}
\newcommand{\tO}{\widetilde{O}}
\newcommand{\LIS}{\operatorname{LIS}}
\newcommand{\Lg}{L}              
\newcommand{\lean}[1]{\texttt{\detokenize{#1}}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{enumi}{part}{parts}
\Crefname{enumi}{Part}{Parts}
\newcommand{\op}[1]{\textnormal{\textsc{#1}}}      

\newenvironment{procedure}[1]{\par\medskip\noindent\begin{minipage}{\linewidth}\hrule height0.6pt\smallskip
  \noindent #1\par\smallskip\hrule\smallskip\small\begin{enumerate}[label=\footnotesize\arabic*,leftmargin=2.1em,itemsep=1.5pt,topsep=0pt,parsep=0pt]}
  {\end{enumerate}\smallskip\hrule height0.6pt\end{minipage}\par\medskip}
\newcommand{\pl}[2]{\item\hspace*{#1em}\parbox[t]{\dimexpr\linewidth-#1em\relax}{\raggedright #2\strut}}
\newcommand{\ch}{\operatorname{ch}}                 
\newcommand{\cs}{c^{*}}                             
\newcommand{\Gm}{\Gamma}
\newcommand{\up}{^{+}}                              
\newcommand{\dn}{^{-}}                              
\newcommand{\polylog}{\log^{O(1)}}
\newcommand{\lle}{\lesssim}                         
\newcommand{\fl}{\mathsf A}                         
\newcommand{\sleg}{\mathsf C}                       
\newcommand{\Pat}{\mathcal A}                       
\newcommand{\Xs}{\mathcal X}                        
\newcommand{\Zs}{\mathcal Z}                        
\newcommand{\Is}{\mathcal I}                        
\newcommand{\fx}{\underline x}                      
\newcommand{\osc}{\operatorname{osc}}               
\newcommand{\slk}{\operatorname{sl}}                
\newcommand{\wit}{\operatorname{wit}}               
\newcommand{\con}{\operatorname{con}}               
\newcommand{\dv}{\theta}                            
\makeatletter
\newcommand{\cpdef}[2]{\expandafter\gdef\csname cp@#1\endcsname{#2}}
\newcommand{\cpn}[1]{\@ifundefined{cp@#1}{\textbf{??}\@latex@warning{Companion number `#1' undefined}}{\csname cp@#1\endcsname}}
\newcommand{\cp}[1]{\cite[\cpn{#1}]{AnderssonWhole26}}
\makeatother
\cpdef{cor:line}{Theorem~1.3}
\cpdef{thm:main}{Theorem~1.4}
\cpdef{thm:cube}{Theorem~1.1}
\cpdef{sec:two}{Section~1.4}
\cpdef{def:transfer}{Definition~2.1}
\cpdef{lem:transfer}{Lemma~2.2}
\cpdef{lem:winners}{Lemma~2.3}
\cpdef{lem:interval}{Lemma~2.4}
\cpdef{lem:switch}{Lemma~2.5}
\cpdef{part:whole}{Part~I}
\cpdef{lem:cut-split}{Lemma~3.1}
\cpdef{lem:cut-monge}{Lemma~3.3}
\cpdef{lem:one-point}{Lemma~3.4}
\cpdef{sec:cube-windows}{Section~5}
\cpdef{sec:repair}{Section~7.1}
\cpdef{sec:legs}{Section~8}
\cpdef{lem:static-scores}{Lemma~8.1}
\cpdef{lem:strip}{Lemma~8.2}
\cpdef{lem:strip-selector}{Lemma~8.4}
\cpdef{lem:layer}{Lemma~8.6}
\cpdef{app:strip}{Appendix~B}
\cpdef{app:static}{Appendix~C}

\crefname{appendix}{Appendix}{Appendices}
\AtBeginDocument{\abovedisplayskip=8pt plus 2pt minus 4pt \belowdisplayskip=\abovedisplayskip}
\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{2ex \@plus .5ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother
\title{Exact Range Longest Increasing Subsequence Queries\\ under Point Assignments: Conditionally Optimal Exponents}
\author{Joshua Andersson\\
\normalsize Master's student, Chalmers University of Technology, Gothenburg, Sweden\\
\normalsize ORCID: \href{https://orcid.org/0009-0001-6927-7740}{0009-0001-6927-7740}}
\date{December 2026}
\let\oldthebibliography\thebibliography
\renewcommand\thebibliography[1]{\oldthebibliography{#1}\setlength{\itemsep}{0pt plus 1pt}\setlength{\parsep}{0pt}}
\makeatletter
\renewcommand\l@section[2]{\@dottedtocline{1}{0em}{1.6em}{#1}{#2}}
\newcommand\shortcontents{\par\bigskip{\footnotesize\setlength{\columnsep}{2.2em}\setlength{\premulticols}{12\baselineskip}\begin{multicols}{2}[{{\normalsize\noindent\textbf{Contents}}}]\@starttoc{toc}\end{multicols}}}
\makeatother
\begin{document}
\maketitle
\begin{abstract}
In the dynamic range LIS problem we maintain an array of $n$ integers. An assignment sets one position to a new value. A query asks for the exact length of a longest increasing subsequence (LIS, strictly increasing) of a subarray. For all fixed $0<\alpha<1$ and $\varepsilon>0$ we give a randomised structure with $O(n^\alpha)$ amortised time for an assignment and $O(n^{\beta+\varepsilon})$ time for a query, where $\beta=\qexp$. In particular, an assignment takes $O(n^{1/3})$ amortised time and a query $O(n^{1/3+\varepsilon})$ time. We need the factor $n^\varepsilon$ only for $\alpha\le\frac13$: for every fixed $\alpha>\frac13$ it can be replaced by a power of $\log n$. If the online matrix--vector multiplication (OMv) conjecture holds, no structure of this kind with polynomial preprocessing has smaller exponents. So, under this conjecture and up to $\varepsilon$, our result settles the trade-off between the exponents of assignments and range-LIS queries. Preprocessing takes $O(n^{1+\varepsilon})$ time and space and is not included in the bounds for the operations.

Long answers very likely pass through points of random antichains, and short answers have few possible values. So a query is a maximum over few candidates. We bring their old scores up to date for a whole ordered list of questions at once: their longest paths are ordered, so a change since the last save is constant on long parts of the list. The structure uses itself for smaller parts, to a depth of $O(1/\varepsilon)$. All parts are saved at the same dates; a part worn out earlier is replaced by a much simpler structure, and its own changes pay for this.

The structure is Monte Carlo: with high probability all answers are right, for polynomially many operations (number fixed in advance) and adversaries that see only the answers. The structure does not certify its answers. The bounds for time and space hold for every outcome of the random bits. They concern growth only; hidden factors are huge.
The main theorems are proved in Lean, about programs that follow this proof and count their own steps; that they count them honestly was checked only by AI systems. AI systems, directed by the author, produced the result and the proofs; no human has reviewed them.
\end{abstract}
\section{Introduction}\label{sec:intro}
A \emph{longest increasing subsequence} (LIS) of a sequence of integers is a longest subsequence whose values strictly increase. For a fixed array of $n$ integers its length is found in $O(n\log n)$ time. We study an array $A[1..n]$ that changes, and we ask for the LIS of its subarrays. There are two operations.
\begin{itemize}[nosep]
\item An \emph{assignment} $A[h]:=y$ sets one position to an integer $y$.
\item A \emph{query} $(l,r)$ with $1\le l\le r\le n$ asks for $\LIS(A[l..r])$, the length of a longest strictly increasing subsequence of $A[l],\dots,A[r]$.
\end{itemize}
Values may repeat, and every answer must be exact. For example, let $A=(4,2,7,4,5,9,3,6,8)$. The query $(3,8)$ is about the numbers $7,4,5,9,3,6$, and the answer is $3$, because of $4,5,6$. After the assignment $A[4]:=9$ the answer to the same query is $2$.

There are two simple solutions. We can store only the array and compute every answer from scratch. Then an assignment is free, but a query takes about $n$ steps. Or we build a static index for all queries anew after every assignment~\cite{Tiskin,KS21}. Then a query is fast, but an assignment takes about $n$ steps. The question is how fast both operations can be at the same time. \Cref{tab:history} lists what we know of.

\begin{table}[t]\centering
\small\setlength{\tabcolsep}{3pt}\begin{tabular}{@{}llll@{}}\toprule
 & Assignment & Query & Remarks\\\midrule
array only & $O(1)$ & $\tO(n)$ & deterministic\\
rebuilt index~\cite{Tiskin,KS21} & $\tO(n)$ & $\polylog n$ & deterministic\\
Andersson~\cite{Andersson26}, $0\le\xi\le\frac34$ & $\tO(n^{1-\xi/3})$ & $\tO(n^{\xi})$ & rand., expected amortised\\
Entropy World~\cite{EntropyWorld26} & $O(n^{2/3}\log^{16}n)$ & $O(n^{2/3}\log^{16}n)$ & rand., amortised\\
companion~\cite{AnderssonWhole26}, $0\le\alpha\le1$ & $n^{\alpha+o(1)}$ & $n^{1-\alpha+o(1)}$ & deterministic, worst-case\\
\textbf{this paper, \cref{thm:main}}, $0<\alpha<1$ & $O(n^\alpha)$ & $O(n^{\beta(\alpha)+\varepsilon})$ & rand., amortised\\
\textbf{\cref{thm:above-third}}, $n^{1/3+\varepsilon}\le S\le n$ & $\tO(S)$ & $\tO(\sqrt{n/S})$ & rand., amortised\\\midrule
OMv bound~\cite{Andersson26} & $n^{\alpha}$ & $n^{b}$ & $2\alpha+b\ge1$ and $\alpha+2b\ge1$\\\bottomrule
\end{tabular}
\caption{Exact range-LIS under assignments, with $\beta(\alpha)=\qexp$. $\tO$ hides factors polylogarithmic in $n$, for values polynomial in $n$. The words ``amortised'' and ``worst-case'' refer to assignments; the query times are worst-case bounds. The amortised bounds do not include the preprocessing. In our structures all answers are correct with high probability over a polynomial horizon fixed in advance, against adversaries that see only answers. No human has reviewed the proofs of the companion paper and of this paper yet. The last row assumes OMv and polynomial preprocessing. It covers the Monte Carlo guarantees of \cref{thm:main} even for $B=1$ (\cref{rem:omv}).}\label{tab:history}
\end{table}

\subsection{The result}\label{sec:result}
Time is counted on a word RAM; the paragraph ``Model'' in \cref{sec:prelim} gives the details. For $0\le\alpha\le1$ let
\begin{equation}\label{eq:beta}
\beta(\alpha)=\qexp .
\end{equation}
The first term is the larger one for $\alpha<\amid$, and the second one for $\alpha>\amid$. At $\alpha=\amid$ both are $\frac13$.

\begin{theorem}[Ranges]\label{thm:main}
Let $0<\alpha<1$ and $\varepsilon>0$ be real numbers and $B\ge1$. The constants in $O(\cdot)$ below depend on $\alpha$, $\varepsilon$ and $B$ only. There is a randomised structure for arrays of $n\ge2$ integers with the operations ``assign an integer to a position'' and ``report $\LIS(A[l..r])$''. It only compares and copies the values. It draws $\polylog n$ random bits once, in preprocessing.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{main:right} Consider any initial array, any adversary that chooses every operation from the answers reported so far, and any number $t\le n^B$ of operations. With probability at least $1-n^{-B}$ all answers are right.
\item\label{main:time} For \emph{every} outcome of the random bits, preprocessing takes $O(n^{1+\varepsilon})$ time and the space is never more than $O(n^{1+\varepsilon})$ words. Every single query takes $O(n^{\beta(\alpha)+\varepsilon})$ time. For every $t$ the first $t$ assignments take $O(t\,n^\alpha)$ time together.
\end{enumerate}
\end{theorem}

\begin{corollary}[Equal exponents]\label{cor:third}
For every $\varepsilon>0$ there is such a structure with $O(n^{1/3+\varepsilon})$ time for a query and $O(t\,n^{1/3})$ time for the first $t$ assignments together.
\end{corollary}
\begin{proof}
This is \cref{thm:main} with $\alpha=\frac13$.
\end{proof}

\paragraph{The exponents are settled if OMv holds.} Under the OMv conjecture no structure of this kind with polynomial preprocessing has exponents below the curve $\beta$ (\cref{rem:omv}). Together with \cref{thm:main} this determines, up to $\varepsilon$, which pairs of exponents are possible for exact range-LIS under assignments. It leaves open whether the curve can be attained deterministically or with worst-case bounds for assignments, and whether the factor $n^\varepsilon$ is needed for $\alpha\le\frac13$.

\begin{figure}[t]\centering
\begin{tikzpicture}[>=stealth,font=\small,x=6.2cm,y=6.2cm]
\fill[red!13] (0,0)--(0,1)--(.3333,.3333)--(1,0)--cycle;
\draw[->] (0,0)--(1.08,0) node[right] {$\alpha$, assignment};
\draw[->] (0,0)--(0,1.08) node[above] {query};
\foreach \t/\l in {0.3333/{\frac13},0.5/{\frac12},1/1} {\draw (\t,0)--+(0,-.018) node[below] {$\l$}; \draw (0,\t)--+(-.018,0) node[left] {$\l$};}
\draw[densely dashed] (0,1)--(1,0) node[pos=.36,sloped,above=-1pt,font=\footnotesize] {companion paper};
\draw[gray,line width=.8pt] (1,0)--(.75,.75) node[right=2pt,font=\footnotesize,inner sep=1pt] {\cite{Andersson26}};
\filldraw[gray] (.6667,.6667) circle (1.7pt) node[above=3pt,font=\footnotesize,inner sep=1pt] {\cite{EntropyWorld26}};
\draw[line width=1.1pt] (0,1)--(.3333,.3333)--(1,0) node[pos=.6,sloped,above=-1.5pt,font=\footnotesize] {this paper};
\filldraw (.3333,.3333) circle (1.7pt) node[above right=0pt,font=\footnotesize,inner sep=2pt] {$(\frac13,\frac13)$};
\filldraw (.5,.25) circle (1.4pt) node[above right=-1pt,font=\footnotesize,inner sep=1.5pt] {$(\frac12,\frac14)$};
\node[red!60!black,align=center] at (.36,.12) {\textbf{impossible}\\[-1pt]{\footnotesize if the OMv conjecture holds}};
\end{tikzpicture}
\caption{The solid line is $\beta(\alpha)$ from~\eqref{eq:beta}, the exponent of a query in \cref{thm:main}, up to $\varepsilon$. If the OMv conjecture holds, no structure with polynomial preprocessing reaches the red area below it (\cref{rem:omv}). For fixed $\alpha>\frac13$ we lose only powers of $\log n$ (\cref{thm:above-third}). The dashed line gives the deterministic exponents of the companion paper up to $o(1)$. The grey marks are two earlier results of \cref{tab:history}.}\label{fig:curve}
\end{figure}

\Cref{fig:curve} shows the pairs of exponents. If $S\ge\sqrt n$ is the time for an assignment, a much simpler structure is enough, and only powers of $\log n$ are lost. \Cref{sec:one-level} proves this first. It is also the best introduction to the general case.

\begin{theorem}[One level]\label{thm:one-level}
Let $B\ge1$. There is a number $\kappa$ that depends on $B$ only, such that the following holds for all integers $n\ge2$ and $S$ with $\sqrt n\le S\le n$. There is a randomised structure with the operations and with part~\ref{main:right} of \cref{thm:main}. For every outcome of the random bits, preprocessing time and space are $O(n\log^\kappa n)$, a query takes $O(\sqrt{n/S}\,\log^\kappa n)$ time, and for every $t$ the first $t$ assignments take $O(t\,S\log^\kappa n)$ time together. The constants in $O(\cdot)$ depend on $B$ only.
\end{theorem}

\paragraph{Only logarithms above one third.} The factor $n^\varepsilon$ in \cref{thm:main} is needed only for $\alpha\le\frac13$. For every fixed $\alpha>\frac13$ our structure loses only powers of $\log n$: the first $t$ assignments take $O(t\,n^\alpha\log^\kappa n)$ time together and a query takes $O(n^{(1-\alpha)/2}\log^\kappa n)$ time. More precisely, for every $\varepsilon>0$ the bounds of \cref{thm:one-level} hold for all $S$ with $n^{1/3+\varepsilon}\le S\le n$, with one $\kappa=\kappa_B/\varepsilon$, where $\kappa_B$ depends on $B$ only. This is \cref{thm:above-third}. It follows from \cref{thm:below}, which has explicit bounds for all $S$ with $n^{3c}\le S\le\sqrt n$, for any fixed $0<c\le\frac1{16}$.

\paragraph{What the theorem says, and what it does not say.}
\begin{itemize}[nosep]
\item \emph{The factor $n^\varepsilon$.} For fixed $\alpha>\frac13$ a power of $\log n$ is enough in its place, if assignments may lose it, too. Its exponent grows like $1/(\alpha-\frac13)$ when $\alpha$ tends to $\frac13$; for $\alpha\ge\frac12$ it depends on $B$ only (\cref{thm:one-level}). For $\alpha\le\frac13$ the structure uses itself to a depth of $O(1/\varepsilon)$, for fixed $\alpha$, and each level costs one more factor that is a fixed power of $\log n$. We do not claim a bound of the form $n^{1/3+o(1)}$.
\item \emph{One structure for one $\alpha$.} The exponents cannot be changed later, except by building everything again.
\item \emph{Where the $\varepsilon$ is.} An assignment has the exponent $\alpha$ without $\varepsilon$. This is possible because $\beta$ is continuous: we build the structure for a slightly smaller $\alpha$, and the whole loss is in the query.
\item \emph{Wrong answers.} The theorem is Monte Carlo: with a small probability an answer is wrong, and the structure does not certify its answers. An answer $0$ is always wrong, because every subarray of integers has an LIS of length at least $1$. It occurs if a computation was stopped or no candidate was found (\cref{sec:limits}). Other wrong answers look like right ones, unless one knows more about the array. The number $B$ is chosen in advance. The adversary sees the answers, but not the running times or the random bits.
\item \emph{Time and space hold in every case.} The bounds in part~\ref{main:time} do not depend on luck (\cref{sec:limits}). But assignments are amortised. A single one may move many elements of the sorted order, and large parts are built again at once. For one alone we claim nothing (\cref{sec:open}).
\item \emph{Growth only.} The constants are far too large for practice; the interest is theoretical.
\item \emph{Fixed positions.} In the theorem each position always holds an integer. \Cref{sec:indel} adds empty positions, and insertions and deletions of elements, which move all later ones (\cref{cor:lists}). The exponents are the same.
\end{itemize}

\paragraph{Comparison of exponents.}
The last row of \cref{tab:history} follows from~\cite[Theorems~1.3 and~1.4]{Andersson26}. For polynomial preprocessing, amortised assignments and worst-case range queries, the two inequalities say $b\ge\beta(\alpha)$. We assume the online Boolean matrix--vector multiplication (OMv) conjecture~\cite[Conjecture~1.1]{HKNS15} for uniform word RAMs with $\Theta(\log d)$-bit words. Given a $d\times d$ Boolean matrix, we must output its product with each of $d$ Boolean vectors before seeing the next. The conjecture excludes $O(d^{3-\delta})$ total time for any fixed $\delta>0$ with probability at least $2/3$ of getting all products right on each input. For this comparison we require one uniform range-LIS program for all $n$, with $\Theta(\log n)$-bit words on polynomially bounded values. The polynomial preprocessing bound includes computing this width from $n$.
\begin{remark}[Monte Carlo]\label{rem:omv}
Let preprocessing, the first $t$ assignments and each query cost $O(n^k)$, $O(tn^\alpha)$ and $O(n^b)$ on every draw ($k\ge2$ a fixed integer).
On each fixed stream of at most $n$ operations suppose all answers are right with probability at least $2/3$ ($B=1$ suffices for $n\ge3$).
If either inequality fails, take rationals $x>\alpha,y>b$ with $x+y+\min(x,y)<1$.
For OMv of dimension $d$ set $n=\lceil d^{1/k}\rceil$, $C=\lfloor n^x\rfloor$, $R=\lfloor n^y\rfloor$ and zero-pad to $C\times R$ blocks.
Each block gadget~\cite[Lemma~5.4 and Theorem~5.5]{Andersson26} uses $O(CR\min(C,R))=o(n)$ cells. Pad to $n$.
Per vector, at most $R$ assignments from the zero vector and $C$ row queries give each block product. Take rowwise ORs.
After each vector undo the logged writes as in~\cite[\S5.5]{Andersson26}, at constant cost per step. The input fixes each stream and $R+C\le n$.
By Chernoff and a union bound, majorities of $O(\log d)$ independent copies per block give all products correctly with probability $\ge2/3$.
With $O(d^2/(CR))$ blocks and $n^k=O(d)$, total time is $\tO(d^3(n^\alpha/C+n^b/R))$, truly subcubic.
Thus under OMv the exponents of \cref{thm:main} are optimal up to $\varepsilon$ for polynomial preprocessing.
\end{remark}

For insertions, deletions and range queries, Gawrychowski and Janczewski~\cite[Theorem~9]{GJ21lower} excluded $O(n^{1/3-\delta})$ amortised time for all three under OMv, for any fixed $\delta>0$.

\subsection{Related work}\label{sec:related}

\paragraph{Ranges under updates.} The question for both operations was treated in the first paper of the author~\cite{Andersson26} and by Entropy World~\cite{EntropyWorld26}. Both use a random sample of positions for long answers, and other methods for short ones. We also treat long and short answers in different ways, but we sample ranks and not positions. The structure for ranges in the companion paper~\cite{AnderssonWhole26} does not distinguish long and short answers, and it is deterministic. Its time for an assignment is a worst-case bound, and ours is not.

\paragraph{The whole array.} If only $\LIS(A[1..n])$ is wanted after every update, Kociumaka and Seddighin~\cite{KS21} gave the first exact algorithm with sublinear update time, $\tO(n^{2/3})$, with randomisation. Akiba~\cite{Akiba26dynamic} gave a deterministic one with worst-case update time $O(\sqrt n\log^2n)$, which is itself proved in Lean. These algorithms do not answer range queries. They also insert and delete elements. Our structure can do this, too (\cref{cor:lists}), but only with amortised bounds, while Akiba's bound holds for every single insertion and deletion. The companion paper~\cite[Theorem~1.1]{AnderssonWhole26} has a Monte Carlo structure for this problem with $\tO(n^{1/3})$ time for an assignment with its report. Here an assignment followed by a query for the whole array costs $O(n^{1/3+\varepsilon})$ amortised.

\paragraph{Approximation.} Approximate lengths can be maintained much faster~\cite{MS20,GJ21approx}. The structure of Gawrychowski and Janczewski~\cite{GJ21approx} takes polylogarithmic time for an insertion or deletion, for every constant relative error, and it also answers approximate \emph{range} queries, in $O(\log^2n)$ time.

\paragraph{Fixed arrays.} Range-LIS indexes for an array that does not change follow from the semi-local string comparison of Tiskin~\cite{Tiskin}. Further results are due to Karthik and Rahul~\cite{KR24}, Korogi~\cite{Korogi26}, di Gravina and Di Gregorio~\cite{dGdG26} and Akiba~\cite{Akiba26range}.

\paragraph{Where the ingredients come from.} The random ranks are those of Kociumaka and Seddighin~\cite{KS21}. They use that after few changes a longest subsequence still passes through the \emph{layers} of these ranks, and cut the sequence into parts between the layers. We use the points of a layer as pivots with scores to both sides, as in the companion paper. There a layer belongs to a window of values, and here to a set of pairs of a start and an end. The companion paper is also the source of the profiles that go from block to block, of the structures in \cref{sec:scores}, and of the idea to decide from optimal paths at two dates whether a difference is constant. \Cref{lem:hull} is a simpler form of this test, which needs constant changes only along the present paths, and \cref{lem:group-boxes} extends it to paths through pivots. That best rows are in order goes back to the totally monotone matrices of Aggarwal et al.~\cite{Aggarwal87}, the use of a random sample that, for each of polynomially many pairs, meets one fixed longest chain, to hitting sets as in~\cite{UllmanYannakakis91}, and keeping old versions of a search tree to Driscoll et al.~\cite{DSST89}. To build a part again after a number of changes, paid for by these changes, is a standard technique~\cite{Overmars83}, and so is a sorted file with gaps, as in \cref{lem:file}.

\subsection{How this paper was made}\label{sec:made}
The algorithm, the proofs, the formalisation and most of the text were produced by AI systems, directed by the author: Anthropic's Claude and OpenAI's Codex, which we used side by side. The search for related work was also done mostly by AI systems, last in December 2026. The proofs were reviewed by AI systems only, among them Google's Gemini. The main theorems are proved in Lean; \cref{sec:formal} says what this means and what is not covered.
I directed the work and have read the paper, but I have not checked the proofs. I take responsibility for its publication.

\subsection{How to read this paper}\label{sec:guide}
\Cref{sec:ideas} describes the whole proof without details and can be read on its own; \cref{sec:one-level} shows the method in its simplest case. \Crefrange{sec:prelim}{sec:one-level} are complete in themselves, except for the proofs of \cref{lem:static-scores,lem:general}, and end with the proof of \cref{thm:one-level}. \Crefrange{sec:lists}{sec:rows} are about lists of questions that are in order, and about maxima at two dates. They do not refer to the data structure. \Cref{sec:group,sec:calc} pass a list of questions through groups; \cref{thm:calc} is the central statement of the paper. \Cref{sec:low} treats short answers. \Cref{sec:units} puts the parts together and counts the time; \cref{tab:needed} there lists what each part supplies and what it costs. \Cref{sec:rates} has the queries and derives the exponents of \cref{thm:main}. The symbols are listed in \cref{app:symbols}.

Some lemmas are also in the companion paper~\cite{AnderssonWhole26}; we give their numbers in its version of December~2026. Only for the complete proofs of \cref{lem:static-scores,lem:general} does the reader need that paper.
\shortcontents

\section{The ideas}\label{sec:ideas}
This section can be read without the rest of the paper. We leave out constant and logarithmic factors.

\subsection{One level}\label{sec:idea-one}
\paragraph{A picture of the array.} We sort the elements by value and, for equal values, by decreasing position. We draw each element as a point: from left to right in this order, and at the \emph{height} of its position in the array (\cref{fig:example}). A \emph{chain} is a sequence of points that goes up and to the right. Its positions increase and its values strictly increase, so chains are the increasing subsequences. For a query $(l,r)$ we call $x=l-1$ the \emph{start} and $z=r$ the \emph{end}, and we write $T(x,z)$ for the length of a longest chain with heights in $\{x+1,\dots,z\}$. This is the answer. An assignment takes one point out of the picture and puts a point of the same height in at another place. We call each of these two steps an \emph{event}. The sorted order has free places, so that on average only few other points have to move.

One fact is behind everything that follows, the \emph{Monge property}: for $x\le x'\le z\le z'$,
\[ T(x,z')-T(x',z')\le T(x,z)-T(x',z). \]
A lower start has an advantage over a higher one, because it may use more points. This advantage never grows when the end moves up.

\begin{figure}[t]\centering
\begin{tikzpicture}[>=stealth]
\fill[gray!22] (0.28,0.9) rectangle (5.32,3.06);
\draw[gray] (0.28,0.144)--(0.28,3.492);
\draw[gray] (1.96,0.144)--(1.96,3.492);
\draw[gray] (3.64,0.144)--(3.64,3.492);
\draw[gray] (5.32,0.144)--(5.32,3.492);
\node[above,font=\small] at (1.12,3.492) {piece $1$};
\node[above,font=\small] at (2.8,3.492) {piece $2$};
\node[above,font=\small] at (4.48,3.492) {piece $3$};
\draw[thick] (1.68,1.44)--(2.8,1.8)--(3.36,2.88);
\fill (0.56,0.72) circle (1.7pt);
\fill (1.12,2.52) circle (1.7pt);
\fill (1.68,1.44) circle (1.7pt);
\fill (2.24,0.36) circle (1.7pt);
\fill (2.8,1.8) circle (1.7pt);
\fill (3.36,2.88) circle (1.7pt);
\fill (3.92,1.08) circle (1.7pt);
\fill (4.48,3.24) circle (1.7pt);
\fill (5.04,2.16) circle (1.7pt);
\node[font=\footnotesize] at (0,0.36) {$1$};
\node[font=\footnotesize] at (0,0.72) {$2$};
\node[font=\footnotesize] at (0,1.08) {$3$};
\node[font=\footnotesize] at (0,1.44) {$4$};
\node[font=\footnotesize] at (0,1.8) {$5$};
\node[font=\footnotesize] at (0,2.16) {$6$};
\node[font=\footnotesize] at (0,2.52) {$7$};
\node[font=\footnotesize] at (0,2.88) {$8$};
\node[font=\footnotesize] at (0,3.24) {$9$};
\node[rotate=90,font=\small] at (-0.448,1.8) {position $=$ height};
\node[font=\footnotesize] at (0.56,-0.126) {$2$};
\node[font=\footnotesize] at (1.12,-0.126) {$3$};
\node[font=\footnotesize] at (1.68,-0.126) {$4$};
\node[font=\footnotesize] at (2.24,-0.126) {$4$};
\node[font=\footnotesize] at (2.8,-0.126) {$5$};
\node[font=\footnotesize] at (3.36,-0.126) {$6$};
\node[font=\footnotesize] at (3.92,-0.126) {$7$};
\node[font=\footnotesize] at (4.48,-0.126) {$8$};
\node[font=\footnotesize] at (5.04,-0.126) {$9$};
\node[left,font=\small] at (0.168,-0.126) {value};
\node[anchor=west,inner sep=0pt] at (6.3,1.8) {\small\setlength{\tabcolsep}{3.6pt}\begin{tabular}{@{}lcccccccc@{}}\toprule
end $z$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$\\\midrule
after piece $1$ & $0$ & $0$ & $1$ & $1$ & $1$ & $1$ & $1$ & $1$\\
after piece $2$ & $0$ & $0$ & $1$ & $2$ & $2$ & $2$ & $3$ & $3$\\
after piece $3$ & $0$ & $1$ & $1$ & $2$ & $3$ & $3$ & $3$ & $4$\\
\bottomrule\end{tabular}};
\end{tikzpicture}
\caption{The array $A=(4,2,7,4,5,9,3,6,8)$, sorted by value and, for equal values, by decreasing position. Every element is drawn at the height of its position. The query $(3,8)$ asks for a longest chain in the grey strip, for example the one that is drawn, with the positions $4,5,8$ and the values $4,5,6$. Right: the profiles for the start $x=2$. The answer to the query is the last entry of the column $z=8$.}\label{fig:example}
\end{figure}

\paragraph{Rectangles.} Let $S$ be the time that we allow for an event. One event can alter the answers for half of all pairs $(x,z)$, so we cannot store the answers. We divide the set of all pairs into \emph{rectangles}, intervals of starts times intervals of ends. In a \emph{high} rectangle all scores $T(x,z)$ are large and almost equal; let $\Lambda$ be the largest one. In a \emph{low} rectangle all scores are small. Triangles with few points are left over and are treated like low rectangles. One event concerns only a few of these parts, and a query only one. Let first $S\ge\sqrt n$, and call scores below $S$ small.

\paragraph{Short answers.} In a low rectangle an event changes $T(x,z)$ by $1$ on a set of pairs that may be large. But all chains are short, and therefore this set is a union of about $S$ products of an interval of starts and an interval of ends. So we can keep the whole function $T$ in $S$ time for each event, and a query only reads it.

\paragraph{Long answers.} In a high rectangle we look only at the points above its lowest start and not above its highest end. We give each of them a \emph{rank}, the length of a longest chain of these points that ends there. The ranks go from $1$ to $\Lambda$. Along a chain the ranks increase. So points of the same rank form an \emph{antichain}: they go down and to the right. If a chain has almost $\Lambda$ points, then it has a point of almost every rank. So a \emph{random} rank hits this chain with a probability close to $1$. The points of a random rank are a \emph{layer}, and we call them \emph{pivots} (\cref{fig:layer}). There are at most $n$ points and $\Lambda$ ranks, so a typical layer has at most $n/\Lambda$ pivots. If a longest chain contains the pivot $p$, then
\[ T(x,z)=\bigl(\text{best way from the start $x$ to }p\bigr)+\bigl(\text{best way from }p\text{ to the end }z\bigr), \]
and no other pivot gives more than $T(x,z)$. So for each pivot we keep these two functions, its \emph{legs}. For $S\ge\sqrt n$ this takes $S$ time for each event.

\begin{figure}[t]\centering
\begin{tikzpicture}[>=stealth]
\draw[gray] (0,0) rectangle (9.635,4.838);
\draw[densely dashed] (0,0.649)--(9.635,0.649); \node[left,font=\small] at (-.05,0.649) {start $x$};
\draw[densely dashed] (0,4.307)--(9.635,4.307); \node[left,font=\small] at (-.05,4.307) {end $z$};
\draw[thick] (0.94,0.944)--(1.88,1.18)--(2.82,1.652)--(3.055,2.478)--(3.76,2.95)--(5.405,3.068);
\draw[thick,gray] (5.405,3.068)--(5.64,3.304)--(6.58,3.54)--(7.285,3.894)--(7.755,4.13)--(9.165,4.248);
\fill[gray!60] (0.235,0.59) circle (1.1pt);
\fill[gray!60] (0.47,0.236) circle (1.1pt);
\fill[gray!60] (0.705,1.416) circle (1.1pt);
\fill[gray!60] (0.94,0.944) circle (1.1pt);
\fill[gray!60] (1.175,0.354) circle (1.1pt);
\fill[gray!60] (1.41,0.826) circle (1.1pt);
\fill[gray!60] (1.645,2.124) circle (1.1pt);
\fill[gray!60] (1.88,1.18) circle (1.1pt);
\fill[gray!60] (2.115,0.472) circle (1.1pt);
\fill[gray!60] (2.35,0.708) circle (1.1pt);
\fill[gray!60] (2.585,0.118) circle (1.1pt);
\fill[gray!60] (2.82,1.652) circle (1.1pt);
\fill[gray!60] (3.055,2.478) circle (1.1pt);
\fill[gray!60] (3.29,1.062) circle (1.1pt);
\fill[gray!60] (3.525,1.298) circle (1.1pt);
\fill[gray!60] (3.76,2.95) circle (1.1pt);
\fill[gray!60] (3.995,1.77) circle (1.1pt);
\fill[gray!60] (4.23,2.714) circle (1.1pt);
\fill[gray!60] (4.465,2.36) circle (1.1pt);
\fill[gray!60] (4.7,1.888) circle (1.1pt);
\fill[gray!60] (5.17,3.776) circle (1.1pt);
\fill[gray!60] (5.64,3.304) circle (1.1pt);
\fill[gray!60] (6.11,4.012) circle (1.1pt);
\fill[gray!60] (6.345,1.534) circle (1.1pt);
\fill[gray!60] (6.58,3.54) circle (1.1pt);
\fill[gray!60] (7.285,3.894) circle (1.1pt);
\fill[gray!60] (7.52,3.186) circle (1.1pt);
\fill[gray!60] (7.755,4.13) circle (1.1pt);
\fill[gray!60] (7.99,3.658) circle (1.1pt);
\fill[gray!60] (8.225,4.366) circle (1.1pt);
\fill[gray!60] (8.695,4.602) circle (1.1pt);
\fill[gray!60] (8.93,4.72) circle (1.1pt);
\fill[gray!60] (9.165,4.248) circle (1.1pt);
\fill[gray!60] (9.4,4.484) circle (1.1pt);
\filldraw[fill=white,thick] (4.935,3.422) circle (2.2pt);
\filldraw[fill=white,thick] (5.405,3.068) circle (2.2pt);
\filldraw[fill=white,thick] (5.875,2.832) circle (2.2pt);
\filldraw[fill=white,thick] (6.815,2.596) circle (2.2pt);
\filldraw[fill=white,thick] (7.05,2.242) circle (2.2pt);
\filldraw[fill=white,thick] (8.46,2.006) circle (2.2pt);
\node[anchor=north west,font=\small,inner sep=3pt] at (5.405,3.068) {$p$};
\end{tikzpicture}
\caption{A layer: the $6$ points of rank $8$ (circles), in a rectangle with the lowest start $2$ and the highest end $38$. Only the points with heights in $\{3,\dots,38\}$ count for the ranks, and the ranks go up to $14$. Among the points between start and end the longest chain has length $11$. The one that is drawn goes through the pivot $p$: its first part belongs to the best way from $x$ to $p$, its second part (grey) to the best way from $p$ to $z$. Of the $14$ ranks, $13$ have a pivot that gives the right answer for this pair. One of these pivots is at the height of the start $x$ itself.}\label{fig:layer}
\end{figure}

\paragraph{Where $\frac{1-\alpha}2$ comes from.} A query has to find the best of the $n/\Lambda$ pivots of a layer. For legs that do not change, a search structure finds it at once. We call it a \emph{selector}. It can be built in $n/\Lambda+\Lambda$ time, and we build it again after every $\Lambda/S$ events. A query corrects the old selector: for a given start and end, each event since then has changed the sums of at most \emph{one} interval of the pivots for each leg, all by the same $\pm1$. The ends of these intervals cut the pivots into about $\Lambda/S$ parts. In each part the order of the sums is still the old one, so we ask the selector for the best pivot of each part and compare these. If there are fewer pivots than parts, we try all pivots. So a query takes at most
\[ \min\Bigl(\frac\Lambda S,\frac n\Lambda\Bigr)\le\sqrt{\frac\Lambda S\cdot\frac n\Lambda}=\sqrt{\frac nS} \]
time. For $S=n^\alpha$ this is $n^{(1-\alpha)/2}$. Here the case $S\ge\sqrt n$ ends (\cref{sec:one-level}).

\subsection{Below the square root: what is too expensive}\label{sec:idea-below}
Now let $S<\sqrt n$ and $R=n/S^2$. By the methods of \cref{sec:idea-one}, $S$ time for an event is enough for a part of the picture with $S^2$ points. So we cut the sorted order into $R$ \emph{pieces} with $S^2$ points each. Fix one start $x$. Behind each piece let the \emph{profile} of $x$ be the function that maps a height $z$ to the longest chain in the pieces so far with heights in $\{x+1,\dots,z\}$. A piece with the scores $T$ turns the profile $\omega$ in front of it into
\[ g(z)=\max_{x\le s\le z}\bigl(\omega(s)+T(s,z)\bigr), \]
where $s$ is the height that the chain has reached at the cut. If one point appears, the profile behind its piece grows by $1$ on an \emph{interval} of heights, which may be empty, and so it does behind every later piece, with another interval (\cref{fig:profile}).

\begin{figure}[t]\centering
\begin{tikzpicture}[>=stealth]
\draw[gray] (0.26,0.056)--(0.26,3.848);
\draw[gray] (2.86,0.056)--(2.86,3.848);
\draw[gray] (5.46,0.056)--(5.46,3.848);
\draw[gray] (8.06,0.056)--(8.06,3.848);
\draw[gray] (10.66,0.056)--(10.66,3.848);
\node[above,font=\small] at (1.56,3.848) {piece $1$};
\node[above,font=\small] at (4.16,3.848) {piece $2$};
\node[above,font=\small] at (6.76,3.848) {piece $3$};
\node[above,font=\small] at (9.36,3.848) {piece $4$};
\draw[densely dashed] (0.26,0.647)--(10.66,0.647); \node[left,font=\small] at (0.208,0.647) {start $x$};
\node[rotate=90,font=\small] at (-0.052,2.22) {height};
\draw[gray!80] (2.08,1.48)--(4.68,1.665)--(5.72,2.035)--(7.8,2.405)--(8.84,2.59)--(9.88,3.33)--(10.4,3.7);
\draw[gray!70] (0.52,0.185) circle (1.3pt);
\fill[gray!70] (1.04,2.22) circle (1.4pt);
\draw[gray!70] (1.56,0.37) circle (1.3pt);
\fill[gray!70] (2.08,1.48) circle (1.4pt);
\fill[gray!70] (2.6,0.925) circle (1.4pt);
\fill[gray!70] (3.12,0.74) circle (1.4pt);
\fill[gray!70] (3.64,2.775) circle (1.4pt);
\draw[gray!70] (4.16,0.555) circle (1.3pt);
\fill[gray!70] (5.2,2.96) circle (1.4pt);
\fill[gray!70] (5.72,2.035) circle (1.4pt);
\fill[gray!70] (6.24,1.295) circle (1.4pt);
\fill[gray!70] (6.76,3.145) circle (1.4pt);
\fill[gray!70] (7.28,3.515) circle (1.4pt);
\fill[gray!70] (7.8,2.405) circle (1.4pt);
\fill[gray!70] (8.32,1.11) circle (1.4pt);
\fill[gray!70] (8.84,2.59) circle (1.4pt);
\fill[gray!70] (9.36,1.85) circle (1.4pt);
\fill[gray!70] (9.88,3.33) circle (1.4pt);
\fill[gray!70] (10.4,3.7) circle (1.4pt);
\node[draw,circle,inner sep=1.6pt,thick,fill=white] at (4.68,1.665) {}; \node[font=\small,anchor=south east,inner sep=1pt] at (4.73,1.785) {new point};
\draw[line width=2.6pt] (5.46,1.6)--(5.46,2.655);
\draw[line width=2.6pt] (8.06,1.97)--(8.06,3.025);
\draw[line width=2.6pt] (10.66,2.34)--(10.66,3.765);
\draw[->,thick] (4.8,1.715)--(5.36,2.127);
\draw[->,thick] (5.56,2.127) to[bend left=12] (7.96,2.498);
\draw[->,thick] (8.16,2.498) to[bend left=12] (10.56,3.052);
\end{tikzpicture}
\caption{A point appears in piece $2$. The thick bars are the heights at which the profile for the start $x$ grows by $1$. They form one interval at every cut. Points at or below the start (hollow) do not count. The grey line is a longest chain after the event.}\label{fig:profile}
\end{figure}

The leg of a pivot is a profile that begins at the pivot. So to keep all legs of a layer up to date, each event costs one repair for each pivot in each piece. Let us see what this means for $S=R=n^{1/3}$. There can be about $S$ pivots, since already their number may not be larger than the time for an event. They go through $R=S$ pieces, and one event costs $S^2$. We can afford this only once in $S$ events. For low scores it is worse: there are up to $n$ starts and no pivots. So the scores that we store are out of date, and \emph{a question must correct them for the events since then}. All that follows is about doing this quickly.

\subsection{Four ideas}\label{sec:idea-four}
\paragraph{First idea: ask in order, and pay for a change only once.} We never ask one question alone. A list of questions $(x_1,z_1),(x_2,z_2),\dots$ is \emph{ordered} if neither the starts nor the ends decrease. The pairs where an event changes $T$ have a simple property: with two ordered pairs they contain the whole rectangle between them. So along an ordered list they are \emph{consecutive}. For example, take the ordered list $(0,4),(0,6),(2,7),(3,9),(4,9),(6,9)$ in \cref{fig:example}. The answers are $2,4,3,4,3,3$. When the point of height $5$ disappears, they become $2,3,2,3,3,3$, and exactly the second, third and fourth one have changed. After $k$ events the difference between new and old answers has at most $2k$ jumps along the list, however long the list is. So we test whole blocks of the list. If the test certifies that the difference is constant on a block, one number is enough for all its questions. Otherwise we halve the block. At each depth only about $k$ blocks fail, and only for them we have to send something through all pieces. The time is the length of the list \emph{plus} the price for about $k$ questions, and not the product (\cref{lem:compress}).

We need a test that can certify that a difference between two dates is constant on a rectangle of pairs, without computing it everywhere. It may fail although the difference is constant, but not too often. Take the first and the last corner of the rectangle and their best paths at the \emph{present} date, that is, the heights where a longest chain crosses the cuts. The best paths for all other pairs can be chosen between these two. We go from cut to cut. If the change of the profiles is constant between the two paths at one cut, and the change of $T$ in the next piece is constant there, too, then behind the piece the difference is this constant plus a correction: the old maximum over the strip minus the old maximum over everything. If the correction is $0$ at both corners, it is $0$ everywhere between them. If the old best paths of the corners avoid the strip, then the correction is monotone, and it is enough to compare its values at the two corners (\cref{lem:hull}). In all other cases some change is not constant on one of the strips, and this pays for the failure.

\paragraph{Second idea: borrow the old optimizer of a neighbour.} Many inputs go through the same layer. For each input $i$ we know, from the last time when everything was up to date, the old offer of each pivot and a search structure for the largest one, the \emph{old optimizer}. We want the new maxima for an ordered list of inputs. Best pivots are in order. So we answer the middle request first; for the others the new best pivot then lies between those of their solved neighbours. In this interval the changes are small, if we add them up over all requests of one depth, by the first idea. The difficulty is that the \emph{old} best pivot may lie outside of the interval. Then the old optimizer says only that nothing is better than a pivot that we may not use. Here is an example with three pivots $p_0,p_1,p_2$ and two different inputs.
\begin{center}\small
\begin{tabular}{@{}lccccccccl@{}}\toprule
 & \multicolumn{3}{c}{old offers} & \multicolumn{3}{c}{new offers} & \multicolumn{2}{c}{best pivot} & deficit\\
 & $p_0$ & $p_1$ & $p_2$ & $p_0$ & $p_1$ & $p_2$ & old & new &\\\midrule
input $1$ & $25$ & $20$ & $20$ & $20$ & $25$ & $25$ & $p_0$ & $p_1$ & $25-20=5$\\
input $2$ & $25$ & $20$ & $25$ & $20$ & $25$ & $30$ & $p_0$ & $p_2$ & $25-25=0$\\\bottomrule
\end{tabular}
\end{center}
If there are several best pivots, we take the first one. Between $p_1$ and $p_2$ all offers have grown by the same number $5$, so in the interval nothing has changed at all. Still, the old optimizer of input $1$ says nothing about $p_1$ and $p_2$ before we lower the offer of $p_0$ until it is less than theirs. This takes $6$ steps by one: after $5$ steps all three offers are equal, and $p_0$ is still the first one. The number $5$ is the \emph{deficit}: the old maximum minus the old offer of the pivot that is best now. If the deficit is $d$ and each of $\ell$ requests with input $1$ paid it, this would cost about $d\ell$.

Therefore we compare two intervals: the one between the new best pivots of the two solved neighbours, and the one between their old best pivots. The old best pivot of our request is in the second interval, because old best pivots are in order, too. If the two intervals meet, or if there is no solved neighbour on one side, the request uses its own optimizer. One can show that the deficits are then paid by changes. If all of the second interval lies to the left of the first one, the request \emph{borrows} the optimizer of its right neighbour, and if it lies to the right, that of its left neighbour. When this happens for the first time, the offers outside of the first interval are lowered until a pivot inside is best. The two halves of the list take over what has been lowered, and lower more where they need it. The price for this is then only the \emph{difference} of the deficits of the two neighbours, plus the change inside the interval. These differences telescope along the list. In the example, a request between two solved requests with input $1$ pays $5-5=0$, and only a request between input $1$ and input $2$ pays $5-0=5$. In total, all requests of one depth pay about as much as there are changes (\cref{lem:old-row}).

\paragraph{Third idea: few inputs for many starts.} In a low rectangle there are no pivots, and there may be about $n$ starts, too many for one profile each. But a small score has few possible values. Let $\mu$ be a height between all starts and all ends of the rectangle, and let $\dv(s)=T(s,\mu)$ for $s\le\mu$, and $\dv(s)=0$ above $\mu$. If $s<x$, then by the Monge property the advantage of the start $s$ over $x$ is at most $\dv(s)-\dv(x)$, for every end $z\ge\mu$. So we may compute the scores of $x$ as follows. We allow all starts $s$, from the lowest one of the rectangle on, but a start $s<x$ gets a \emph{handicap} of $\dv(s)-\dv(x)$. Then it never wins against $x$. A start $s>x$ needs no handicap, because it may use fewer points than $x$. The gain is that the handicaps depend on $x$ only through the number $\dv(x)$. So all starts together need only as many inputs as $\dv$ has values, and from one of them to the next the input changes by $1$ on one interval (\cref{lem:artificial}).

In \cref{fig:example} take $\mu=5$. For $s=0,\dots,5$ the numbers $\dv(s)$ are $3,3,2,2,1,0$. The starts $2$ and $3$ have the same input: the starts $0$ and $1$ have the handicap $1$, and all others have none. For the end $9$ the start $0$ reaches $T(0,9)=5$. With the handicap this is $4$, and $T(2,9)=T(3,9)=4$ is right.

\paragraph{Fourth idea: one common date.} The rectangles are made from the points that are present at some date, and after a number of events they have to be made again. A small part has to be replaced after about $S$ events, and a larger one can live longer. But if each part has its own dates, a comparison has to go through all of them. So we use \emph{one} old date for the whole structure: after every $D$ events everything is \emph{saved}, and all comparisons are between the last save and now. A part that is worn out between two saves is \emph{suspended}. From then on it is compared with the last save by a structure that is much simpler, because the old date never moves: no rectangles, no pivots, only groups with their whole transfers (\cref{lem:fixed}). To build it takes as much time as to build the part. A part that was not nearly worn out at the last save has used up at least half of its life since then. So its own events pay.

\subsection{The clocks}\label{sec:clocks}
From now on the pieces are called \emph{groups}, and they may have more than $S^2$ points. Let a part of the picture have $S^2x$ points; $x$ is its \emph{size}. We cut the slab of a layer or of a low rectangle into only $g$ groups, and not into $x$ pieces, where $g$ is a small power of $n$. Each group is divided into rectangles of its own, and so on. We call scores low if they are below $Sgx$. Then a layer has at most $S^2x/(Sgx)=S/g$ pivots. There is a save after every $D=g^2R$ events.

\begin{itemize}[nosep]
\item \emph{A comparison.} Let $k$ events have happened in a part since the last save. We send an ordered list of questions through its $g$ groups. By the first idea about $gk$ blocks of the list fail, since each event can disturb one block at each cut, and only for these all groups have to be passed. This costs $g\cdot gk$. The groups are asked for their own changes, but only for the events in them, and these events have the sum $k$. So the bound $g^2k$, plus the length of the list, is the same on every level.
\item \emph{A layer at a save.} The legs of the $S/g$ pivots are brought up to date, for $k$ events in $g$ groups: $\frac Sg\cdot g\cdot k=Sk$.
\item \emph{A low rectangle at a save.} There are about $Sgx$ inputs, each one different from the last one by one change. All of them are sent through the $g$ groups, one change after the other. This costs $Sg^2x$. The sizes $x$ of all parts have about the sum $R$. So a save costs $Sg^2R=SD$, again $S$ for each event.
\end{itemize}
\Cref{tab:clocks} says how often each part is renewed and who pays.

\begin{table}[ht]\centering
\small\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}lllll@{}}\toprule
What & After how many events & Cost & Per event & Where\\\midrule
scores in a part with $S^2$ points & $1$ & $S$ & $S$ & \cref{lem:small}\\
part of size $x$, new & $Sx$ & $S^2x$ & $S$ & \cref{lem:units}\\
legs of the pivots of a layer & at a save, $k$ in the part & $Sk$ & $S$ & \cref{lem:advance}\\
all inputs of all low rectangles & at a save, $D=g^2R$ & $Sg^2R$ & $S$ & \cref{lem:sweep}\\
part that is worn out early & $k\ge\frac12Sx$ since the save & $S^2x+Sk$ & $S$ & \cref{lem:suspend}\\
everything (``epoch'') & $n/S$ & $n$ & $S$ & \cref{sec:epochs}\\\midrule
a list of questions, $k\le D$ events & & $g^2k$ + length & & \cref{thm:calc}\\\bottomrule
\end{tabular}
\caption{The clocks, up to logarithms. The size is at most $R=n/S^2$.}\label{tab:clocks}
\end{table}

\paragraph{The two lines.} A query asks one question in the largest parts and pays at most $g^2D=g^4R$. In a layer with many pivots it uses a selector as in \cref{sec:idea-one}, which costs $\sqrt{n/S}$. So a query takes $\sqrt{n/S}+g^4n/S^2$ time. For $S=n^\alpha$ these are the exponents $\frac{1-\alpha}2$ and $1-2\alpha$, up to $n^\varepsilon$ from $g^4$. For $\alpha>\frac13$ the first term is larger by a power of $n$, so $g^4$ does no harm if $g$ is chosen small enough.

\subsection{Why the recursion ends}\label{sec:idea-depth}
A step from a part to one of its groups divides the number of points by about $g$. As $g$ is a fixed power of $n$, there is only a constant number of steps. In a comparison the factor $g$ comes from the passage through the groups, and it multiplies only the events of the part itself; the prices of the groups are only added up (\cref{lem:recurrence}). So from level to level only a power of $\log n$ is lost, and always the same one.

\subsection{What the random bits have to survive}\label{sec:idea-random}
The random ranks are drawn once, before the first operation, and the adversary sees the answers. But as long as all answers are right, a slow program without random bits would have given the same ones. So we take the sequence of operations that arises if all answers are right. It is fixed before the bits are drawn, so a union bound over all pairs of dates, all parts of the picture and all pairs $(x,z)$ shows that with high probability the random ranks are good for all of them. The ranks also have to stay good while the array changes. A part is always replaced after a number of events that is small compared with $\Lambda$. So a long chain keeps most of its old points (\cref{lem:dense}).

It is not true that every layer has a pivot on a longest chain for every pair. For each pair and each date \emph{most} layers have one. This matters when a list of questions is halved. If a layer misses the middle question, we do not know its best pivot there, and we cannot use this layer for the two halves. After about $\log n$ halvings some questions would have no layer left, if a fixed share of the layers, such as one eighth, could miss each time. So we divide the scores more finely, and then at most a share of $1/\log^3n$ of the layers misses each pair. All halvings together lose at most a share of about $1/\log^2n$, and almost all layers remain.

\section{Preliminaries}\label{sec:prelim}
This section fixes the model and the notation, and it collects what we need about chains and maxima. Most of these facts are in the companion paper~\cite{AnderssonWhole26}; then the heading of a statement gives its number there. The proofs are short, and we repeat them. Only two lemmas of this paper are used without their full proof, \cref{lem:static-scores,lem:general}.

\paragraph{Model.} We use a word RAM, and always $n\ge1$. A position, a value of the array, and every number that is polynomial in $n$ takes $O(1)$ machine words. The values of the array need not be polynomial in $n$; they are only compared and copied. In a statement about an auxiliary structure we assume that every other given integer is polynomial in $n$, such as a weight or a score, and also the number of rows, columns and inputs, and the number of events and versions while one such structure exists (\cref{sec:versions}). The number of operations on the array is not bounded by this. We write
\[ \Lg=\lceil\log_2(64(n+2))\rceil , \]
and $\lle$ for ``at most, up to a factor $O(\Lg^{\kappa})$ with a constant $\kappa$''. The notation $\tO(\cdot)$ hides the same factors. The hidden constants and $\kappa$ may depend on the number $B$, which is fixed, and on other fixed bounds that a statement names, such as the exponent of $n$ in a bound for the length of a list. We assume in all statements that every list has at most $n^{O(1)}$ elements, also a list of boxes or patches, and that the numbers $k$, $P$ and $\Theta$ in the prices are at most $n^{O(1)}$, too. From \cref{sec:units} on they may also depend on the exponents that are chosen, and there we say how $\kappa$ depends on them. They never depend on $n$ or $S$. A value can be \emph{read directly} if it is found in $\lle1$ time. If weights or scores are given in this way, a structure gets a procedure that reads one of them, and no list. But what a change \emph{returns}, such as intervals or products, is written out as a list.

\paragraph{Keys.} The array is $A[1..n]$, with an integer at each position. We give the position $h$ the \emph{key} $(A[h],-h)$ and compare keys lexicographically. Different positions have different keys. For positions $h<h'$ the key of $h$ is smaller than that of $h'$ if and only if $A[h]<A[h']$, because equal values give $-h>-h'$. So a set of positions belongs to a strictly increasing subsequence of the array if and only if position and key increase together along it. This is the only place where equal values matter.

\subsection{Points and chains}\label{sec:points}
\paragraph{Points and vertices.} We draw the positions in the plane, in the order of their keys. A \emph{point} $c=(c_1,c_2)$ has a \emph{slot} $c_1\in[1,X]$ and a \emph{height} $c_2\in[1,n]$. In \cref{sec:file} the slots become the places of a sorted list, and the heights the positions of the array. In this section it does not matter what the points stand for. At any time there is at most one point in every slot and at most one at every height. A \emph{vertex} is a pair $u=(u_1,u_2)$ of integers with $0\le u_1\le X$ and $0\le u_2\le n$. So a point is also a vertex. We write $u\le v$ if this holds in both coordinates, and $u<v$ if it holds strictly \emph{in both} coordinates. Slots increase to the east and heights to the north. So $u'$ is \emph{north-west} of $u$ if $u'_1\le u_1$ and $u'_2\ge u_2$. An \emph{antichain} is a set of vertices of which no two are comparable by $\le$. When it is listed by increasing heights, the slots decrease, so it is listed from south-east to north-west.

A \emph{chain} is a sequence of points $c<c'<\cdots$, and the \emph{length} of a set of points is the length of its longest chain. For vertices $u\le v$ the \emph{score} from $u$ to $v$ is
\[ \ch(u,v)=\text{the length of the set of the points $c$ with }u<c\le v. \]
So a point is the upper right corner of its unit square. A pair with $u\not\le v$ has no score; we call it not \emph{feasible}.

\paragraph{Walks.} Let $u\le v$, and let a chain of points $c$ with $u<c\le v$ be given. Its \emph{walk} goes from $u$ to $v$ with unit steps to the east and to the north, and with one diagonal step, from $c-(1,1)$ to $c$, for each point $c$ of the chain. A vertex $\hat v$ of the walk divides the chain and no point: the points before it satisfy $c\le\hat v$, and those behind it $\hat v<c$.

\begin{lemma}[Monge; \cp{lem:cut-monge}]\label{lem:cut-monge}
Let $u,u',v,v'$ be vertices with $u'_1\le u_1$, $u_2\le u'_2$, $v'_1\le v_1$ and $v_2\le v'_2$. If $u'\le v$ and $u\le v'$, then all four pairs are comparable, and $\ch(u,v)+\ch(u',v')\ge\ch(u,v')+\ch(u',v)$.
\end{lemma}
\begin{proof}
We have $u_1\le v'_1\le v_1$ and $u_2\le u'_2\le v_2$, so $u\le v$; similarly $u'\le v'$. Take the walk of a longest chain from $u$ to $v'$ and that of a longest chain from $u'$ to $v$. We show that they have a common vertex $\hat v$. Then the points of the first chain before $\hat v$ and those of the second chain behind $\hat v$ form a chain from $u$ to $v$, and the other points form one from $u'$ to $v'$. This is the claim.

Let a walk be at the \emph{moment} $\varphi$ in the place with the coordinate sum $\varphi$. In the middle of a diagonal step this is the midpoint of the step. Let $\xi(\varphi)$ be the slot of the first walk minus that of the second, for the moments when both are on their way. When the later one starts, $\xi\ge0$, because $u'$ is north-west of $u$. When the first of them arrives, $\xi\le0$, because $v'$ is north-west of $v$. In one unit of $\varphi$ a slot grows by $0$ or $1$, or by $\frac12$ during a diagonal step. So $\xi$ changes by at most $1$, and by at most $\frac12$ if exactly one of the two walks is in the middle of a step, that is, if $\xi$ is not an integer. Hence $\xi$ cannot jump over $0$, and there is a moment with $\xi=0$. If both walks are then at a vertex, this is $\hat v$. Otherwise both are in the middle of the same step, and $\hat v$ is its end.
\end{proof}

\paragraph{Slabs and transfers.} A \emph{word} is a finite sequence of distinct positive integers, which we call heights.
\begin{definition}[\cp{def:transfer}]\label{def:transfer}
The \emph{transfer} of a word $Y$ is the function that maps $0\le x\le z$ to the largest length $T_Y(x,z)$ of an increasing subsequence of $Y$ with all heights in $(x,z]$. We call $x$ the \emph{start} and $z$ the \emph{end}.
\end{definition}
For slots $a\le b$ we call $(a,b]$ a \emph{slab}. The heights of its points, from west to east, form a word. The transfer of the slab is the transfer of this word,
\begin{equation}\label{eq:slab}
T(x,z)=\ch\bigl((a,x),(b,z)\bigr)\qquad(0\le x\le z\le n).
\end{equation}
Every word comes from a slab in this way: draw its first height $h$ as the point $(1,h)$, the second one with slot $2$, and so on.

\begin{lemma}[\cp{lem:transfer}]\label{lem:transfer}
Let $T$ be the transfer of a word $Y$.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{tr:unit} $T(x,x)=0$. For $x<z$, both $T(x,z)-T(x+1,z)$ and $T(x,z)-T(x,z-1)$ are $0$ or $1$.
\item\label{tr:concat} Let $Y=Y_1Y_2$, with transfers $T_1$ of $Y_1$ and $T_2$ of $Y_2$. Then $T(x,z)=\max_{x\le s\le z}\bigl(T_1(x,s)+T_2(s,z)\bigr)$.
\item\label{tr:monge} (Monge property) $T(x,z)+T(x',z')\ge T(x,z')+T(x',z)$ for $x\le x'\le z\le z'$.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{tr:unit} One more height in $(x,z]$ adds at most one element to a subsequence.

\ref{tr:concat} Take an increasing subsequence of $Y_1Y_2$ in $(x,z]$. Let $s$ be the largest height of its part in $Y_1$, or $s=x$ if this part is empty. Then the part in $Y_1$ lies in $(x,s]$ and the part in $Y_2$ in $(s,z]$. Conversely, a subsequence of $Y_1$ in $(x,s]$ and one of $Y_2$ in $(s,z]$ together form an increasing subsequence of $Y_1Y_2$.

\ref{tr:monge} By~\eqref{eq:slab} this is \cref{lem:cut-monge} with $u=(a,x)$, $u'=(a,x')$, $v=(b,z)$ and $v'=(b,z')$.
\end{proof}
We often use the Monge property in one of the forms
\begin{equation}\label{eq:swap}
T(x,z')-T(x,z)\le T(x',z')-T(x',z),\qquad T(x,z)-T(x',z)\ge T(x,z')-T(x',z')
\end{equation}
for $x\le x'\le z\le z'$: a later start gains more from a later end.

\subsection{Maxima of weights and scores}\label{sec:winners}
We maximise sums of a weight and a score, again and again. The \emph{rows} $s$ and the \emph{columns} $z$ are the elements of two finite ordered sets. Some pairs $(s,z)$ are \emph{feasible}, and they have integer \emph{scores} $\sigma(s,z)$. For rows $s<s'$ and columns $z<z'$ we demand:
\begin{equation}\label{eq:crossing}
\begin{gathered}
\text{if $(s,z')$ and $(s',z)$ are feasible, then so are $(s,z)$ and $(s',z')$,}\\
\text{and then }\sigma(s,z)+\sigma(s',z')\ge\sigma(s,z')+\sigma(s',z).
\end{gathered}
\end{equation}
We call scores with this property \emph{ordered}. Every row has an integer \emph{weight} $\omega(s)$, and $g(z)=\max_s(\omega(s)+\sigma(s,z))$ over the feasible rows. A row where the maximum is attained is a \emph{best row} at $z$. By \cref{lem:cut-monge} the scores $\ch(u,v)$ are ordered if the rows are vertices $u$ and the columns are vertices $v$, both listed from south-east to north-west, and feasible means $u\le v$. In particular the transfer of a slab is ordered, with the starts as rows and the ends as columns. Condition~\eqref{eq:crossing} does not change if rows and columns are exchanged. The next lemma is the well-known monotonicity of row maxima in totally monotone matrices~\cite{Aggarwal87}.

\begin{lemma}[Winners; \cp{lem:winners}]\label{lem:winners}
The least best row and the greatest best row do not decrease with $z$. If a row is best at two columns, then it is best at every column between them where it is feasible.
\end{lemma}
\begin{proof}
Let $z<z'$, let $s'$ be best at $z$ and $s$ best at $z'$, and $s<s'$. By~\eqref{eq:crossing} and optimality, $s$ is also best at $z$ and $s'$ at $z'$. So $s'$ is not the least best row at $z$, and $s$ is not the greatest one at $z'$. This proves the first claim. For the last one, let $s_*$ be best at $z_1<z_2$ and feasible at $z\in(z_1,z_2)$, and let $s$ be best at $z$. If $s<s_*$, apply the observation to $z_1$ and $z$, and if $s>s_*$, to $z$ and $z_2$. In both cases $s_*$ is best at $z$.
\end{proof}

\begin{lemma}[Interval; \cp{lem:interval}]\label{lem:interval}
Let the weights of the rows in an interval increase by $1$, and let $g\up$ be the new maxima. Only columns with a feasible row count here. Then $g\up(z)-g(z)\in\{0,1\}$, and it is $1$ if and only if all best rows at $z$ for the \emph{new} weights lie in the interval. The columns where $g$ increases form an interval.
\end{lemma}
\begin{proof}
No value decreases, and none increases by more than $1$; so $g\le g\up\le g+1$. If a new best row lies outside the interval, then its value has not changed, so $g(z)\ge g\up(z)$. If all of them lie inside, then before the change all rows had values at most $g\up(z)-1$, as all values are integers. By \cref{lem:winners} the condition ``the least best row is not below the interval'' holds from some column on, and ``the greatest best row is not above it'' up to some column. The columns where both hold form an interval.
\end{proof}
The lemma is also used when weights decrease. Then the state before the change is the higher one, and the best rows are those of that state. We write $\up$ for the higher and $\dn$ for the lower of two states, no matter which one comes first.

\paragraph{Searches.}\phantomsection\label{par:searches} Rows, columns, inputs and the entries of a list have consecutive numbers $\xi_1,\dots,\xi_2$. If we search for the first one with some property and there is none, the result is $\xi_2+1$, the number \emph{behind the end}. If we search for the last one and there is none, it is $\xi_1-1$. So one number also describes a suffix or a prefix that is empty, and nothing is done for an empty one. A maximum over nothing is ``none''. It has no best row, a sum with ``none'' is ``none'', and in a comparison every number is larger. In particular $g(z)$ is ``none'' if no row is feasible at $z$, and statements about best rows are only about the other columns.

\subsection{Staircases and one new point}\label{sec:staircases}
If one point appears, a score grows by at most $1$. We need to know for which pairs of vertices it grows, if these pairs lie on two staircases.

A \emph{staircase} $\Gm$ of the slab $(a,b]$ is a sequence of vertices from $(b,0)$ to $(a,n)$ in which every step goes one to the west or one to the north. So $\Gm$ goes from south-east to north-west, and every antichain in the closed slab lies on a staircase. In each step $u_2-u_1$ grows by one. So for each vertex $u$ of the closed slab there is exactly one vertex of $\Gm$ on its diagonal; we write $\Gm_u$ for it. The vertex $u$ is \emph{under} $\Gm$ if $u\le\Gm_u$, and otherwise it is \emph{past} $\Gm$; then $u>\Gm_u$. If $u\le v$ for any $v\in\Gm$, then $u$ is under $\Gm$: either the slot or the height of $v$ is at most that of $\Gm_u$, and so $u>\Gm_u$ is impossible. We write $\Gm\le\Gm'$ if all vertices of $\Gm$ are under $\Gm'$. The lowest staircase goes through $(a,0)$ and contains all vertices $(a,x)$, and the highest one goes through $(b,n)$ and contains all vertices $(b,z)$.

\begin{lemma}[Split; \cp{lem:cut-split}]\label{lem:cut-split}
Let $u\le v$ be vertices of the closed slab, $u$ under $\Gm$, and $v$ past $\Gm$ or on it. Then
$\ch(u,v)=\max\{\ch(u,v')+\ch(v',v):v'\in\Gm,\ u\le v'\le v\}$.
\end{lemma}
\begin{proof}
A chain from $u$ to $v'$ and one from $v'$ to $v$ together form a chain from $u$ to $v$; this is ``$\ge$''. For ``$\le$'' take the walk of a longest chain from $u$ to $v$. Let the offset of a vertex $\hat v$ be its slot minus that of $\Gm_{\hat v}$. A diagonal step increases it by $1$. For a step east or north the neighbouring vertex of $\Gm$ has a slot that is the same or differs by one, and the offset increases by $0$ or $1$. It is at most $0$ at $u$ and at least $0$ at $v$. So the walk visits a vertex $v'$ of offset $0$, that is, of $\Gm$, and $v'$ divides the chain.
\end{proof}

\begin{lemma}[One point; \cp{lem:one-point}]\label{lem:one-point}
Let $\Gm\le\Gm'$ be staircases, and let $\cs$ be a point of the slab, past $\Gm$ and under $\Gm'$. Consider the scores from the vertices $u$ of $\Gm$ to the vertices $v$ of $\Gm'$, both listed from south-east to north-west. If $\cs$ appears, a score grows by $0$ or $1$, and by $0$ unless $u<\cs\le v$. For fixed $u$ the vertices $v$ where it grows form an interval. For fixed $v$ the vertices $u$ where it grows form an interval. If it is not empty for two vertices $v$, then for the one further north-west its ends are not further north-west.
\end{lemma}
\begin{proof}
If $u<\cs\le v$ does not hold, then $\cs$ is on no chain from $u$ to $v$. Let it hold. Let $\Gm^*$ be a staircase that arrives at $\cs$ by a step north and leaves it by a step west. For every other vertex $v'$ of $\Gm^*$ neither $\cs\le v'$ nor $v'<\cs$ holds. Moreover, $u$ is under $\Gm^*$, and $v$ is past it or on it: if $v\le\Gm^*_v$, then $\cs\le\Gm^*_v$, so $\Gm^*_v=\cs=v$. We apply \cref{lem:cut-split} to $\Gm^*$ in the state with $\cs$. Among the scores from $u$ to $v'$ and from $v'$ to $v$, only the one from $u$ to $\cs$ counts $\cs$, and there $\cs$ is the only point in its slot and at its height. So
\[ \ch\up(u,v)=\max_{v'\in\Gm^*,\,u\le v'\le v}\bigl(\ch\dn(u,v')+[v'=\cs]+\ch\dn(v',v)\bigr), \]
where $[v'=\cs]$ is $1$ if $v'=\cs$ and $0$ otherwise. For fixed $u$ this is \cref{lem:interval} with the rows $v'$, the columns $v$ and the interval $\{\cs\}$. For fixed $v$ it is the same lemma with the columns $u$. So the score grows if and only if the least best row $v'$ of the maximum is not before $\cs$ and the greatest one is not behind it. By \cref{lem:winners}, used once with the columns $v$ and once with the columns $u$, neither of these two rows moves back when $u$ or $v$ moves north-west. So for fixed $v$ the first condition holds from some vertex $u$ on, and the second one up to some vertex $u$, and both of these vertices do not move north-west when $v$ does.
\end{proof}

\subsection{Versions and limits}\label{sec:versions}
\paragraph{Versions.} All our search trees are changed by copying the path from the root. Then the tree before the change is still available~\cite{DSST89}. We call each such tree a \emph{version}. Every version can be read, and every version can be changed again, which makes a new one. A structure that consists of several trees is given by their roots. A \emph{date} is a moment before the first event or directly after an event, where an \emph{event} is one point that appears or disappears. The \emph{birth} of a structure is the date at which it is built. If we store the roots that an event has changed, with its number, then every structure can be read at every date since its birth: one binary search finds the roots. The whole structure is built again after at most $2n$ events (\cref{sec:one-level,sec:epochs}), and then we begin to count the events from $0$ again. The versions from before are then not used any more. So the number of an event is at most $2n$ and takes $O(1)$ words, also after very many operations, and a weight that changes by a constant in each event stays polynomial in $n$.

\paragraph{Work under a limit.} For bounds that hold for every outcome of the random bits an algorithm can count its own steps. A computation gets a limit, and when it reaches the limit, it is stopped. What it has written by then may be incomplete or wrong. This does no harm under two conditions: the computation has only written to new memory or to memory that nobody reads any more, and nobody reads what it has written after it was stopped. We need this only in \cref{sec:limits}.

\section{The file and the grid}\label{sec:file}
We only compare values. The position $h$ has the key $(A[h],-h)$. We keep the positions sorted by key in a \emph{file}: an array of $X$ places, the \emph{slots}, some of which are empty. So there is room for new elements, and an element that does not move keeps its slot. An \emph{event} empties one slot or fills one empty slot.

\begin{lemma}[File]\label{lem:file}
There is a deterministic file with $X\le12n$ slots with the following properties. It is built in $\tO(n)$ time. An assignment is carried out by a sequence of events. After each event the occupied slots contain different positions, sorted by their present keys; a key changes only while its position is in no slot. Between two assignments all positions are in the file. For every $t$ the first $t$ assignments need $\tO(t)$ time and events together. A single one needs at most $4X$ events.
\end{lemma}
\begin{proof}
Let $\xi=\lfloor\log_2(n+2)\rfloor+1$; so $\xi\le2n$ and $\xi\le\Lg$. We take a complete binary tree of height $\varphi$, where $\varphi\ge1$ is the least integer with $2^\varphi\xi>n$, and each leaf has $2\xi$ slots. If $\varphi>1$, then $2^\varphi\xi\le2n$ and $X=2^{\varphi+1}\xi\le4n$. If $\varphi=1$, then $X=4\xi\le4\log_2(n+2)+4\le12n$. A node of height $\psi$ gets the \emph{capacity} $C_\psi=2^\psi(2\xi-\psi)$. So a leaf can hold $2\xi$ elements. The root can hold more than $n$, because $\varphi\le\xi$. We store the slots, the array $A$, and for every node its number of elements. A leaf always has its elements in its first slots, sorted by key.

With these numbers the element of a given rank is found in $O(\xi)$ time, by going down from the root. The \emph{place} of a key is the number of smaller keys in the file. We find it by binary search over the ranks in $O(\xi^2)$ time.

To \emph{distribute} elements below a node means: at each node of its subtree the two children get the same number, up to one, and in a leaf the elements stand in the first slots. A node of height $\psi+1$ has at most $C_{\psi+1}=2(C_\psi-2^\psi)$ elements, so afterwards its children have at most $C_\psi-2^\psi$. At the build we sort the $n$ elements and distribute them below the root.

To \emph{delete} an element we find its slot by its place, take it out, and move the later elements of its leaf one slot to the left. To \emph{insert} one we find its place and go down the tree towards it. We stop at a leaf, or when the next child is full, that is, when it has as many elements as its capacity. The node where we stop is not full. We distribute its elements and the new one below it. In both cases we correct the numbers on the path.

\emph{Costs.} Let the potential of a node of height $\psi<\varphi$ with $n'$ elements be $4\xi\max(0,n'-C_\psi+2^\psi)$. After the build all potentials are $0$. If we stop at a node of height $\psi+1$ because a child is full, this child has the potential $4\xi2^\psi$. That is the number of slots below the node. Afterwards all nodes below it have the potential $0$. An insertion increases the potentials on its path by at most $4\xi\varphi$ together, and a deletion increases none. A deletion, and an insertion that stops at a leaf, rewrite the $2\xi$ slots of one leaf. So for every $t$ the first $t$ assignments rewrite $t\cdot O(\xi^2)$ slots. An assignment takes $O(\xi^2)$ time for the two searches and the paths, and $O(1)$ time for each slot that it rewrites.

\emph{Events.} The slots that a deletion or a distribution changes are first all emptied and then filled. So no position is ever in two slots, which would be two points of the same height. Since the elements stand in the final order as soon as they are written, all states are sorted. The old element of an assignment is deleted before the new one is inserted, and its key changes in between. The number of events is at most twice the number of slots that are rewritten. For a single assignment these are at most $2\xi+X\le2X$ slots, and so at most $4X$ events.
\end{proof}

\paragraph{The grid.} We draw the position $h$ in slot $c_1$ as the point $(c_1,h)$. So this is a set of points as in \cref{sec:points}, with slots from $1$ to $X$ and heights from $1$ to $n$. A chain is a sequence of elements in which the key and the position increase, so it is an increasing subsequence. Between two assignments all positions are in the file, and then
\begin{equation}\label{eq:below-answer}
\LIS(A[l..r])=\ch\bigl((0,l-1),(X,r)\bigr).
\end{equation}
If a vertex $v$ has $v_1\le a$ and $T$ is the transfer of $(a,b]$, then as in \cref{lem:transfer}\ref{tr:concat}
\begin{equation}\label{eq:route}
\ch(v,(b,z))=\max_{v_2\le s\le z}\bigl(\ch(v,(a,s))+T(s,z)\bigr)\qquad\text{for }z\ge v_2.
\end{equation}

\paragraph{Turning.} The \emph{turned} grid has the point $(X+1-c_1,n+1-c_2)$ for each point $c$. A vertex $u$ becomes $\bar u=(X-u_1,n-u_2)$, and $\ch(u,v)$ is the turned score from $\bar v$ to $\bar u$: the condition $u<c\le v$ says the same as $\bar v<\bar c\le\bar u$, where $\bar c$ is the turned \emph{point}. So scores \emph{to} a fixed vertex are scores \emph{from} a fixed vertex in the turned grid. The vertex of a point and the point itself are turned in different ways: if $p$ is a point in slot $p_1$, then the turned vertex $\bar p$ has the first coordinate $X-p_1$, and the turned point is in the next slot, $X-p_1+1$. A slab $(a,b]$ becomes $(X-b,X-a]$. So the turned vertices of its points have first coordinates from $X-b$ to $X-a-1$, and the left border $X-b$ of the turned slab is possible. An antichain that is listed by increasing heights is listed in the turned grid in the reversed order. A pair $(x,z)$ of heights becomes the pair $(n-z,n-x)$. If neither coordinate decreases along a list of such pairs, then neither increases along the turned list. So we have to reverse the list, and then it is ordered in the same sense again. The same holds for lists of products of intervals.

\section{Maxima and patches}\label{sec:masks}
This section says what one event does to scores and to maxima, and it gives a structure that finds best rows for many weights at once. We look at maxima $g(z)=\max_s(\omega(s)+\sigma(s,z))$ as in \cref{sec:winners}. Rows and columns are now consecutive integers, polynomially many. Row $s$ is feasible exactly at the columns $z\ge\zeta(s)$, where $\zeta$ does not decrease. If a row is feasible at no column, $\zeta(s)$ is the number behind the last column, and for the number $s$ behind the last row we define $\zeta(s)$ in the same way. So the feasible rows of a column are a prefix that grows with the column. We look only at columns with a feasible row. Let $p_1,\dots,p_W$ be an antichain of vertices of the closed slab $(a,b]$, by increasing heights. A vertex $p$ of it has two \emph{legs},
\begin{equation}\label{eq:legs}
\fl(x,p)=\ch((a,x),p)\quad(x\le p_2),\qquad \sleg(p,z)=\ch(p,(b,z))\quad(p_2\le z).
\end{equation}
We need three cases. When we use $p$ as a row or as a column, we mean its number in the list.
\begin{equation}\label{eq:cases}
\begin{tabular}{@{}lll@{}}
\emph{transfer}: & $\sigma(x,z)=T(x,z)$, & feasible if $x\le z$;\\
\emph{first legs}: & $\sigma(x,p)=\fl(x,p)$, & feasible if $x\le p_2$;\\
\emph{second legs}: & $\sigma(p,z)=\sleg(p,z)$, & feasible if $p_2\le z$.
\end{tabular}
\end{equation}
In all three cases the scores are ordered, because rows and columns are vertices that are listed from south-east to north-west (\cref{sec:winners}).

\subsection{Patches}\label{sec:patches}
Let $\sigma\up$ and $\sigma\dn$ be ordered scores with the same feasible pairs and with $\sigma\up-\sigma\dn\in\{0,1\}$. The set $\Pat$ of the pairs with $\sigma\up>\sigma\dn$ is a \emph{patch} if
\begin{equation}\label{eq:mask}
\text{for }(s,z),(s',z')\in\Pat\text{ with }s\le s'\text{ and }z\le z':\quad [s,s']\times[z,z']\subseteq\Pat .
\end{equation}
In particular the pair $(s',z)$ is then feasible. If we restrict a patch to a product of two intervals, \eqref{eq:mask} still holds.

\begin{lemma}[Event]\label{lem:event-mask}
If a point $\cs$ appears or disappears, then the scores of~\eqref{eq:cases} change by a patch, with $\up$ for the state with $\cs$.
\end{lemma}
\begin{proof}
The rows are vertices of a staircase $\Gm$ and the columns vertices of a staircase $\Gm'\ge\Gm$. For the transfer these are the lowest and the highest staircase of the slab. For the legs one of them goes through the antichain. If $\cs$ is not in the slab, or not past $\Gm$, or not under $\Gm'$, no score changes. Otherwise we use \cref{lem:one-point}. It says that the rows that change at a column form an interval, and that its ends do not increase from one column with a non-empty interval to any later one. Let $(s,z)$ and $(s',z')$ be as in~\eqref{eq:mask}. The interval of column $z$ contains $s$, so its lower end is at most $s$, and the same holds for column $z'$. The interval of column $z'$ contains $s'$, so its upper end is at least $s'$, and the same holds for column $z$. Hence $(s,z')$ and $(s',z)$ change, too. The columns at which row $s$ changes form an interval that contains $z$ and $z'$, and the same is true for row $s'$. So at each column between $z$ and $z'$ the rows $s$ and $s'$ change, and with them all rows between.
\end{proof}

By~\eqref{eq:mask} the rows of a column that belong to $\Pat$ form an interval. We define its ends also for columns where it is empty, such that they are monotone everywhere:
\begin{equation}\label{eq:ends}
\underline s(z)=\min\{s:(s,z')\in\Pat,\ z'\le z\},\qquad \overline s(z)=\max\bigl(\{\underline s(z)-1\}\cup\{s:(s,z')\in\Pat,\ z'\ge z\}\bigr).
\end{equation}
The first minimum is the number behind the last row if there is no such pair. For a row $s$ let $\underline z(s)$ and $\overline z(s)$ be defined in the same way with rows and columns exchanged.

\paragraph{Example.} Let the heights of a slab be $2,3,1$ from west to east, with $n=3$, and let $\cs$ be the point of height $2$. The word without it is $3,1$. The scores that change are $T(0,3)$, $T(1,2)$ and $T(1,3)$. So $\Pat=\{(0,3),(1,2),(1,3)\}$, and this is not a product. The rows of the columns $0,1,2,3$ are $\emptyset,\emptyset,\{1\},\{0,1\}$. Here $\underline s=4,4,1,0$ and $\overline s=3,3,1,1$ for $z=0,1,2,3$.

\begin{lemma}[Ends]\label{lem:ends}
For every column $z$, $\{s:(s,z)\in\Pat\}=[\underline s(z),\overline s(z)]$, and both ends do not increase with $z$. In the same way $\{z:(s,z)\in\Pat\}=[\underline z(s),\overline z(s)]$, and both ends do not increase with $s$. If $\Pat$ is given as a union of $e$ products of intervals, then after $\lle1+e$ time for preparation these four functions are read directly.
\end{lemma}
\begin{proof}
The set in the definition of $\underline s$ grows with $z$, and the second set in that of $\overline s$ shrinks. This gives the monotonicity. Let column $z$ contain a pair $(s,z)\in\Pat$. If $(s',z')\in\Pat$ with $z'\le z$, then $s'\ge s$, or $(s',z)\in\Pat$ by~\eqref{eq:mask}. So $\underline s(z)$ is the least row of the column, and $\overline s(z)$ is the greatest one by the same argument. Now let column $z$ be empty. If $(s,z')\in\Pat$ with $z'<z$ and $(s',z'')\in\Pat$ with $z''>z$, then $s'<s$, since otherwise $(s,z)\in\Pat$. So all rows in the second set are smaller than $\underline s(z)$, and $\overline s(z)=\underline s(z)-1$. Condition~\eqref{eq:mask} does not change if rows and columns are exchanged.

For the last claim we keep a few monotone functions in stores (\cref{sec:stores}) and enter the products one by one. Empty products are left out. Let $[s_1,s_2]\times[z_1,z_2]$ be one of the others. By~\eqref{eq:ends} it replaces $\underline s(z)$ by $\min(\underline s(z),s_1)$ for all $z\ge z_1$. Also while only some of the products have been entered, this function does not increase. So the columns $z\ge z_1$ where it is larger than $s_1$ form an interval, which is empty or begins at $z_1$. We find its end by one binary search and set the function to $s_1$ there. In the same way we keep the largest $s_2$ of the products with $z_2\ge z$. Then $\overline s(z)$ is the maximum of this number and $\underline s(z)-1$. The functions $\underline z$ and $\overline z$ are treated alike.
\end{proof}

The next lemma extends \cref{lem:interval} from intervals of rows to patches.
\begin{lemma}[Change of maxima]\label{lem:change}
Let the scores change by a patch $\Pat$, or let the weights of the rows in an interval change by one; then let $\underline s(z)$ and $\overline s(z)$ be its ends for all $z$. Let $g\up$ and $g\dn$ be the maxima in the higher and in the lower state, and $\Zs$ the set of the columns with $g\up(z)\ne g\dn(z)$. Then $g\up-g\dn\in\{0,1\}$, and $z\in\Zs$ if and only if some best row at $z$ in the lower state is in $[\underline s(z),\overline s(z)]$, and if and only if all best rows at $z$ in the higher state are there. The set $\Zs$ is an interval: the columns where the least best row in the higher state is at least $\underline s(z)$ form a suffix, those where the greatest one is at most $\overline s(z)$ form a prefix, and $\Zs$ is the intersection.
\end{lemma}
\begin{proof}
We say that a row \emph{gains} at $z$ if it is in $[\underline s(z),\overline s(z)]$. Then its value at $z$ is larger by one in the higher state, and the values of all other rows are the same in both states. So $g\dn\le g\up\le g\dn+1$. If a best row of the lower state gains, it has the value $g\dn(z)+1$ in the higher state, and $z\in\Zs$. If $z\in\Zs$, then a row that is best in the higher state cannot have the value $g\up(z)$ in the lower state, so it gains. If all best rows of the higher state gain, they have the value $g\up(z)-1$ in the lower state, and no row has more there. So they are best in the lower state, and one of its best rows gains. The last claim follows from \cref{lem:winners} in the higher state, since $\underline s(z)$ and $\overline s(z)$ do not increase.
\end{proof}
If the higher state is the present one, we find both ends of $\Zs$ by binary search with the least and the greatest best row. If the suffix begins behind the end of the prefix, $\Zs$ is empty. If only the lower state is known, this is not enough: \emph{some} best row must gain, and it need not be the least or the greatest one. In the example let $\omega=(0,1,1,1)$ for the rows $0,\dots,3$. Without $\cs$ the maxima are $g\dn=(0,1,1,2)$, and with $\cs$ they are $g\up=(0,1,2,3)$. At $z=2$ the best rows without $\cs$ are $0$, $1$ and $2$, and only row $1$ gains.

\subsection{Stored functions}\label{sec:stores}
We often store an integer function on an interval of integers that begins with known values and changes by a constant on an interval, or is set to a constant there. We use a balanced binary tree over the interval. A change marks $\lle1$ nodes: ``add this number below'' or ``this constant below''. No store needs both kinds. With marks of the first kind a value is the initial value plus the marks on its path. A mark of the second kind replaces everything below its node; if a later change goes through the node, the mark is first moved to the two children. So a path has at most one such mark, and it is the value. If we also need minima, a node stores the minimum over its interval; then we have to be able to compute the minimum of the \emph{initial} function over an interval. Only nodes that were touched by a change exist. Every change makes a new version (\cref{sec:versions}). Each operation takes $\lle1$ time if the initial values and minima are found in $\lle1$ time. If the function is never negative, then the first zero in an interval is found by binary search with the minima over the prefixes of the interval, and the last one with the minima over its suffixes. We call this a \emph{store}.

\subsection{A selector for many inputs}\label{sec:shared}
The \emph{inputs} $i=1,\dots,N$, polynomially many, have weights $\omega_i(s)$ for the rows $s\ge\fx_i$, where $\fx_i$ does not decrease with $i$. If an input has no row, $\fx_i$ is the number behind the last row; then $z\ge\zeta(\fx_i)$ holds for no column $z$. In general an input $i$ has a row at the column $z$ if and only if $z\ge\zeta(\fx_i)$. Otherwise its maximum there is ``none''. All inputs have the same scores $\sigma$. We call the family \emph{ordered} if
\begin{equation}\label{eq:inputs}
\omega_i(s)+\omega_{i'}(s')\ge\omega_i(s')+\omega_{i'}(s)\qquad\text{for }i<i'\text{ and }\fx_{i'}\le s<s'.
\end{equation}
A search tree for each input would cost as much time as there are rows, for each of them. One tree is enough.
\begin{lemma}[Shared selector]\label{lem:shared}
Let the family be ordered, let $W$ be the number of rows, and let $\Sigma$ be the sum, over all pairs of neighbouring rows $s,s+1$, of the difference between the largest and the smallest value of $\sigma(s,z)-\sigma(s+1,z)$ for $z\ge\zeta(s+1)$, or of $0$ if there is no such column. If all $\omega_i(s)$, $\sigma(s,z)$, $\fx_i$ and $\zeta(s)$ can be read directly, then in $\lle1+W+\Sigma$ time one can build a structure that answers the following question in $\lle1$ time: for an input $i$, a column $z$ and an interval of rows, what is the largest $\omega_i(s)+\sigma(s,z)$ over the rows $s\ge\fx_i$ in the interval that are feasible at $z$, and what are the least and the greatest rows with this value? If there is no such row, the answer is ``none''. The time does not depend on $N$. A question reads the weights and scores of the date of the build, so these must stay readable as long as the structure is used.
\end{lemma}
\begin{proof}
Take a balanced binary tree over the rows. Let a node stand for the rows $[s_1,s_2]$. We use it only for inputs with $\fx_i\le s_1$ and for columns $z\ge\zeta(s_2)$, so that all its rows can be used. If there is no such input or no such column, nothing is stored at the node. For a fixed $z$, if some row of the right half is at least as good for input $i$ as all rows of the left half, then by~\eqref{eq:inputs} the same row is so for every later input that uses the node. So there is a first input $\varphi(z)$ from which on the best value in the right half is at least the one in the left half; if there is none, let $\varphi(z)$ be the number behind the last input with $\fx_i\le s_1$. The node stores the function $\varphi$ by its intervals of equal value.

\emph{Number of intervals.} For neighbouring rows of the node, $\sigma(s,z)-\sigma(s+1,z)$ does not increase with $z$, by~\eqref{eq:crossing}. The sum of these numbers is $\psi(z)=\sigma(s_1,z)-\sigma(s_2,z)$. So if $\psi$ is the same at two columns, then each of the differences is the same, all comparisons between rows of the node have the same results for every input, and $\varphi$ is the same. So $\varphi$ has at most one interval more than $\psi$ has drops. The drops of $\psi$ add up to at most the part of $\Sigma$ that belongs to the pairs $s,s+1$ of the node. On each level of the tree the nodes are disjoint, so there the drops add up to at most $\Sigma$.

\emph{Build.} We build the tree from the leaves. The children of a node are used for all inputs and columns for which the node is used. The drops of $\psi$ are found by binary search over $z$, and each value of $\varphi$ by binary search over $i$, where the best rows of the two halves are found by going down the finished trees. This takes $\lle1$ time for each node and each drop.

\emph{Question.} We cut the interval of rows at $\fx_i$ and at the last feasible row. The rest consists of $\lle1$ nodes. In each of them we go down to a best row, and we compare the values. If no row is left, the answer is ``none''. When the maximum is known, the least row with this value is found by binary search over the prefixes of the interval, and the greatest one over the suffixes.
\end{proof}

\begin{lemma}[Two selectors for a layer]\label{lem:cold}
Let a slab, an interval of heights with $m$ points, and an antichain of $W$ vertices of the closed slab with heights in this interval be given, whose legs can be read directly. The \emph{sites} are the heights of this interval, or of a smaller one. Let an ordered family of inputs be given whose weights do not decrease with the site. The weights and the first sites $\fx_i$ can be read directly. In $\lle1+m+W$ time one can build two selectors in the sense of \cref{lem:shared}: one for the first legs $\fl$ with the weights $\omega_i$, and one for the second legs $\sleg$ with the vertices $p$ of the antichain as rows, the heights $z$ of the interval as columns, and the weights $w_i(p)=\max_{x\ge\fx_i,\,x\le p_2}(\omega_i(x)+\fl(x,p))$ over the sites $x$, for the vertices $p$ where there is such a site. The weights $w_i$ form an ordered family again. Questions read the legs and the weights $\omega_i$ of the date of the build, as in \cref{lem:shared}.
\end{lemma}
\begin{proof}
\emph{First legs.} The rows are the sites, and there may be many more of them than points. Two neighbouring sites $x$ and $x+1$ have the same scores at all common columns unless a point of the slab has the height $x+1$. Since the weights do not decrease, in an interval of sites without such a step the last site is a best one. So we build the tree of \cref{lem:shared} only over the sites $x$ for which $x+1$ is the height of a point, and over the last site. For a question about an interval of sites, we also look at the last site of the interval that is feasible. The binary searches for the least and the greatest best site still run over all heights. Between two neighbouring sites of this tree there is one point, so their scores differ by $0$ or $1$. Hence there are at most $m+1$ rows, and $\Sigma\le m$. The first selector is built in $\lle1+m$ time.

\emph{The weights $w_i$.} They are read directly from the first selector. Input $i$ can use $p$ if there is a site $x$ with $\fx_i\le x\le p_2$. If $\fx_i$ is greater than all sites, there is no such $p$. Otherwise these are the $p$ for which $p_2$ is at least $\fx_i$ and at least the first site, a suffix of the list that may be empty. If there is no such $p$, we take $W+1$ as the number of the first one, and all questions for this input have the answer ``none''. So the number of the first one does not decrease with $i$, and it is found by binary search. In the same way we find, for a site $x$, the first $p$ with $p_2\ge x$. For~\eqref{eq:inputs} let $i<i'$ and let $p$ before $p'$ be vertices of the list that both inputs can use. Let $x$ be best for $w_i(p')$ and $x'$ best for $w_{i'}(p)$. If $x\le x'$, we exchange $p$ and $p'$: $x\le x'\le p_2<p'_2$, and by~\eqref{eq:crossing} for the first legs
\[ \fl(x,p)+\fl(x',p')\ge\fl(x,p')+\fl(x',p). \]
If $x'<x$, we exchange the sites: $\fx_i\le\fx_{i'}\le x'<x$, so by~\eqref{eq:inputs} $\omega_i(x')+\omega_{i'}(x)\ge\omega_i(x)+\omega_{i'}(x')$. In both cases $w_i(p)+w_{i'}(p')\ge w_i(p')+w_{i'}(p)$.

\emph{Second legs.} The rows are the $W$ vertices of the antichain. For $\Sigma$ let $p$ and $p'$ be neighbours, $p'$ further north-west, and let $z\ge p'_2$. If we omit from a chain that starts at $p'$ the points with slots in $(p'_1,p_1]$, it can start at $p$. If we omit from a chain that starts at $p$ the points with heights in $(p_2,p'_2]$, it can start at $p'$. Here $z$ is in the interval, so all points on these chains have heights in the interval. So $\sleg(p,z)-\sleg(p',z)$ stays between two bounds whose distance is the number of points of the interval in these two ranges. For different pairs of neighbours the ranges of slots are disjoint, and so are the ranges of heights. Hence $\Sigma\le2m$, and the second selector is built in $\lle1+W+m$ time.
\end{proof}

\section{Terms and layers}\label{sec:terms}
Here we divide pairs of heights into parts, and we draw the random ranks. We fix for the whole paper
\begin{equation}\label{eq:bins}
M=256\Lg^6,\qquad \delta=\frac1M,\qquad \eta=\Lg^{-3}.
\end{equation}
The number $M$ says into how many intervals we cut the scores. In a high rectangle with the largest score $\Lambda$ all scores are at least $(1-2\delta)\Lambda$ at the beginning, and events may cost another $\delta\Lambda$ before the rectangle is replaced. In a low rectangle the scores may differ more, but they are small, below $2V$ at the beginning. A share $\eta$ of the random layers may be useless.

\subsection{Cells}\label{sec:cells}
Let a slab and a \emph{node} $[h_-,h_+]$ of heights with $h_-<h_+$ be given, and $\mu=\lfloor(h_-+h_++1)/2\rfloor$; so $h_-<\mu\le h_+$. The pairs with $h_-\le x<\mu\le z\le h_+$ are the \emph{crossing} of the node. We write $T_0$ for the transfer of the slab at this date, the \emph{birth}, and $T$ for the transfer at a later one. Let an integer $V\ge1$, the \emph{threshold}, be given. We cut the starts $x\in[h_-,\mu)$ and the ends $z\in[\mu,h_+]$ into intervals by the values
\[ T_0(x,\mu)\qquad\text{and}\qquad T_0(\mu,z). \]
These functions are monotone with steps $0$ and $1$. The range $[0,V)$ of values is cut into $M$ half-open intervals of the same length, and so is each of the ranges $[2^\xi V,2^{\xi+1}V)$ for $\xi=0,1,\dots$ A \emph{rectangle} consists of one interval of starts and one of ends. But all pairs with both values below $V$ form a single rectangle, the \emph{low} one of the crossing. The other rectangles are \emph{high}. Empty intervals and rectangles are left out.

Let a rectangle have the starts $[x_1,x_2]$ and the ends $[z_1,z_2]$. We always write $\Lambda=T_0(x_1,z_2)$, the largest score in it at birth. Its \emph{span} is the set of the points of the slab with heights in $(x_1,z_2]$. No other point is on a chain for one of its pairs. So we say that an event in the slab \emph{concerns} the rectangle if its height lies in $(x_1,z_2]$.

\begin{lemma}[Cells]\label{lem:cells}
Let the node have $m$ points with heights in $(h_-,h_+]$ at birth, and let $V\ge1$. The crossing is divided into $\lle1$ rectangles $[x_1,x_2]\times[z_1,z_2]$, and every pair of the crossing is in exactly one of them. At most one is \emph{low}, and it has $\Lambda<2V$. The others are \emph{high}, and they have $\Lambda\ge V$ and
\begin{equation}\label{eq:loss}
T_0(x,z)\ge(1-2\delta)\Lambda\qquad\text{for all pairs $(x,z)$ of the rectangle}.
\end{equation}
If the points are given by slots, all rectangles and their spans are found in $\lle1+m$ time.
\end{lemma}
\begin{proof}
All values are at most $n$, so there are $O(M\Lg)$ intervals on each side, and $\lle1$ rectangles. A chain for the pair $(x_1,z_2)$ is cut at the height $\mu$, so $\Lambda\le T_0(x_1,\mu)+T_0(\mu,z_2)$. In the low rectangle this is less than $2V$. By monotonicity $\Lambda$ is at least as large as each of the two numbers, and in a high rectangle one of them is at least $V$. For~\eqref{eq:loss} we use~\eqref{eq:swap}:
\[ T_0(x_1,z_2)-T_0(x_2,z_2)\le T_0(x_1,\mu)-T_0(x_2,\mu)\quad\text{and}\quad T_0(x_2,z_2)-T_0(x_2,z_1)\le T_0(\mu,z_2)-T_0(\mu,z_1). \]
Each right-hand side is less than the length of one interval of values. This length is $V/M\le\delta\Lambda$, or it is $2^\xi V/M$ and the values are at least $2^\xi V$, so that $2^\xi V\le\Lambda$. Hence the least score of the rectangle, $T_0(x_2,z_1)$, is at least $\Lambda-2\delta\Lambda$.

\emph{Time.} We begin with the ends. We read the points with heights in $(\mu,h_+]$ by increasing height. For each length $\xi$ we keep the least slot in which a chain of $\xi$ of the points that were read can end. (This is patience sorting.) These slots increase with $\xi$, and there are as many of them as a longest chain has points. The next point is higher than all points before it. So it ends a chain of $\xi$ points if and only if $\xi=1$ or its slot is greater than the entry for $\xi-1$. Hence only one entry changes: the slot of the point replaces the least entry that is greater than it, or it becomes a new last entry if there is none. When all points with heights up to $z$ have been read, there are $T_0(\mu,z)$ entries, and between the heights of two points this number stays the same. So one pass gives all intervals of ends. For the starts we do the same in the turned grid, with the points of heights in $(h_-,\mu]$. For each rectangle one more pass over the points of the node gives its span.
\end{proof}

\begin{lemma}[Terms]\label{lem:terms}
Halve a range of heights again and again until a node has at most $m_0\ge1$ points, or only one height; such a node is a \emph{leaf} and keeps all its pairs $x\le z$. Divide the crossings of the other nodes by \cref{lem:cells}. The leaves and rectangles are the \emph{terms}. If there are $m$ points, every pair belongs to exactly one term, there are $\lle1+m/m_0$ of them, every height is a start, an end or the height of a point for $\lle1$ of them, and all are found in $\lle1+m$ time. Afterwards the terms for a given pair or height are found in $\lle1$ time.
\end{lemma}
Here the children of a node $[h_-,h_+]$ are $[h_-,\mu-1]$ and $[\mu,h_+]$, and the points of a node are those with heights in $(h_-,h_+]$. For a leaf these points are also its span, and an event with such a height concerns the leaf. The thresholds $V$ may differ from node to node. \Cref{fig:terms} shows an example. There the values $T_0(x,\mu)$ and $T_0(\mu,z)$ are cut at $0,2,4,\dots,16$ and then at $20,24,28,32$, and all pairs with both values below $8$ are in the low rectangle.
\begin{proof}
A pair $x\le z$ goes down the tree together, until it is in a leaf or $x<\mu\le z$. At each depth the points of the nodes are disjoint sets, and a node that is divided has more than $m_0$ points. So at most $m/m_0$ nodes are divided at each depth. The depth is $O(\log n)$, a divided node has two children and $\lle1$ rectangles, and with the root this gives $\lle1+m/m_0$ terms. Every height is in one node of each depth, and if it is a start, an end or the height of a point or of an event for a term, it is in the interval of the node of this term. So this is the case for $\lle1$ terms, and the spans have $\lle m$ points together. Each node gets the list of its points in the order of the slots from its parent. So by \cref{lem:cells} everything takes $\lle1+m$ time. We keep the tree, and in each node its terms. For a given pair or height we go down one path and test all terms of its nodes.
\end{proof}
\begin{figure}[t]\centering
\begin{tikzpicture}
\draw[fill=black!75,thin] (0,0)--(0,0.7)--(0.7,0.7)--cycle;
\draw[fill=black!75,thin] (0.7,0.7)--(0.7,1.4)--(1.4,1.4)--cycle;
\draw[fill=gray!35,thin] (0,0.7) rectangle (0.7,1.4);
\draw[fill=black!75,thin] (1.4,1.4)--(1.4,2.1)--(2.1,2.1)--cycle;
\draw[fill=black!75,thin] (2.1,2.1)--(2.1,2.8)--(2.8,2.8)--cycle;
\draw[fill=gray!35,thin] (1.4,2.1) rectangle (2.1,2.8);
\draw[fill=gray!35,thin] (0,1.4) rectangle (1.4,2.683);
\draw[fill=white,thin] (0,2.683) rectangle (0.35,2.8);
\draw[fill=white,thin] (0.35,2.683) rectangle (0.817,2.8);
\draw[fill=white,thin] (0.817,2.683) rectangle (1.167,2.8);
\draw[fill=white,thin] (1.167,2.683) rectangle (1.4,2.8);
\draw[fill=black!75,thin] (2.8,2.8)--(2.8,3.5)--(3.5,3.5)--cycle;
\draw[fill=black!75,thin] (3.5,3.5)--(3.5,4.2)--(4.2,4.2)--cycle;
\draw[fill=gray!35,thin] (2.8,3.5) rectangle (3.5,4.2);
\draw[fill=black!75,thin] (4.2,4.2)--(4.2,4.9)--(4.9,4.9)--cycle;
\draw[fill=black!75,thin] (4.9,4.9)--(4.9,5.25)--(5.25,5.25)--cycle;
\draw[fill=black!75,thin] (5.25,5.25)--(5.25,5.717)--(5.717,5.717)--cycle;
\draw[fill=gray!35,thin] (4.9,5.25) rectangle (5.25,5.717);
\draw[fill=gray!35,thin] (4.2,4.9) rectangle (4.9,5.717);
\draw[fill=gray!35,thin] (2.8,4.2) rectangle (4.2,5.717);
\draw[fill=gray!35,thin] (1.75,2.8) rectangle (2.8,4.317);
\draw[fill=white,thin] (0,2.8) rectangle (0.35,3.15);
\draw[fill=white,thin] (0,3.15) rectangle (0.35,3.383);
\draw[fill=white,thin] (0,3.383) rectangle (0.35,3.617);
\draw[fill=white,thin] (0,3.617) rectangle (0.35,4.317);
\draw[fill=white,thin] (0,4.317) rectangle (0.35,4.9);
\draw[fill=white,thin] (0,4.9) rectangle (0.35,5.25);
\draw[fill=white,thin] (0,5.25) rectangle (0.35,5.717);
\draw[fill=white,thin] (0.35,2.8) rectangle (0.817,3.15);
\draw[fill=white,thin] (0.35,3.15) rectangle (0.817,3.383);
\draw[fill=white,thin] (0.35,3.383) rectangle (0.817,3.617);
\draw[fill=white,thin] (0.35,3.617) rectangle (0.817,4.317);
\draw[fill=white,thin] (0.35,4.317) rectangle (0.817,4.9);
\draw[fill=white,thin] (0.35,4.9) rectangle (0.817,5.25);
\draw[fill=white,thin] (0.35,5.25) rectangle (0.817,5.717);
\draw[fill=white,thin] (0.817,2.8) rectangle (1.167,3.15);
\draw[fill=white,thin] (0.817,3.15) rectangle (1.167,3.383);
\draw[fill=white,thin] (0.817,3.383) rectangle (1.167,3.617);
\draw[fill=white,thin] (0.817,3.617) rectangle (1.167,4.317);
\draw[fill=white,thin] (0.817,4.317) rectangle (1.167,4.9);
\draw[fill=white,thin] (0.817,4.9) rectangle (1.167,5.25);
\draw[fill=white,thin] (0.817,5.25) rectangle (1.167,5.717);
\draw[fill=white,thin] (1.167,2.8) rectangle (1.75,3.15);
\draw[fill=white,thin] (1.167,3.15) rectangle (1.75,3.383);
\draw[fill=white,thin] (1.167,3.383) rectangle (1.75,3.617);
\draw[fill=white,thin] (1.167,3.617) rectangle (1.75,4.317);
\draw[fill=white,thin] (1.167,4.317) rectangle (1.75,4.9);
\draw[fill=white,thin] (1.167,4.9) rectangle (1.75,5.25);
\draw[fill=white,thin] (1.167,5.25) rectangle (1.75,5.717);
\draw[fill=white,thin] (1.75,4.317) rectangle (1.983,4.9);
\draw[fill=white,thin] (1.75,4.9) rectangle (1.983,5.25);
\draw[fill=white,thin] (1.75,5.25) rectangle (1.983,5.717);
\draw[fill=white,thin] (1.983,4.317) rectangle (2.217,4.9);
\draw[fill=white,thin] (1.983,4.9) rectangle (2.217,5.25);
\draw[fill=white,thin] (1.983,5.25) rectangle (2.217,5.717);
\draw[fill=white,thin] (2.217,4.317) rectangle (2.567,4.9);
\draw[fill=white,thin] (2.217,4.9) rectangle (2.567,5.25);
\draw[fill=white,thin] (2.217,5.25) rectangle (2.567,5.717);
\draw[fill=white,thin] (2.567,4.317) rectangle (2.8,4.9);
\draw[fill=white,thin] (2.567,4.9) rectangle (2.8,5.25);
\draw[fill=white,thin] (2.567,5.25) rectangle (2.8,5.717);
\draw[->] (0,-0.12)--(5.717,-0.12) node[right,font=\small] {start $x$};
\draw[->] (-0.12,0)--(-0.12,5.717) node[above,font=\small] {end $z$};
\begin{scope}[shift={(6.617,3.9)}]
\draw[fill=white,thin] (0,-0) rectangle (0.35,0.28); \node[right,font=\small] at (0.45,0.14) {44 high rectangles};
\draw[fill=gray!35,thin] (0,-0.55) rectangle (0.35,-0.27); \node[right,font=\small] at (0.45,-0.41) {8 low rectangles, one for each inner node};
\draw[fill=black!75,thin] (0,-1.1) rectangle (0.35,-0.82); \node[right,font=\small] at (0.45,-0.96) {9 leaves};
\end{scope}
\end{tikzpicture}
\caption{The terms for an example with $39$ points and $48$ heights, with $m_0=5$, $V=8$ and with $4$ in place of $M$. A point of the picture is a pair $(x,z)$ with $x\le z$. An event at the height $h$ concerns only the terms that contain a pair with $x<h\le z$. In the high rectangle with the largest score, the scores lie between $25$ and $27$.}\label{fig:terms}
\end{figure}

\subsection{Layers}\label{sec:layers}
A chain through a pair of a high rectangle is long, and we do not store such scores for all pairs. Instead we use the points of a few random ranks. Let $B_0=\lceil B\rceil$ and let $\chi_1,\dots,\chi_Q$ be independent random integers with $\Lg$ uniform bits each, where
\begin{equation}\label{eq:draws}
Q=16(3B_0+20)\Lg^5 .
\end{equation}
They are drawn once, at the very beginning, and all high rectangles use the same ones. No other random bits are used. In a high rectangle with $m_*$ points in its span at birth, the \emph{rank} of a point of the span is the length of a longest chain of the span that ends there. The ranks are the numbers $1,\dots,\Lambda$, and points of equal rank form an antichain. The number $\chi_\gamma$ selects the points of rank $1+(\chi_\gamma\bmod\Lambda)$, or none if there are more than $Mm_*/\Lambda$ of them. The selected points are the $\gamma$-th \emph{layer}. If it is empty, we replace it by a copy of a layer that is not empty. (If all layers are empty, they stay so. Such a rectangle is not dense in the sense below.) So there are always $Q$ layers, counted with repetitions. The points of a layer are \emph{pivots}, and they stay as vertices when the points disappear. So a layer has
\begin{equation}\label{eq:pivots}
W\le Mm_*/\Lambda
\end{equation}
pivots. To find the layers we read the points of the span in the order of the slots, and for each length we keep the least height at which a chain of this length can end. The rank of the next point is one more than the number of entries below its height, and the entries change as in the proof of \cref{lem:cells}. Since $Q\lle1$, all layers of a rectangle are found in $\lle1+m_*$ time, each listed by increasing heights.

For a pivot $p$ and a pair with $x\le p_2\le z$ we have the \emph{offer}
\begin{equation}\label{eq:offer}
\fl(x,p)+\sleg(p,z)\le T(x,z),
\end{equation}
with all scores at the same date. The inequality holds since a chain to $p$ and a chain from $p$ form one chain. If there is equality, $p$ is a \emph{contact} of the pair, and the layer \emph{hits} the pair. A layer may have no offer for a pair.
\begin{definition}[Dense]\label{def:dense}
A high rectangle is \emph{dense} at a date if each of its pairs is hit by at least $(1-\eta)Q$ of its $Q$ layers.
\end{definition}
For the value of one score a single layer that hits would be enough. We ask for more, because later many questions are answered together: then a layer is useful only if it hits several pairs at the same time (\cref{sec:group-boxes}). Layers of random ranks go back to Kociumaka and Seddighin~\cite{KS21}, and the companion paper uses them for the whole array \cp{sec:cube-windows}. In a high rectangle a random rank hits with a probability close to $1$, because by~\eqref{eq:loss} all scores are close to $\Lambda$.

\subsection{One sample for all dates}\label{sec:sample}
Every operation gets an answer; for an assignment this is always the same word, ``done''. A deterministic adversary is a function that gives the next operation from the list of the answers so far. So it knows how many operations there were, and it can compute all of them again. The \emph{true history} is the sequence of events that results if all answers are right. It does not depend on the random numbers, since the right answers do not, and the file is deterministic. So it is fixed before the random numbers are drawn.
\begin{lemma}[Dense cells]\label{lem:dense}
Let $t\le n^B$ operations be given by a deterministic adversary. With probability at least $1-n^{-B_0}$ the following holds in the true history, for the grid and for the turned grid: every high rectangle of every slab, with every birth date and every $V\ge1$, is dense at all dates until more than $\delta\Lambda$ events have concerned it.
\end{lemma}
\begin{proof}
A \emph{case} consists of one of the two grids, two dates, a slab, and heights $x_1\le x\le z\le z_2$. The first date is the birth, the second one the same or a later date. With $\Lambda=T_0(x_1,z_2)\ge1$ we demand
\[ T_0(x,z)\ge(1-2\delta)\Lambda, \]
and that at most $\delta\Lambda$ events between the two dates are in the slab and have a height in $(x_1,z_2]$. The span, the ranks and the layers of a high rectangle depend only on the grid, the slab, the birth, $x_1$ and $z_2$, not on $V$. So by~\eqref{eq:loss} each pair of each high rectangle of the lemma, at each of the dates in question, is one of the cases. We show for one case that it is very unlikely that more than $\eta Q$ layers do not hit $(x,z)$ at the second date, and then we count the cases. The whole history is fixed, and only the numbers $\chi_\gamma$ are random. We may leave the empty layers empty, because copies in their place can only hit more pairs.

\emph{Bad ranks.} We call a rank \emph{bad} if a layer with this rank does not hit the pair at the second date. An event changes a score by at most $1$, so $T(x,z)\ge(1-3\delta)\Lambda$. Take a longest chain for the pair at the second date. At most $\delta\Lambda$ of its points were not there at birth. The others, at least $(1-4\delta)\Lambda$, were in the span at birth. They form a chain, so they have different ranks. If such a point $p$ was selected with all points of its rank, then it is a pivot. It cuts the chain into two parts, so its offer is at least $T(x,z)$, and the layer hits the pair. Moreover, fewer than $\Lambda/M=\delta\Lambda$ ranks have more than $Mm_*/\Lambda$ points and are dropped. So there are at most $5\delta\Lambda$ bad ranks.

\emph{One layer.} Since $\Lambda\le n\le2^\Lg$, each rank is given by at most $2\cdot2^\Lg/\Lambda$ of the $2^\Lg$ possible numbers $\chi_\gamma$. So a layer does not hit the pair with probability at most $\frac2\Lambda\cdot5\delta\Lambda=10\delta$.

\emph{All layers.} The number $\eta Q=16(3B_0+20)\Lg^2$ is an integer; in this proof we call it $\psi$. The layers are independent. The probability that at least $\psi$ of them do not hit the pair is at most
\[ \binom Q\psi(10\delta)^\psi\le\Bigl(\frac{10\mathrm e\,\delta}\eta\Bigr)^\psi\le2^{-\psi}, \]
because $\binom Q\psi\eta^\psi\le(1+\eta)^Q\le\mathrm e^{\eta Q}=\mathrm e^\psi$, and $10\mathrm e\,\delta/\eta=10\mathrm e/(256\Lg^3)<\frac12$.

\emph{Number of cases.} By \cref{lem:file} an assignment has at most $4X\le48n$ events. So there are at most $1+48n\cdot n^{B_0}\le2^{(B_0+1)\Lg}$ dates. There are at most $12n+1\le2^\Lg$ possible values for each end of the slab, and at most $2^\Lg$ for each of the four heights. With the two grids these are at most $2\cdot2^{2(B_0+1)\Lg}\cdot2^{6\Lg}\le2^{(2B_0+9)\Lg}$ cases. Since $\psi\ge(3B_0+20)\Lg$, the sum of the probabilities is at most $2^{-B_0\Lg}\le n^{-B_0}$.
\end{proof}

\paragraph{Why this is enough.} The structures of this paper choose slabs, births and lists of questions, and these choices may depend on the random numbers and on earlier answers. This does no harm, because the lemma speaks about all slabs, dates and pairs. Suppose that its event happens, and that all answers so far were right. Then the events so far are those of the true history. So all high rectangles that were not used for more than $\delta\Lambda$ events are dense, and a structure that is right for dense rectangles gives the right next answer. By induction all answers are right. An adversary with random decisions of its own is a mixture of deterministic ones, so the bound holds for it, too. The adversary may see the answers, but not the running times or the memory, since these depend on the random numbers.

A term is \emph{in use} from its birth until the structure to which it belongs is replaced, both dates included. From now on we \emph{assume} that all high rectangles are dense while they are in use. We have to check only that at most $\delta\Lambda$ events concern a high rectangle while it is in use.

\section{Structures for scores}\label{sec:scores}
Now we need structures from which scores are read directly, also after points have appeared or disappeared. We take them from the companion paper~\cite{AnderssonWhole26}. This section states what they do, and all that we use of them.

\begin{lemma}[Static scores; \cp{lem:static-scores}]\label{lem:static-scores}
Let $p_1,\dots,p_W$ be an antichain of vertices, and let $m$ points be given. One can build in $\lle1+m+W$ time a structure that returns $\ch(p_i,u)$ for any $i$ and any vertex $u\ge p_i$ in $\lle1$ time.
\end{lemma}
The proof is in \cp{app:static}. It is related to the multiple-source shortest paths of Klein~\cite{Klein05} in planar graphs. The scores from one source are longest paths in a grid with $\lle1+m+W$ vertices, where a path comes to a vertex from the west or from the south. By \cref{lem:cut-monge}, at each vertex one number separates the sources that come from the south from those that come from the west. So a recursion over the sources can treat all of them together.

The second lemma is about points that change. If no chain is much longer than $S$, we can keep the whole transfer. If chains are longer, we keep only the legs of an antichain.

\begin{lemma}[Short transfers and legs; after \cp{sec:repair}]\label{lem:general}
Let $S\ge1$ and $\xi\ge0$ be integers, and let $(a,b]\times(h_-,h_+]$ be a rectangle of the grid with $m$ points, of length at most $800\cdot2^\xi S$, in which at most $S$ events follow.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{gen:short} If $\xi=0$, a structure for the transfer $T(x,z)$, $h_-\le x\le z\le h_+$, can be built in $\lle1+m$ time and changed in $\lle S$ time for an event. The change returns the patch of the event as a union of $O(S)$ products.
\item\label{gen:legs} Let $p_1,\dots,p_W$ be an antichain of points at the build, listed by increasing heights. A structure for the legs $\fl(x,p_i)$, $h_-\le x\le(p_i)_2$, and $\sleg(p_i,z)$, $(p_i)_2\le z\le h_+$, can be built in $\lle1+m$ time and changed in $\lle S+(W+1)(1+2^\xi)$ time for an event. The change returns for each $i$ the interval on which each of the two legs changes. The $p_i$ stay fixed when their points disappear.
\end{enumerate}
In both cases a single value is read directly, in every state since the build.
\end{lemma}
\begin{proof}
The companion paper has these two structures for the parts of a \emph{block}, a slab of $S^2$ positions of the unsorted array. It states them as (F1) and (F2) in \cp{sec:repair} and proves them in \cite[\cpn{sec:legs}, \cpn{app:strip} and \cpn{app:static}]{AnderssonWhole26}. We say what is stated there, and why it also holds here.

A \emph{window} of scale $2^\xi S$ is there an interval of keys in which the points of the block have length at most $800\cdot2^\xi S$ at the build. Let $m$ be their number. At most $S$ events follow. (F1) is about the scale $S$. It gives a structure for $T$ that is built in $\tO(1+m)$ time and changed in $\tO(S)$ time. The change returns, for every end $z$, the interval of all starts $x$ with $T\up(x,z)>T\dn(x,z)$, as a function of $z$ with $O(S)$ pieces; so the list of these pieces is written out. (F2) is about the legs of an antichain of $W$ points at the build. It gives a structure that is built in $\tO(1+m)$ time and changed in $\tO(S+(W+1)(1+2^\xi))$ time. The change returns for each $i$ the two intervals.

The paragraph ``What we use of a block and its windows'' in \cp{sec:legs} lists what the proofs use: the length at the build, the antichain of points at the build, so that $W\le m$, and the bound $S$ for the number of the events. They do not use the number of positions in a block, nor how the windows and the antichains were chosen. The numbers of positions and of keys matter only in searches. So we may put the slots $a+1,\dots,b$ in place of the positions of a block, and heights in place of keys. The companion paper uses (F2) only for $\xi\ge1$. For $\xi=0$ we take it with $\xi=1$: a length of at most $800S$ is also at most $1600S$, and the time changes only by a constant factor. There are two more conditions there, $S\ge2$ and $2^\xi\le S$. The proofs of (F1) and (F2) use neither of them. For this paper that does not matter: we use the lemma only in \cref{lem:small}, with $S\ge M$ and, as shown there, $2^\xi\le S$; and for $\xi=0$ we have $2^1\le S$. For~\ref{gen:short} each piece of the function on which the interval of starts is not empty gives one product, and no other pair changes. An event at the height $h$ changes only pairs with $x<h\le z$. So we cut each product to $[h_-,h-1]\times[h,h_+]$ and leave it out if it becomes empty. Then the products contain only pairs with $x\le z$, and their union is the patch.

\emph{All states.} In the companion paper values are read only in the states before and after the last event. But the static scores never change, and everything else is in search trees that are changed by copying paths (\cref{sec:versions}). So a state is given by the roots of these trees. In~\ref{gen:legs} there is a constant number of trees for each of $O(1+2^\xi)$ parts of the rectangle, and there is time to write down all their roots in every event.
\end{proof}

\section{One level}\label{sec:one-level}
In this section we divide the pairs only once. This is enough for $S\ge\sqrt n$ and gives \cref{thm:one-level}. The structure of the first lemma is also the lowest level of the general construction.

\subsection{A small triangle}\label{sec:small}
\begin{lemma}[Small triangle]\label{lem:small}
Let $S\ge M$, and let a slab and a range of heights be given with $m\le2S^2$ points. Take the terms of \cref{lem:terms} with $m_0=S$ and with $V=M\lfloor S/M\rfloor$ in every crossing, and let at most $\lfloor S/M\rfloor$ events follow. There is a structure with the following properties. It is built in $\lle1+m$ time and changed in $\lle S$ time for an event. The scores of every pair in a leaf or low rectangle, and both legs of every pivot, are read directly at every date. An event returns its patch on each leaf and low rectangle that it concerns, as a union of $O(S)$ products, and for each pivot of a high rectangle that it concerns the intervals on which the two legs change. All terms and all pivots of all layers together, with repetitions, are $\lle1+m/S$. At most $\delta\Lambda$ events concern a high rectangle.
\end{lemma}
\begin{proof}
Since $S\ge M$, we have $\frac S2\le V\le S$. The quota is exactly the one that we need: $\lfloor S/M\rfloor=\delta V\le\delta\Lambda$ in a high rectangle, by \cref{lem:cells}. By \cref{lem:terms} there are $\lle1+m/S$ terms, they are found in $\lle1+m$ time, and their spans have $\lle m$ points together. By~\eqref{eq:pivots} a layer has $W\le Mm_*/\Lambda\le2Mm_*/S$ pivots, if the span has $m_*$ points at birth. As there are $Q\lle1$ layers in a rectangle, all layers have $\lle m/S$ pivots together.

Each leaf and each low rectangle gets the short transfer of \cref{lem:general}\ref{gen:short} for its span. This is a structure for all pairs of heights of the span, so in a low rectangle $[x_1,x_2]\times[z_1,z_2]$ we cut each product of a patch to the rectangle. There are still $O(S)$ products. The length of the span at birth is at most $m_0=S$ in a leaf and less than $2V\le2S$ in a low rectangle. In a high rectangle each layer that is not empty gets the legs of \cref{lem:general}\ref{gen:legs}, with the least $\xi\ge0$ such that $\Lambda\le800\cdot2^\xi S$. If $\xi\ge1$, then $\Lambda>400\cdot2^\xi S$. As also $\Lambda\ge V\ge\frac S2$, in all cases $1+2^\xi\le5\Lambda/S$. The points of the span have different heights and contain a chain of $\Lambda$ points, so $\Lambda\le m_*\le2S^2$ and $W+1\le2Mm_*/\Lambda$. In particular $2^\xi<\Lambda/(400S)<S$ for $\xi\ge1$. Hence
\begin{equation}\label{eq:layercost}
(W+1)(1+2^\xi)\le\frac{2Mm_*}\Lambda\cdot\frac{5\Lambda}S=\frac{10Mm_*}S\le20MS\lle S.
\end{equation}
By \cref{lem:general} each term is built in $\lle1+m_*$ time, all together in $\lle1+m$ time. An event concerns $\lle1$ terms, which are found in $\lle1$ time, and each of them is changed in $\lle S$ time. For each term we store the roots after each of its events. So every date can be read.
\end{proof}
The bounds for the time do not need that the rectangles are dense. Because of the quota, \cref{lem:dense} applies to all high rectangles of the lemma.

\subsection{A selector for a layer}\label{sec:pick}
In a leaf or a low rectangle a score is read directly. In a high rectangle we want the largest offer~\eqref{eq:offer} of each layer. We could read the offers of all its pivots, but there may be about $m_*/\Lambda$ of them. The selector of \cref{lem:shared} finds the largest offer in $\lle1$ time, for scores that do not change. So we build it again after every $k_*$ events, and a query corrects its answer for the events since then.

\begin{lemma}[Selector of a layer]\label{lem:pick}
Let a high rectangle of \cref{lem:small} have $W$ pivots in a layer, length $\Lambda$ and $m_*$ points in its span at birth. For every integer $k_*\ge1$ there is a structure for the life of the rectangle in \cref{lem:small}, that is, for at most $\delta\Lambda$ events that concern it. It finds the largest offer~\eqref{eq:offer} of the layer for any pair of the rectangle, or that there is none, in $\lle1+\min(k_*,W)$ time. It is built in $\lle1+W+\Lambda$ time, and an event that concerns the rectangle takes $\lle1+W+\Lambda/k_*$ time, averaged over every initial part of its life. With $k_*=\lceil\Lambda/S\rceil$ a query takes
\begin{equation}\label{eq:pick-time}
\lle1+\min\Bigl(\frac\Lambda S,\frac{m_*}\Lambda\Bigr)\le1+\sqrt{m_*/S}
\end{equation}
time, and an event $\lle S$.
\end{lemma}
The time for the legs themselves is that of \cref{lem:small} and is not included.
\begin{proof}
If $W\le k_*$, a query reads the offers of all pivots, and there is nothing else to do. So let $W>k_*$. Let $[x_1,x_2]\times[z_1,z_2]$ be the rectangle, in the crossing of a node with the division $\mu$; so $x_2<\mu\le z_1$. As at most $\delta\Lambda$ events concern it, at every date the points with heights in $(x_1,z_2]$ have length at most $2\Lambda$.

\emph{Scores that do not change.} We make two selectors by \cref{lem:shared}, both with pivots as rows. The \emph{first} one is for the pivots with $p_2<\mu$, by increasing height. All of them are below every end. The columns are the ends $z\in[z_1,z_2]$, every row is feasible at all of them, and the scores are the second legs $\sleg(p,z)$. The inputs are the starts $x\in[x_1,x_2]$, in increasing order. Input $x$ has the weights $\fl(x,p)$ for the pivots with $p_2\ge x$. These are a suffix of the list, its first element is found by binary search, and it does not decrease with $x$. There may be many more starts than pivots, but the time in \cref{lem:shared} does not depend on the number of inputs. The conditions~\eqref{eq:crossing} and~\eqref{eq:inputs} hold by \cref{lem:cut-monge}. For the number $\Sigma$ let $p,p'$ be neighbours in the list. The difference $\sleg(p,z)-\sleg(p',z)$ does not increase with $z$. So the contribution of the two is its value at $z_1$ minus its value at $z_2$. If $p$ is now the first and $p'$ the last pivot of the list, all contributions add up to
\[ \Sigma=\bigl(\sleg(p',z_2)-\sleg(p',z_1)\bigr)-\bigl(\sleg(p,z_2)-\sleg(p,z_1)\bigr)\le\sleg(p',z_2)\le2\Lambda . \]
The \emph{second} selector is for the pivots with $p_2\ge\mu$. All of them are above every start. So in the turned grid they are below every end, and we take the first selector there. Hence both are built in $\lle1+W+\Lambda$ time. An empty list needs no selector. A selector always works with the legs at the date when it was built. They can still be read, by \cref{lem:small}.

\emph{The log.} For each event since the last build we store at which pairs the legs have changed. By \cref{lem:event-mask} the pairs of a start $x$ and a pivot whose first leg changes form a patch. By \cref{lem:small} it is given as a union of at most $W$ products, one for each pivot. The same is true for the second legs. So by \cref{lem:ends} we can prepare the event in $\lle1+W$ time, such that afterwards for a given $x$, and for a given $z$, the interval of the pivots whose leg changes is read directly. All these changes have the same sign. After $k_*$ events that concern the rectangle we build the selectors again for the present date and empty the log. This takes $\lle1+W+\Lambda$ time and is paid by these $k_*$ events.

\emph{A query.} For the given pair $(x,z)$ we take the pivots with $x\le p_2\le z$, an interval of the list. We cut it at $\mu$ and at both ends of all the intervals that the at most $k_*-1$ events in the log give for $x$ and for $z$. In each of the $O(k_*)$ parts the offers of all pivots have changed by the same number since the last build. So a pivot of this part that was best then is best now. We ask the selector for such a pivot, and read its present offer. The largest of these offers is the answer. If there is no pivot between $x$ and $z$, there is no offer.

\emph{The choice of $k_*$.} Let $k_*=\lceil\Lambda/S\rceil\le1+\Lambda/S$. By~\eqref{eq:pivots} $W\le Mm_*/\Lambda$. This gives the first bound of~\eqref{eq:pick-time}, and the second one holds because the smaller of two numbers is at most the root of their product. An event takes $\lle1+W+\Lambda/k_*$ time, where $\Lambda/k_*\le S$, and $W\lle S$ by~\eqref{eq:layercost}.
\end{proof}
For long chains there are few pivots, and for short ones the selector can be built often. The worst case is in the middle, for $\Lambda$ about $\sqrt{m_*S}$.

\subsection{The structure with one level}\label{sec:one-structure}
\begin{procedure}{The structure for $S\ge\sqrt n$, with $S\ge M$ and $E=\min(\lfloor S/M\rfloor,\lceil n/S\rceil)$}
\pl{0}{\op{Epoch}, at the very beginning and after every $E$ events:}
\pl{1.5}{forget the last epoch; list the present points by slots; choose the terms and layers (\cref{lem:terms}, \cref{sec:layers})}
\pl{1.5}{build the small triangle for all slots and all heights (\cref{lem:small}), and for each layer the selector with $k_*=\lceil\Lambda/S\rceil$ (\cref{lem:pick})}
\pl{0}{\op{Assign}$(h,y)$: \textbf{for} each event of the file (\cref{lem:file}):}
\pl{1.5}{change the terms that the event concerns, then the logs of their layers; \textbf{if} the epoch has had $E$ events: \op{Epoch}}
\pl{0}{\op{Query}$(l,r)$: find the term of the pair $(l-1,r)$}
\pl{1.5}{\textbf{if} it is a leaf or a low rectangle: read its score $T(l-1,r)$}
\pl{1.5}{\textbf{else} return the largest of $0$ and the largest offers of its $Q$ layers (\cref{lem:pick})}
\end{procedure}
In an assignment we first compute all events and write the new slots into the file. Then we carry out the events one after the other in the grid, which has its own copy of the slots. So if an epoch begins in the middle of an assignment, it takes the points that are present after the events so far.

\begin{proof}[Proof of \cref{thm:one-level}]
\emph{Small $S$.} First let $S<M$. Then $n\le S^2<M^2$, so $n\lle1$. We keep only the array, and a query computes its answer by patience sorting. This takes $\lle n\lle1$ time. So let $S\ge M$. Then $E\ge1$.

\emph{Right answers.} The slab of all slots has at most $n\le S^2$ points at every date, so \cref{lem:small} can be used, and at most $E\le\lfloor S/M\rfloor$ events follow until everything is built again. At a query all positions are in the file, so the answer is $T(l-1,r)$ by~\eqref{eq:below-answer}. In a leaf or a low rectangle it is read. In a high rectangle no offer is too large, by~\eqref{eq:offer}. If the rectangle is dense, then at least $(1-\eta)Q>0$ layers hit the pair, and the largest offer is $T(l-1,r)$. By \cref{lem:dense} and the induction behind it, all answers to $t\le n^B$ operations are right with probability at least $1-n^{-B_0}\ge1-n^{-B}$. The numbers $\chi_\gamma$ have $Q\Lg=\polylog n$ bits together.

\emph{Queries.} The term is found in $\lle1$ time. A high rectangle has at most $n$ points in its span, so by~\eqref{eq:pick-time} its $\lle1$ layers take $\lle1+\sqrt{n/S}$ time. This is $\lle\sqrt{n/S}$, since $S\le n$.

\emph{Epochs.} We list the present points by going through the $X\le12n$ slots. By \cref{lem:small} the terms are built in $\lle n$ time. A selector takes $\lle1+W+\Lambda$ time, and $W,\Lambda\le m_*$ if the layer is not empty. So all selectors take $\lle n$ time, too. With the file and the random numbers, preprocessing takes $\lle n$ time.

\emph{Assignments.} By \cref{lem:file} the first $t$ assignments have $\lle t$ events, and the file takes $\lle t$ time for them. An event concerns $\lle1$ terms. It takes $\lle S$ time for the structures of \cref{lem:small}, and $\lle S$ time on average for the selectors by \cref{lem:pick}, in every initial part of an epoch. An epoch that begins after $E$ events is paid by these events, with $\lle n/E$ for each. Here $n/\lceil n/S\rceil\le S$, and $n/\lfloor S/M\rfloor\le2Mn/S\le2MS$ because $n\le S^2$. So $n/E\lle S$, and the first $t$ assignments take $\lle tS$ time together.

\emph{Space.} The file and the copy of its slots have $O(n)$ words, and the events of one assignment are at most $4X$ numbers. Everything else that exists at some moment was written since the start of the present epoch, or by the present query, which gives its space back. This is at most the time for these steps, $\lle n+ES+\sqrt{n/S}\lle n$, because $ES\le n+S\le2n$. All stored numbers are slots, heights, scores, their differences, dates, which are numbers of events in the present epoch and so at most $E\le n$, and sums of polynomially many numbers $\pm1$, so each of them takes $O(1)$ words.

\emph{Every outcome of the random bits.} That the rectangles are dense was used only for the right answers. The bounds for the lengths of chains, for $W$ and for $\Sigma$ hold always, and so do all bounds for time and space. This is part~\ref{main:time} with the numbers of \cref{thm:one-level}. The constants and the powers of $\Lg$ that $\lle$ hides do not depend on $n$ and $S$.
\end{proof}

\paragraph{What the theorem does not give.} The bound for assignments is amortised. For $S<\sqrt n$ the whole grid is not a small triangle any more. It is divided into many slabs, and the rest of the paper is about how scores and maxima pass from slab to slab.

\section{Ordered lists}\label{sec:lists}
From now on we never ask one question alone. We ask a list of questions in order, and we want to pay for the changes only once. This section collects the tools for this: patches seen along a list, tests whether a difference is constant on a box, and descriptions of transfers by few rectangles. Nothing here depends on groups or random numbers.

\subsection{Lists, patches and variation}\label{sec:variation}
A \emph{list of points} $(i,z)$ is \emph{ordered} if neither coordinate decreases along it. A \emph{box} is a product of two intervals; its \emph{first corner} has the least and its \emph{last corner} the largest coordinates. A \emph{list of boxes} is ordered if no coordinate of the last corner of a box is larger than that of the first corner of the next box. So boxes may touch and points may be repeated, and a list stays ordered if the two coordinates are exchanged. We write $\ell$ for the length of a list. A list can be halved only $\lle1$ times (\cref{sec:prelim}, ``Model''), and all values are integers that are polynomial in $n$. The \emph{variation} of an integer function on an interval is the sum of $\lvert\text{value at }z+1-\text{value at }z\rvert$; along a list of points it is the sum of the absolute differences between neighbours of the list. To give a function \emph{by runs} means to list its maximal intervals with constant value.

\begin{lemma}[Patches and lists]\label{lem:patch-list}
\begin{enumerate}[label=(\alph*),nosep]
\item\label{pl:two} A patch contains some but not all feasible pairs of at most two boxes of an ordered list.
\item\label{pl:chain} Along an ordered list of points the pairs in a patch are consecutive. So a sum of $k$ signed patches has variation at most $2k$ along an ordered list of points, also if these points run through several boxes.
\item\label{pl:apply} Let $k$ patches with signs be given that have been prepared by \cref{lem:ends}. For an ordered list of $\ell$ boxes one finds in $\lle1+\ell+k$ time for all but at most $2k$ boxes the constant value of the sum on the feasible pairs of the box.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{pl:chain} If a point of the list lies between two points of the list that belong to the patch, then it lies in the rectangle between them, and by~\eqref{eq:mask} it is in the patch. So the indicator function of the patch is $1$ on consecutive points and $0$ on the others. It changes at most twice.

\ref{pl:two} We show a little more: the patch contains some but not all \emph{pairs}, feasible or not, of at most two boxes. Let three boxes of the list contain pairs of the patch, and take one such pair in the first and one in the third box. The whole second box lies in the rectangle between these two pairs. So it is contained in the patch.

\ref{pl:apply} For one patch give the pair $(s,z)$ the label $-1$, $0$ or $1$ if $s<\underline s(z)$, if $\underline s(z)\le s\le\overline s(z)$, or if $s>\overline s(z)$. The label is $0$ exactly for the pairs of the patch (\cref{lem:ends}), and since $\underline s$ and $\overline s$ do not increase, it does not decrease along an ordered list of points. The corners of all boxes, in order, form such a list. So the first and the last corner have different labels for at most two boxes; we mark these. In every other box all pairs have the same label, and the patch contains the whole box or no pair of it. The boxes with the label $0$ at both corners are consecutive. We find them and the marked boxes by binary search in $\lle1$ time, and add the sign $\xi\in\{1,-1\}$ of the patch to all of them at once: we write $\xi$ at the first and $-\xi$ behind the last one, and nothing if there is no such box. After all patches one pass over the list adds these numbers up.
\end{proof}
Two is the right number. The patch of all pairs with $1\le z\le3$ cuts both of the boxes with $0\le z\le2$ and with $2\le z\le4$.

\begin{lemma}[Products]\label{lem:product-patch}
Let $\omega_i(s)$ be an ordered family and $\sigma(s,z)$ ordered scores, and let $g_i(z)=\max_s(\omega_i(s)+\sigma(s,z))$. Then $g$ is ordered in $(i,z)$, and the least and the greatest best row do not decrease along an ordered list of pairs $(i,z)$. If one of the two factors changes by a patch and both states are ordered, then $g$ changes by a patch of the same sign.
\end{lemma}
Here a patch of the family is a set of pairs $(i,s)$ with $s\ge\fx_i$ that satisfies~\eqref{eq:mask}, and $\fx_i$ and $\zeta$ stay fixed.
\begin{proof}
Row $s$ can be used for $(i,z)$ if $\fx_i\le s$ and $\zeta(s)\le z$. If input $i$ has no row, let $\zeta(\fx_i)$ be the number behind the last column; then no pair $(i,z)$ is feasible, and there is no best row. So in all cases the pair $(i,z)$ is feasible if and only if $\zeta(\fx_i)\le z$, and since $\fx_i$ and $\zeta$ do not decrease, the first line of~\eqref{eq:crossing} holds for $g$.

\emph{Exchange.} Let $i\le i'$ and let $s'<s$, where $s$ can be used for $(i,z)$ and $s'$ for $(i',z')$.
\begin{equation}\label{eq:exchange}
\text{If }z\le z',\text{ then }s'\text{ can be used for }(i,z)\text{ and }s\text{ for }(i',z'),
\end{equation}
because $\fx_i\le\fx_{i'}\le s'<s$ and $\zeta(s')\le\zeta(s)\le z\le z'$. By~\eqref{eq:inputs} and~\eqref{eq:crossing} the two sums do not become smaller together if $s$ and $s'$ are exchanged. So if both rows were best, both are best for both pairs. If $s$ was the least best row of $(i,z)$, or $s'$ the greatest one of $(i',z')$, this is a contradiction. This proves the claim on best rows.

\emph{Order of $g$.} Let $i<i'$ and $z<z'$, let $s$ be best for $(i,z')$ and $s'$ for $(i',z)$. If $s\le s'$, then $\zeta(s)\le\zeta(s')\le z$. So $s$ can be used for $(i,z)$ and $s'$ for $(i',z')$, and~\eqref{eq:crossing} for the rows $s,s'$ gives $g_i(z)+g_{i'}(z')\ge g_i(z')+g_{i'}(z)$. If $s'<s$, then $\fx_i\le\fx_{i'}\le s'<s$. So $s'$ can be used for $(i,z)$ and $s$ for $(i',z')$, and we use~\eqref{eq:inputs}.

\emph{Patches.} As in \cref{lem:change}, $g\up-g\dn\in\{0,1\}$, and $g$ changes at $(i,z)$ if and only if \emph{all} best rows of the higher state use the patch. Let $g$ change at $(i,z)$ and at $(i',z')$ with $i\le i'$ and $z\le z'$. In the higher state let $s$ be the least best row of $(i,z)$ and $s'$ the greatest one of $(i',z')$. Then $s\le s'$ by the second claim. Let $i\le i''\le i'$ and $z\le z''\le z'$.

First, $(i'',z'')$ is feasible. If the family changes, the patch contains $(i,s)$ and $(i',s')$, so also $(i',s)$. Hence $s\ge\fx_{i'}\ge\fx_{i''}$, and $\zeta(s)\le z\le z''$. If the scores change, the patch contains $(s,z)$ and $(s',z')$, so also $(s',z)$. Hence $\zeta(s')\le z\le z''$, and $s'\ge\fx_{i'}\ge\fx_{i''}$.

Second, every best row of $(i'',z'')$ in the higher state lies in $[s,s']$, by the second claim. So it uses the patch: the rectangle between the two pairs $(i,s)$ and $(i',s')$, or between $(s,z)$ and $(s',z')$, belongs to it. Hence $g$ changes at $(i'',z'')$, which is~\eqref{eq:mask}.
\end{proof}
The proof needs \emph{all} best rows of the \emph{higher} state. In the lower state only some best row must use the patch, and it need not be the least or the greatest one.

\subsection{Screens}\label{sec:screens}
A \emph{screen} of a function $\varDelta(i,z)$ gets an ordered list of boxes. For every box it returns a number that is the value of $\varDelta$ on all feasible pairs of the box, or it \emph{flags} the box. A \emph{service} is a procedure that answers an ordered list in one call. It has the \emph{price} $P\ge1$ if a list of length $\ell$ takes $\lle1+\ell+P$ time. A flag does not say that $\varDelta$ is not constant on the box; it says that the screen could not decide. By this definition a screen may flag every box. So whenever a screen is used, we also need a bound on the number of boxes that it flags in one ordered list, and we state it.

\paragraph{Runs from a screen.} A \emph{segment} is a box with only one row or only one column. Let $\varDelta$ be a sum of $k$ signed patches on pairs that are all feasible, and let it have a screen with $\lle k+P$ flags and values on ordered points, both with the price $P$. Then
\begin{equation}\label{eq:runs}
\begin{tabular}{@{}l@{}}
on an ordered list of $\ell$ segments, $\varDelta$ is found by runs in $\lle1+\ell+k+P$ time;\\
there are at most $\ell+2k$ runs, and the sum of their variations is at most $2k$.
\end{tabular}
\end{equation}
The second line is \cref{lem:patch-list}\ref{pl:chain}, for the pairs of all segments in order. For the first line we screen the list, halve the flagged segments, screen all halves in one call, and so on; for a single pair we ask for the value. There are $\lle1$ rounds. After the first one a list has $\lle k+P$ segments. At the end neighbouring runs with the same value are joined.

\begin{lemma}[Signed rectangles]\label{lem:signed}
Let $\varDelta$ be the sum of $e$ signed indicator functions of rectangles, which are given as a list. In $\lle1+e$ time one can prepare $\varDelta$ such that a value $\varDelta(i,z)$ is read, and the question whether $\varDelta$ is constant on a given rectangle is answered, in $\lle1$ time.
\end{lemma}
\begin{proof}
Extend $\varDelta$ by $0$ beyond the first row and column. Let the \emph{mixed difference} at $(i,z)$ be
\[ \varDelta(i,z)-\varDelta(i-1,z)-\varDelta(i,z-1)+\varDelta(i-1,z-1). \]
The indicator function of $[i_1,i_2]\times[z_1,z_2]$ has the mixed differences $1$ at $(i_1,z_1)$ and $(i_2+1,z_2+1)$, $-1$ at $(i_2+1,z_1)$ and $(i_1,z_2+1)$, and $0$ elsewhere. So $\varDelta$ has at most $4e$ mixed differences that are not $0$. We sort them and add up those at the same place.

The value $\varDelta(i,z)$ is the sum of the mixed differences at all $(i',z')$ with $i'\le i$ and $z'\le z$. The \emph{jump} $\varDelta(i,z)-\varDelta(i,z-1)$ is the sum of those at $(i',z)$ with $i'\le i$. We go through the rows in order and keep the jumps of the present row that are not $0$ in a balanced tree over the columns, with sums and with their number. One mixed difference changes one jump. All versions stay readable. So we read a value as a sum of jumps, and we count the jumps of row $i$ in an interval of columns. A second tree does the same with rows and columns exchanged. A third one counts the mixed differences that are not $0$, and the difference of two of its versions gives their number in a rectangle.

$\varDelta$ is constant on $[i_1,i_2]\times[z_1,z_2]$ if and only if row $i_1$ has no jump in $(z_1,z_2]$, column $z_1$ has none in $(i_1,i_2]$, and no mixed difference in $(i_1,i_2]\times(z_1,z_2]$ is different from $0$. These conditions are necessary by subtraction. They are sufficient since the last one gives $\varDelta(i,z)=\varDelta(i_1,z)+\varDelta(i,z_1)-\varDelta(i_1,z_1)$.
\end{proof}

\begin{lemma}[A history of comparisons]\label{lem:history}
Let $\varDelta=\varDelta_1+\dots+\varDelta_q$, where $\varDelta_f$ is prepared as in \cref{lem:signed} and is also a sum of $k_f\ge1$ signed patches. Let $k=k_1+\dots+k_q$. A screen of $\varDelta$ on a list of $\ell$ boxes takes $\lle1+\ell+k$ time and flags $\lle k$ boxes.
\end{lemma}
\begin{proof}
The \emph{hull} of a part of the list is the box from the first corner of its first box to the last corner of its last box. Build a balanced binary tree over the list, in $\lle1+\ell$ time. The hulls of the nodes at one depth form an ordered list.

For each $f$ go down from the root. At a node test by \cref{lem:signed} whether $\varDelta_f$ is constant on the hull. If it is, write its value at the node, for all boxes below, and stop there. If it is not, go on with the two children, or flag the box if the node is a leaf. By the proof of \cref{lem:patch-list}\ref{pl:two}, $\varDelta_f$ is not constant on at most $2k_f$ hulls of one depth, also if pairs that are not feasible count with the value $0$. So at most $1+4k_f$ nodes are visited at each depth, and the descent for $f$ takes $\lle1+k_f\lle k_f$ time. All descents take $\lle k$ time and flag at most $2k$ boxes. At last one pass over the tree adds the numbers on the path to each leaf.
\end{proof}
The list is read once and not once for each $f$. This is important, because $q$ can be as large as $k$.

The next lemma is the reason why lists cost only additively. A list can have to pass through $q$ groups that lie one behind the other. The straight way costs $q\ell$. But where nothing changed, we need not go through the groups.
\begin{lemma}[Long lists]\label{lem:compress}
Let $\varDelta=g^2-g^1$ for two ordered scores with the same feasible pairs, let $g^1$ be read directly, and let $q\ge1$. Suppose a screen of $\varDelta$ flags at most $k$ boxes of any ordered list and takes $\lle1+q\ell+P$ time on $\ell$ boxes, and that the values of $g^2$ on $\ell$ ordered points take $\lle1+q\ell+P$ time. Then there is a screen of $\varDelta$, and a service for the values of $g^2$ on ordered points, that take
\begin{equation}\label{eq:compress}
\lle1+\ell+q(1+k)+P
\end{equation}
time. The new screen flags at most $k$ boxes.
\end{lemma}
\begin{proof}
The new screen tests whole parts of the list first. The hull of a part is defined as in the last proof.
\begin{procedure}{$\op{Screen}$: an ordered list of $\ell$ boxes. Returns a number or a flag for each box.}
\pl{0}{build a balanced binary tree over the list, with all leaves at the same depth (empty leaves are ignored)}
\pl{0}{$\mathcal H:=$ the list that consists of the root}
\pl{0}{\textbf{for} each depth, from the root on:}
\pl{1.5}{give the hulls of the nodes in $\mathcal H$ to the old screen, \emph{in one call}}
\pl{1.5}{a node that is not flagged writes its number for all its boxes}
\pl{1.5}{$\mathcal H:=$ the children of the flagged nodes, in order; at the last depth flag their boxes instead}
\end{procedure}
\noindent The hulls of one depth are an ordered list, and the corners of a hull are corners of boxes of the given list. A number that is right for all feasible pairs of the hull is right for each box in it. After the root the list $\mathcal H$ has at most $2k$ nodes, because at most $k$ nodes of the depth before were flagged. So a depth costs $\lle1+q(1+2k)+P$, and there are $\lle1$ depths. The price $P$ is paid once for each depth and not for each node, and it is not multiplied by $q$. With $\lle1+\ell$ for the tree this is~\eqref{eq:compress}. The boxes flagged at the last depth were flagged by one call of the old screen, so there are at most $k$.

For the values of $g^2$ take the points as boxes. At a point whose box is not flagged, $g^2$ is $g^1$ plus the number. The at most $k$ other points are asked in one call of the old service.
\end{proof}

\subsection{Static scores as signed rectangles}\label{sec:static-index}
To compare the scores of two dates by \cref{lem:signed} we have to write them as sums of few signed rectangles. As many rectangles as there are points are enough.
\begin{lemma}[Static scores as rectangles]\label{lem:static-index}
Let a slab $(a,b]$, a range $[h_-,h_+]$ of heights and the $m$ points in it be given.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{si:all} In $\lle1+m$ time one can prepare the transfer $T(x,z)$, $h_-\le x\le z\le h_+$, so that it is read directly, and describe it, extended by $0$ to $x>z$, as a sum of $\lle1+m$ signed rectangles.
\item\label{si:legs} Let $v_1,\dots,v_p$ be an antichain of vertices of the closed slab with heights $h_-\le h_1<\dots<h_p\le h_+$. In $\lle1+m+p$ time one can prepare the scores $F_i(z)=\ch(v_i,(b,z))$, $h_i\le z\le h_+$, so that they are read directly, and describe them, extended by $0$ to $z<h_i$, as a sum of at most $2m$ signed rectangles in the pairs $(i,z)$.
\end{enumerate}
\end{lemma}
The points in the range are those with heights in $(h_-,h_+]$.
\begin{proof}
\ref{si:all} \emph{Reading.} Let the rank of a height $h$ be the number of points with heights in $(h_-,h]$. A point has a height in $(x,z]$ if and only if its rank is larger than that of $x$ and at most that of $z$. So we may replace heights by ranks. We also replace the slots of the points, in their order, by $m+1,\dots,2m$. The vertices $(m-\xi,\xi)$ for $\xi=0,\dots,m$ form an antichain that lies west of all points. If $x$ and $z$ have the ranks $\xi\le\xi'$, then $T(x,z)$ is the score from $(m-\xi,\xi)$ to $(2m,\xi')$. \Cref{lem:static-scores} with $W=m+1$ returns it.

\emph{Rectangles.} Let $T$ also denote the extended function. For $x=h_-$, $T(h_-,z)$ grows by $0$ or $1$ in each step of $z$, and only at heights of points. A step at $z'$ gives the rectangle $[h_-,h_+]\times[z',h_+]$ with the sign $+$. Now compare the rows $x-1$ and $x$. If $x$ is not the height of a point, they are equal at all $z\ge x$, and they are $0$ at $z<x$. If it is, both are $0$ at $z<x$. At $z=x$ row $x$ has the value $0$ and row $x-1$ the value $1$. For $z\ge x$ the difference $T(x,z)-T(x-1,z)$ is $0$ or $-1$ (\cref{lem:transfer}\ref{tr:unit}), and by the Monge property it does not decrease. So it is $-1$ exactly for $x\le z\le z_x$ with a number $z_x$ that we find by binary search. This gives the rectangle $[x,h_+]\times[x,z_x]$ with the sign $-$. Row $x$ is the first row plus all differences up to $x$. So these at most $2m$ rectangles have the sum $T$.

\ref{si:legs} \Cref{lem:static-scores} gives the scores. Let $F_i$ also denote the extended functions, and let $F_0=0$. For $i\ge2$ consider the difference $F_i-F_{i-1}$. It is $0$ for $z<h_{i-1}$. For $h_{i-1}\le z<h_i$ it is $-F_{i-1}(z)$, and it falls weakly. At $h_i$ it is $-F_{i-1}(h_i)$, since $F_i(h_i)=0$. From $h_i$ on it rises weakly, by \cref{lem:cut-monge}. So its variation, from $0$ on, is $F_i(h_+)-F_{i-1}(h_+)+2F_{i-1}(h_i)$. The variation of $F_1$ is $F_1(h_+)$. The sum over $i$ is
\[ F_p(h_+)+2\sum_{i=2}^{p}F_{i-1}(h_i)\le2m, \]
because $F_{i-1}(h_i)$ counts only points with heights in $(h_{i-1},h_i]$ and $F_p(h_+)$ only points above $h_p$, and these ranges are disjoint. A step by $\pm1$ of row $i$ minus row $i-1$ at the end $z$ is the signed rectangle $[i,p]\times[z,h_+]$. We find all steps by binary search on the falling and on the rising part.
\end{proof}
For example, the slab with the heights $2,1,3$ from west to east has $T(0,z)=0,1,1,2$ for $z=0,\dots,3$. The rows $1,2,3$ give the rectangles $-[1,3]\times[1,1]$, $-[2,3]\times[2,3]$ and $-[3,3]\times[3,3]$. At $(2,3)$ the sum is $2-1=1$, which is $T(2,3)$. At $(3,3)$ it is $2-1-1=0$.

\section{Changing one maximum}\label{sec:maxima}
This section is about a single maximum $g(z)=\max_s(\omega(s)+\sigma(s,z))$. The first subsection keeps $g$ while weights change. The second computes the maxima for new scores from the old optimizer, for a whole list of columns, and it brings the optimizer itself up to date. Rows and columns are always consecutive integers, polynomially many. The weights and scores are polynomial in $n$, too, and a structure is changed only polynomially often. So every number that we store, also the name of a version, takes $O(1)$ words.

\subsection{A live maximum for changes of the weights}\label{sec:live}
Let $g(z)=\max_s(\omega(s)+\sigma(s,z))$ as in \cref{sec:masks}, where every row is feasible at some column and every column has a feasible row. For a row $s$ let
\begin{equation}\label{eq:slack}
\hat\omega(s)=\min_{z\ge\zeta(s)}\bigl(g(z)-\sigma(s,z)\bigr),\qquad \slk(s)=\hat\omega(s)-\omega(s)\ge0,
\end{equation}
and let the \emph{contact} $\con(s)$ be the set of the columns where the minimum is attained. A \emph{witness} is a column $\wit(s)\in\con(s)$. So $\hat\omega(s)$ is the largest weight that row $s$ could have without changing $g$, and the slack says how far the row is from being a best row.
\begin{lemma}[Contact]\label{lem:contact}
For each $s$ the columns with $g(z)-\sigma(s,z)\le\xi$ form an interval, for every number $\xi$. So $\con(s)$ is an interval. Its two ends do not decrease with $s$. Row $s$ is best at $z$ if and only if $\slk(s)=0$ and $z\in\con(s)$.
\end{lemma}
\begin{proof}
Let $\varphi_s(z)=g(z)-\sigma(s,z)$ for $z\ge\zeta(s)$. It is the maximum of the numbers $\omega(s')+\sigma(s',z)-\sigma(s,z)$ over the rows $s'$ that are feasible at $z$. By~\eqref{eq:crossing} such a number does not increase with $z$ if $s'<s$, and it does not decrease if $s'>s$, also when $s'$ becomes feasible. So the numbers with $s'<s$ are at most $\xi$ on a suffix of the columns, those with $s'>s$ on a prefix, and the one with $s'=s$ is constant.

For the ends let $s<s'$, $z\in\con(s)$, $z'\in\con(s')$ and $z'<z$. Since $\zeta(s)\le\zeta(s')\le z'$, all four pairs are feasible, and $\sigma(s,z')+\sigma(s',z)\ge\sigma(s,z)+\sigma(s',z')$. So $\varphi_s(z')+\varphi_{s'}(z)\le\hat\omega(s)+\hat\omega(s')$, and there must be equality: $z'\in\con(s)$ and $z\in\con(s')$. If the first column of $\con(s')$ were less than that of $\con(s)$, we could take these two as $z'$ and $z$, and $z'\in\con(s)$ would be a contradiction. For the last columns, $z\in\con(s')$ is the contradiction.

The last claim holds because $\omega(s)\le\hat\omega(s)\le\varphi_s(z)$, and $s$ is best at $z$ if and only if $\omega(s)=\varphi_s(z)$.
\end{proof}
We keep the name $\varphi_s$ in this section. By the lemma $\varphi_s$ falls and then rises, not strictly.

\begin{lemma}[Live maximum]\label{lem:live}
Suppose that $\sigma$ and $\zeta$ are read directly and that for the initial weights the maximum over any interval of rows at a column is found in $\lle1$ time, with its least and its greatest best row. Then there is a structure for $g$ that returns $g(z)$ and the least and the greatest best row in $\lle1$ time. If the weights change by one on an interval of rows, it is changed in $\lle1$ time and returns the interval of the columns where $g$ changes. Its start costs $\lle1$. Every change makes a new version, and all versions can be read and changed. The initial weights and scores must stay readable.
\end{lemma}
\begin{proof}
\emph{What is stored.} We keep stores (\cref{sec:stores}) for $\omega$, for $g$, for $\slk$ with minima, and for a witness $\wit$ that does not decrease with $s$. Then $\hat\omega(s)=\varphi_s(\wit(s))$, and the ends of $\con(s)$ are found by binary search to both sides of $\wit(s)$ (\cref{lem:contact}). The rows with $z\in\con(s)$ form an interval, the intersection of a prefix and a suffix. Its first and its last row with slack $0$ are the least and the greatest best row at $z$. The store finds them with its minima.

\emph{A change.} Let the weights change by one on the rows $[s_1,s_2]$, and let $\Zs$ be the set of the columns where $g$ changes, an interval by \cref{lem:change}. If $\Zs$ is empty, only $\omega$ and $\slk$ change. In a decrease the present state is the higher one, and $\Zs$ is found by binary search with the least and the greatest best rows. In an increase, $z\in\Zs$ if and only if some row of $[s_1,s_2]$ with slack $0$ has $z$ in its contact. So we take the first row with slack $0$ in $[s_1,s_2]$. If there is none, $\Zs$ is empty. Otherwise its witness is in $\Zs$, and since we can test for each column whether it is in $\Zs$, binary search to both sides finds the ends.

Let a prime denote the state after the change. In an increase $\varphi'_s=\varphi_s+1$ on $\Zs$ and $\varphi'_s=\varphi_s$ elsewhere. So $\hat\omega'(s)=\hat\omega(s)+1$ if $\con(s)\subseteq\Zs$, and $\hat\omega'(s)=\hat\omega(s)$ otherwise. In a decrease $\hat\omega'(s)=\hat\omega(s)-1$ if $\con(s)$ meets $\Zs$, and it does not change otherwise. Since the ends of $\con(s)$ do not decrease, both conditions hold on an interval of rows, which we find by binary search. So $\slk=\hat\omega-\omega$ changes by adding constants on at most two intervals.

\emph{The new witness.} Let $\wit'(s)$ be the column of $\con'(s)$ that is nearest to $\wit(s)$. It does not decrease with $s$, since neither $\wit$ nor the ends of $\con'$ do. To compute it for one row, note that the columns are divided into the part before $\Zs$, $\Zs$, and the part behind it, and that on each part $\varphi'_s-\varphi_s$ is constant. Only the columns $z\ge\zeta(s)$ count, and $\wit(s)$ is one of them. So on each part that has such columns $\varphi'_s$ is least at the one nearest to $\wit(s)$. The best of these at most three columns is in $\con'(s)$, and binary search gives the ends of $\con'(s)$.

It remains to find the rows with $\wit'(s)\ne\wit(s)$. Let $z=\wit'(s)>\wit(s)$. Then $\wit(s)\le z-1$ and $z-1\notin\con'(s)$, so
\begin{equation}\label{eq:valley}
\varphi_s(z-1)\le\varphi_s(z)\qquad\text{and}\qquad\varphi'_s(z-1)>\varphi'_s(z).
\end{equation}
So $\varphi'_s-\varphi_s$ changes between $z-1$ and $z$, and $z$ is the first column of $\Zs$ or the first one behind it. In the same way, if $\wit'(s)<\wit(s)$, then it is the last column of $\Zs$ or the last one before it. For each of these at most four numbers the rows with $\wit'(s)=z$ form an interval. We find it by binary search. When all these intervals are found, with the old witnesses, we write the constant $z$ into each.

\emph{Start.} We show that every initial value is computed in $\lle1$ time when it is needed. This is given for $\omega$ and $g$. For an interval $[s_1,s_2]$ of rows let $\bar g(z)$ be the maximum over its feasible rows. Exchanging two minima gives
\[ \min_{s_1\le s\le s_2}\slk(s)=\min_{z\ge\zeta(s_1)}\bigl(g(z)-\bar g(z)\bigr). \]
Let $s(z)$ be the least best row at $z$ among all rows. It does not decrease. Where it is in $[s_1,s_2]$, the bracket is $0$. We claim that the bracket does not increase with $z$ while $s(z)<s_1$, and does not decrease once $s(z)>s_2$. So its minimum is attained at the first column $z\ge\zeta(s_1)$ with $s(z)\ge s_1$, or at the column before it if that is at least $\zeta(s_1)$, or at the last column if there is no such $z$.

For the claim let $z<z'$. If $s(z')<s_1$, let $s$ be best in $[s_1,s_2]$ at $z$. Both rows $s(z')<s$ are feasible at both columns, and by~\eqref{eq:crossing}
\begin{align*}
g(z)-\bar g(z)&\ge\omega(s(z'))+\sigma(s(z'),z)-\omega(s)-\sigma(s,z)\\
&\ge\omega(s(z'))+\sigma(s(z'),z')-\omega(s)-\sigma(s,z')\ge g(z')-\bar g(z').
\end{align*}
If $s(z)>s_2$, let $s$ be best in $[s_1,s_2]$ at $z'$. It is feasible at $z$, since $s<s(z)$. The same comparison of the rows $s<s(z)$ gives $g(z)-\bar g(z)\le g(z')-\bar g(z')$.

For $s_1=s_2=s$ this search finds a column of $\con(s)$. A binary search finds the first one, which is the initial witness. By \cref{lem:contact} it does not decrease with $s$.
\end{proof}
We call the functions computed in the last step the \emph{initial functions} of the structure. A store reads them where no change has been made.

\subsection{New maxima from an old optimizer}\label{sec:new-maxima}
Let $\sigma,\sigma'$ be ordered scores with all pairs feasible, $\omega,\omega'$ weights, and $g,g'$ the maxima. Let
\begin{equation}\label{eq:diff}
\varDelta(s,z)=\omega'(s)-\omega(s)+\sigma'(s,z)-\sigma(s,z)
\end{equation}
be a sum of at most $k$ signed patches, with a screen that flags $\lle k+P$ boxes and with values on ordered points, both of the price $P$. Let the live maximum of \cref{lem:live} for $\omega$ and $\sigma$ be given. The number of rows and columns does not occur in the following bounds.
\begin{lemma}[New maxima]\label{lem:new-maxima}
\begin{enumerate}[label=(\alph*),nosep]
\item\label{nm:points} For $\ell$ columns one finds $g'(z)$ and the least and the greatest best row in $\lle1+\ell+k+P$ time.
\item\label{nm:runs} If one can get from $\omega+\sigma$ to $\omega'+\sigma'$ by $k$ signed patches such that all states between are ordered, then $g'-g$ has variation at most $2k$, and it is found by runs in $\lle1+k+P$ time.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{nm:points} We describe the search for the least best rows. For the greatest ones only the ties change: then in~(ii) no earlier row is better than row $s_1$, and row $s_2$ is strictly better than every later row, and the same is true for row $s$ at the column $z$ below. Sort the columns and halve the list: solve the middle column of a block first, then go on with the two halves. We work depth by depth.

For a block we have an interval $[s_1,s_2]$ of rows and a private version of the live maximum, with a stored number. The interval lies between the least best rows of the nearest solved columns, so by \cref{lem:winners} it contains the least best row of the new state for every column of the block. Let $z_*$ be the solved column of the block above; for the first block all rows are allowed, and we read $\varDelta(s,z_*)$ as $0$. The version satisfies:
\begin{enumerate}[label=(\roman*),nosep]
\item On $[s_1,s_2]$ its weights are $\omega(s)+\varDelta(s,z_*)$, up to the stored number.
\item With the old scores $\sigma$ and at every column of the block, row $s_1$ is strictly better than every earlier row, and no later row is better than row $s_2$.
\end{enumerate}
Let $z$ be the middle column. To the weight of every row $s$ we add
\begin{equation}\label{eq:clamp}
\varDelta(\bar s,z)-\varDelta(\bar s,z_*),\qquad\bar s=\min(\max(s,s_1),s_2).
\end{equation}
All rows before $s_1$ get the same number as $s_1$, and all behind $s_2$ the same as $s_2$. So (ii) remains true. On $[s_1,s_2]$ the sum of weight and old score at $z$ is now $\omega(s)+\varDelta(s,z)+\sigma(s,z)=\omega'(s)+\sigma'(s,z)$, up to the stored number. By (ii) the least best row that the version returns at $z$ is the least best row $s$ in $[s_1,s_2]$, and this is the least best row of the new state. We also get $g'(z)$.

The half with the smaller columns gets this version and the rows $[s_1,s]$, and the other half gets it with $[s,s_2]$. At $z$ row $s$ is strictly better than all earlier rows, and no later row is better. By~\eqref{eq:crossing} the first remains true at larger columns and the second at smaller ones. So (i) and (ii) hold for both halves, with $z$ as the new $z_*$.

\emph{Time.} At one depth the segments $[s_1,s_2]\times\{z\}$ of all blocks form an ordered list, and so do the segments $[s_1,s_2]\times\{z_*\}$. By~\eqref{eq:runs} we get $\varDelta$ on them by runs in $\lle1+\ell+k+P$ time, and the variations of the functions~\eqref{eq:clamp} for all blocks together are at most $4k$. A function with variation $\xi$ is added by one stored number and $\xi$ changes by one on a suffix of the rows. So a depth has at most $4k$ changes, of $\lle1$ time each, and there are $\lle1$ depths.

\ref{nm:runs} By \cref{lem:change} each of the $k$ steps changes the maxima by one, on an interval of columns. So $g'-g$ is a sum of $k$ signed intervals and has variation at most $2k$. We halve the interval of all columns again and again. An interval $[z',z'']$ with at most two columns is \emph{finished}: we record the values of $g'-g$ at its ends, one by one. A longer one is finished if the following three things hold. Let $[s_1,s_2]$ be the interval from the least best row at $z'$ to that at $z''$ in the old state, and $[s'_1,s'_2]$ the same in the new state.
\begin{enumerate}[label=(\arabic*),nosep]
\item The screen returns a constant for $\varDelta$ on $[s_1,s_2]\times[z',z'']$.
\item It returns a constant for $\varDelta$ on $[s'_1,s'_2]\times[z',z'']$.
\item $g'-g$ has the same value at $z'$ and at $z''$.
\end{enumerate}
We claim that (1)--(3) imply that $g'-g$ is constant on $[z',z'']$. For every column $z$ between, the least best rows of the two states lie in the two intervals. \Cref{lem:hull} uses the argument again, for boxes:
\begin{equation}\label{eq:either}
\text{either the two intervals of best rows overlap, or $g'-g$ is monotone.}
\end{equation}
If they overlap, the two constants are equal, to $\xi$ say. An old best row gives $g'(z)\ge g(z)+\xi$, and a new best row gives $g(z)\ge g'(z)-\xi$. So $g'-g=\xi$. If they do not overlap, then on $[z',z'']$ the function $g$ is the maximum of $\omega+\sigma$ over $[s_1,s_2]$, and by (2) $g'$ is a constant plus the maximum of $\omega+\sigma$ over $[s'_1,s'_2]$. So $g'-g$ is a constant plus the difference of the maxima of the \emph{same} sums over two disjoint intervals of rows. Such a difference is monotone in $z$: by~\eqref{eq:crossing} the interval with the larger rows never loses its advantage, as one sees by comparing its best row at the smaller column with the best row of the other interval at the larger column. A monotone function with equal values at both ends is constant.

\emph{Time.} The boxes in (1) for the intervals of one depth form an ordered list by \cref{lem:winners}, and so do those in (2). So at one depth $\lle k+P$ intervals fail (1) or (2). At most $2k$ intervals fail (3), because $g'-g$ is not constant on them. Hence each depth has $\lle1+k+P$ intervals. The new maxima and best rows at all their ends come from one call of \ref{nm:points}. Two neighbouring columns need no test, since both values are known. At the end neighbouring runs with the same value are joined.
\end{proof}

For a small example let $\sigma=0$ for four rows and two columns, let the weights be $1,0,0,0$, and let the scores of the last two rows grow by one in the second column. Then $g=g'=(1,1)$. But for the last two rows $\hat\omega$ drops from $1$ to $0$, and the first column does not belong to their contact any more. So slacks and witnesses can change although $g$ does not. This must be repaired if the live maximum shall be used again.

\begin{lemma}[Renewal]\label{lem:renew}
Let the situation be as in \cref{lem:new-maxima}\ref{nm:runs}, with $P=1$. Let $\omega'-\omega$ be given as a list of at most $k$ changes by one on intervals, and let $\sigma$ and $\sigma'$ be read directly. Then in $\lle1+k$ time one gets the live maximum for $\omega'$ and $\sigma'$ and the runs of $g'-g$. The new live maximum reads only $\sigma'$, its own stores and their initial functions, and no other older version.
\end{lemma}
The list is needed: if a weight grows by one and all scores of its row fall by one, then $\varDelta=0$ does not show it.
\begin{proof}
The runs of $g'-g$ are \cref{lem:new-maxima}\ref{nm:runs}. We compute the new $\hat\omega$ in the same way, from a second maximum with rows and columns exchanged.

\emph{The exchanged maximum.} For every $z$ we have $g(z)=\max_s(\hat\omega(s)+\sigma(s,z))$: ``$\ge$'' is the definition of $\hat\omega$, and for a best row there is equality. The definition of $\hat\omega$ says
\[ -\hat\omega(s)=\max_z\bigl(-g(z)+\sigma(s,z)\bigr). \]
This is a maximum with $z$ as row, $s$ as column and the weights $-g(z)$. The scores are ordered, because~\eqref{eq:crossing} is symmetric if all pairs are feasible. In this maximum every row $z$ has slack $0$, by the formula for $g(z)$. Its contact is the set of all $s$ with $z\in\con(s)$. The least best row of the old state at $z$ is a witness, and it does not decrease with $z$. So $-g$, $-\hat\omega$, the slack $0$ and these witnesses are initial functions for \cref{lem:live}. They are read from the old live maximum in $\lle1$ time. Hence we have a live maximum for the exchanged problem without any computation. It is temporary.

\emph{The new $\hat\omega$.} The difference of the exchanged problem is
\begin{equation}\label{eq:dual-diff}
\varDelta^*(z,s)=-(g'(z)-g(z))+\varDelta(s,z)-(\omega'(s)-\omega(s)).
\end{equation}
The first term has variation at most $2k$ and values of size at most $k$. So it is a sum of at most $3k$ signed intervals of $z$, and $\varDelta^*$ is a sum of at most $5k$ signed patches. We can take them in an order such that all states between are ordered: from $\omega+\sigma$ we get to $\omega'+\sigma'$ by the given patches, and functions of $s$ alone or of $z$ alone do not matter in~\eqref{eq:crossing}. An ordered list of boxes stays ordered if rows and columns are exchanged. So a screen for $\varDelta^*$ can ask the given screen, and it looks whether one of the two other terms has a jump inside the box. A jump lies inside at most one box of an ordered list. So this screen flags $\lle1+k$ boxes and has the price $1$, if we count $\lle k$ time for the preparation of the jumps. Now \cref{lem:new-maxima}\ref{nm:runs} gives $\hat\omega'-\hat\omega$ by $\lle1+k$ runs. We install $\omega'$, $g'$ and $\slk'=\hat\omega'-\omega'$ by adding constants on $\lle1+k$ intervals in the old stores.

\emph{The new witness.} As in \cref{lem:live} let $\wit'(s)$ be the column of $\con'(s)$ that is nearest to $\wit(s)$. It does not decrease with $s$. We have $\wit'(s)\ne\wit(s)$ if and only if $\varphi'_s(\wit(s))\ne\hat\omega'(s)$. Since $\varphi_s(\wit(s))=\hat\omega(s)$ and $\varphi'_s(z)-\varphi_s(z)=-\varDelta^*(z,s)$, this means
\begin{equation}\label{eq:moved}
-\varDelta^*(\wit(s),s)\ne\hat\omega'(s)-\hat\omega(s).
\end{equation}
To find these rows we halve the interval of all rows. For the rows $[s',s'']$ we screen $\varDelta^*$ on $[\wit(s'),\wit(s'')]\times[s',s'']$ and look whether $\hat\omega'-\hat\omega$ is constant there. If both are constant, one comparison decides for all these rows. Otherwise we go on, and for a single row we read both sides. The boxes of one depth are an ordered list, so $\lle1+k$ of them fail at each depth. We get $\lle1+k$ intervals of rows on which all witnesses move.

On these intervals $\wit'$ takes $\lle k$ different values. For, let $z=\wit'(s)>\wit(s)$. Then~\eqref{eq:valley} holds, with the same proof. So $\varDelta^*(\cdot,s)$ has different values at $z-1$ and at $z$. For each such value $z$ choose one row $s$. The segments $[z-1,z]\times\{s\}$ form an ordered list, because $\wit'$ does not decrease and different values differ by at least one. By \cref{lem:patch-list}\ref{pl:two} at most $10k$ of them contain a change. In the same way there are at most $10k$ values $z=\wit'(s)<\wit(s)$, with the segments $[z,z+1]\times\{s\}$. Now we halve each interval of moved rows until $\wit'$ is equal at both ends. A depth has $\lle1+k$ intervals. For the rows at their ends we need the two ends of $\con'(s)$. These are the least and the greatest best row of the \emph{new} exchanged problem at the column $s$, and one call of \cref{lem:new-maxima}\ref{nm:points} for each depth gives them all. We write the $\lle1+k$ constants into the store for $\wit$.

The new stores are the old ones with $\lle1+k$ marks. The temporary maximum is not used any more, and the next renewal starts from the new stores.
\end{proof}

\section{Many requests, one old optimizer each}\label{sec:rows}
Now an ordered list of requests is given. Each has its own weights, and for each of these there is an old live maximum. We want the present maxima, and we want to pay for the changes only once. We also want to know for which boxes of requests the maximum has changed by a constant. In this section all pairs of rows and columns are feasible. The first subsection says how we achieve this.

\subsection{All pairs feasible}\label{sec:steep}
Let $\Omega=8(n+2)^2$. We extend transfers and legs to all pairs:
\begin{equation}\label{eq:steep}
\begin{aligned}
T(x,z)&=-\Omega\,(x-z)&&\text{for }x>z,\\
\fl(x,p)&=-\Omega\,(x-p_2)&&\text{for }x>p_2,\qquad\quad \sleg(p,z)=-\Omega\,(p_2-z)\ \text{ for }z<p_2 .
\end{aligned}
\end{equation}
The scores $\ch(v,(b,z))$ from a fixed vertex $v$, a \emph{source}, are extended in the same way as $\sleg(v,z)$.
\begin{lemma}[Extension]\label{lem:steep}
\begin{enumerate}[label=(\alph*),nosep]
\item\label{st:ordered} The extended scores are ordered, with all pairs feasible, and an event changes them by a patch, the same one as before.
\item\label{st:offer} Let $x\le z$. Then $\fl(x,p)+\sleg(p,z)\le T(x,z)$ for every vertex $p$ of the slab, and equality is possible only if $x\le p_2\le z$.
\item\label{st:product} Let $a\le a'\le b$, let $v$ be a vertex with $v_1\le a'$, and let $F(x)=\ch(v,(a',x))$ and $F'(z)=\ch(v,(b,z))$ be extended. Let $T$ be the extended transfer of $(a',b]$. Then $F'(z)=\max_x(F(x)+T(x,z))$ over all heights $x$ of a range that contains $v_2$ and $z$. The least best $x$ is at most $z$.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{st:ordered} For ordered scores with all pairs feasible it is enough that the difference of two neighbouring rows does not decrease with the column. For the transfer, $T(x+1,z)-T(x,z)$ is $-\Omega$ for $z\le x$, and $0$ or $-1$ for $z>x$, where it does not decrease by the Monge property. For the first legs, $\fl(x+1,p)-\fl(x,p)$ is $-\Omega$ if $p_2\le x$, and $0$ or $-1$ if $p_2>x$; there we use \cref{lem:cut-monge}. For the second legs we exchange rows and columns: $\sleg(p,z+1)-\sleg(p,z)$ is $\Omega$ if $z<p_2$, and $0$ or $1$ otherwise, so it does not decrease when $p$ moves up. The extension does not depend on the points. So the pairs that change are those of \cref{lem:event-mask}, and by~\eqref{eq:mask} the rectangle between two of them contains only feasible pairs that change.

\ref{st:offer} If $x\le p_2\le z$, this is~\eqref{eq:offer}. Otherwise one of the two terms is at most $-\Omega$ and the other one at most $n$, so the sum is negative, and $T(x,z)\ge0$.

\ref{st:product} First let $z\ge v_2$. The rows $x$ with $v_2\le x\le z$ give $F'(z)\ge0$, by~\eqref{eq:route}. For $x<v_2$ or $x>z$ the sum is negative as before. Now let $z<v_2$. The row $x=z$ gives $-\Omega(v_2-z)=F'(z)$. A row $x<z$ gives $-\Omega(v_2-x)+T(x,z)<F'(z)$, since $T(x,z)\le z-x$. A row $x$ with $z<x\le v_2$ gives $F'(z)$ again, and for $x>v_2$ we have $F(x)\le x-v_2$, so the sum is less.
\end{proof}
All numbers stay polynomial in $n$. A family of profiles $F_i$ of sources $v_i$ that form an antichain is ordered, by \ref{st:ordered}. For all pairs feasible, \cref{lem:product-patch} says: \emph{products of ordered families with ordered scores are ordered, least and greatest best rows do not decrease along an ordered list, and a patch of one factor gives a patch of the product, or no change}.

\subsection{When a change is constant on a box}\label{sec:hull}
Let $F^\circ_i$ and $F_i$ be ordered families of weights, $\sigma^\circ$ and $\sigma$ ordered scores with the same rows, and $g^\circ_i(z)$ and $g_i(z)$ the maxima of $F^\circ_i+\sigma^\circ(\cdot,z)$ and $F_i+\sigma(\cdot,z)$. The sign $\circ$ stands for an old date. For a function with an old and a present state, $\varDelta$ in front of it is the present minus the old one. For a box $[i_1,i_2]\times[z_1,z_2]$ the \emph{hull} $\mathcal W$ is the interval from the least best row at its first corner to that at its last corner, at the present date. The \emph{old hull} $\mathcal W^\circ$ is the same at the old date. For every pair of the box the least best row of a date lies in the hull of this date.

\begin{lemma}[Hull test]\label{lem:hull}
Let $\Xs$ be an interval of rows that contains the hull $\mathcal W$ of a box. Suppose that on the box the maximum over the rows of $\Xs$ alone has changed by a constant $\xi'$, and that $\varDelta g$ has the same value $\xi$ at the first and at the last corner. If
\[ \text{(a) }\ \xi=\xi',\qquad\text{or}\qquad\text{(b) }\ \Xs\cap\mathcal W^\circ=\emptyset, \]
then $\varDelta g=\xi$ on the whole box.
\end{lemma}
\begin{proof}
Let $u_i(z)\le0$ be the old maximum over $\Xs$ minus $g^\circ_i(z)$. The present maximum is attained in $\Xs$, so on the box
\begin{equation}\label{eq:hull}
\varDelta g=\xi'+u .
\end{equation}
(b) All old least best rows lie in $\mathcal W^\circ$. So $u$ is the difference of the maxima of the \emph{same} sums over two disjoint intervals of rows. By~\eqref{eq:crossing} and~\eqref{eq:inputs} the interval with the larger rows never loses its advantage when $i$ or $z$ grows, as in the proof of \cref{lem:new-maxima}\ref{nm:runs}. So $u$ is monotone along every ordered list, in the same direction, and it is equal at the first and at the last corner. Hence it is constant.

(a) Here $u=0$ at both corners. So $\Xs$ contains an old best row $s_1$ of the first corner and an old best row $s_2$ of the last one. Let $s$ be an old best row of a pair $(i,z)$ of the box. If $s\in\Xs$, then $u_i(z)=0$. If $s$ is larger than all rows of $\Xs$, then $s_2<s$. At the last corner row $s_2$ is at least as good as $s$, and the advantage of $s$ over $s_2$ does not grow when we go back to $(i,z)$. So $s_2$ is also an old best row of $(i,z)$, and $u_i(z)=0$. If $s$ is smaller than all rows of $\Xs$, we use $s_1$ and the first corner.
\end{proof}

The lemma is used as follows. Take $\Xs=\mathcal W$. If $\varDelta F=\xi_1$ on $[i_1,i_2]\times\mathcal W$ and $\varDelta\sigma=\xi_2$ on $\mathcal W\times[z_1,z_2]$, the first condition holds with $\xi'=\xi_1+\xi_2$. A test that fails can be charged to a change.
\begin{lemma}[Refusals]\label{lem:refusal}
Suppose that $\varDelta F$ is constant on $[i_1,i_2]\times\mathcal W$ and on $[i_1,i_2]\times\mathcal W^\circ$, that $\varDelta\sigma$ is constant on $\mathcal W\times[z_1,z_2]$ and on $\mathcal W^\circ\times[z_1,z_2]$, and that $\varDelta g$ is equal at both corners. Then (a) or (b) of \cref{lem:hull} holds with $\Xs=\mathcal W$.
\end{lemma}
\begin{proof}
Suppose that (b) fails. Then the two hulls have a common row, so $\varDelta F+\varDelta\sigma$ has the same constant value $\xi'$ on both. At the first corner the present best row in $\mathcal W$ was worth $g-\xi'$ at the old date, so $g^\circ\ge g-\xi'$. The old best row in $\mathcal W^\circ$ is now worth $g^\circ+\xi'$, so $g\ge g^\circ+\xi'$. Hence $\xi=\xi'$, which is (a).
\end{proof}
Only the present hull has to be tested by the algorithm. The old one is needed in \cref{lem:hull}(b), where only its two ends are compared with $\Xs$, and otherwise only for counting: along an ordered list of boxes, the boxes $[i_1,i_2]\times\mathcal W^\circ$ and $\mathcal W^\circ\times[z_1,z_2]$ form ordered lists, too, so by \cref{lem:patch-list}\ref{pl:two} each patch is not constant on at most two of them.

\subsection{Present maxima from old rows}\label{sec:old-row}
\begin{lemma}[Old rows]\label{lem:old-row}
Let $F^\circ_i$ be an ordered family and $\sigma^\circ$ ordered scores, with a live maximum of \cref{lem:live} for each $F^\circ_i$. Let $(i_j,z_j)$, $j=1,\dots,\ell$, be an ordered list of requests, and
\[ H_j(s)=F^\circ_{i_j}(s)+\sigma^\circ(s,z_j),\qquad K_j(s)=H_j(s)+D_j(s) \]
with integer functions $D_j$. Let $s_j$ be the least best row of $K_j$. Suppose that the $s_j$ do not decrease, and that intervals $\Is_j\ni s_j$ are given which form an ordered list, together with $D_j$ on $\Is_j$ by $\nu_j$ runs. Then all $s_j$ and all maxima $K_j(s_j)$ are found in
\[ \lle1+\ell+\sum_j\nu_j+\Theta \]
time, where $\Theta$ is the largest possible sum of variations of $D_j$ on $\mathcal U$ over an ordered list of segments $\{j\}\times\mathcal U$.
\end{lemma}
The number $\Theta$ need not be known, and $D_j$ is never read outside of $\Is_j$. The difficulty is that the old best row of $H_j$ can lie far away from $\Is_j$, where we know nothing.
\begin{proof}
For $j<j'$ the difference $H_{j'}-H_j$ does not decrease with the row, by~\eqref{eq:inputs} and~\eqref{eq:crossing}. Let $q_j$ be the least best row of $H_j$, the \emph{old winner}. The $q_j$ do not decrease. We write $\osc_j(\mathcal U)$ for the maximum minus the minimum of $D_j$ on $\mathcal U$. We solve the middle request of the list first and go on with the two halves, depth by depth. For a block of requests between two solved neighbours $a<b$ let
\[ \mathcal P=[s_a,s_b],\qquad \mathcal Q=[q_a,q_b] , \]
where a missing neighbour is replaced by the first or the last row in both intervals. Let $j$ be the middle request of the block. We replace $\Is_j$ by its intersection with $\mathcal P$, which still contains $s_j$. For the blocks of one depth the intervals $\mathcal P$ form an ordered list, and so do the intervals $\mathcal Q$.

\emph{Case 1: $\mathcal P$ and $\mathcal Q$ meet.} For $\lambda=1,2,4,\dots$ we make a \emph{trial}. In a new version of the live maximum of $F^\circ_{i_j}$ we add to the weights the function that is $D_j$ on $\Is_j$, is continued beyond the two ends of $\Is_j$ with the values at these ends, and is lowered by $\lambda$ outside of $\Is_j$. Then we read the least best row $s$ at the column $z_j$. If $s\in\Is_j$, it is $s_j$, because in $\Is_j$ the sums are those of $K_j$. Suppose that $s\notin\Is_j$, and let $r$ be the end of $\Is_j$ on its side. The sum at $s$ is $H_j(s)+D_j(r)-\lambda$. It is not less than the sum at $s_j$. So
\[ H_j(s)+D_j(r)-\lambda\ge K_j(s_j)\ge K_j(q_j)=H_j(q_j)+D_j(q_j)\ge H_j(s)+D_j(q_j), \]
and $\lambda\le D_j(r)-D_j(q_j)\le\osc_j(\mathcal P\cup\mathcal Q)$. Let $\operatorname{var}_j$ be the variation of $D_j$ on $\Is_j$. A trial makes $\lle\lambda+\operatorname{var}_j$ changes by one. So the trials end, and together they need $\lle1+\nu_j+\operatorname{var}_j+\osc_j(\mathcal P\cup\mathcal Q)$ time.

At one depth, look at three blocks $\beta<\beta'<\beta''$ in case 1. The set $\mathcal P'\cap\mathcal Q'$ of the middle one contains a row that is not less than any row of $\mathcal P\cup\mathcal Q$ and not larger than any row of $\mathcal P''\cup\mathcal Q''$. So the intervals $\mathcal P\cup\mathcal Q$ of every second block form an ordered list, and the numbers $\osc_j(\mathcal P\cup\mathcal Q)$ of a depth have the sum $\le2\Theta$.

\emph{Case 2: they are disjoint.} Then both neighbours exist. This remains so for all smaller blocks, on the same side, since both intervals only become smaller. We look at a block $[l,r]$ in case 2 whose block above was in case 1, and assume $q_r<s_l$. (The first block is in case 1, since there both intervals contain all rows.) The other direction, $s_r<q_l$, is the same with the orders of requests, rows and columns reversed. Then $H=H_l$, and $s_b$ takes the place of $s_a$. Only one thing is not reversed: we still take the least best row of a trial. This is allowed, because the proof uses only that $q_j$ and the solved $s_j$ are best rows and are in order. \Cref{fig:old-row} shows the situation. The plan is this: a trial costs about as much as a number $\Phi$, the potential of its block. When a block is halved, the potentials of the halves add up to at most that of the block plus one oscillation. So over all depths only $\lle\Theta$ is paid. For \emph{all} requests of this block we now use one single row, $H=H_r$, that is, the live maximum of $F^\circ_{i_r}$ at the fixed column $z_r$. For each block $[a,b]\subseteq[l,r]$ we keep a version of it with the sums $Y$ such that
\begin{equation}\label{eq:guard}
\begin{tabular}{@{}l@{}}
$Y=H$ on $\mathcal P=[s_a,s_b]$, up to a stored number, and every row outside of $\mathcal P$\\
has a smaller $Y$ than the nearer end of $\mathcal P$.\end{tabular}
\end{equation}
\begin{figure}[t]\centering
\begin{tikzpicture}[x=0.92cm,y=0.5cm,font=\footnotesize]
\fill[gray!15] (7,-0.1) rectangle (11,4.4);
\draw[->,>=stealth] (0,0)--(13.4,0) node[right] {rows};
\draw[thick] (0,1.5)--(1.2,2.2)--(2.4,3.0)--(3.6,3.7)--(4.8,4.0)--(5.8,3.4)--(7,2.7)--(8,2.2)--(9,2.8)--(10,2.5)--(11,2.4)--(12,2.9)--(13,2.2);
\draw[thick,dashed] (0,-1.3+1.5)--(1.2,0.9)--(2.4,1.7)--(3.6,2.1)--(4.8,2.4)--(5.8,1.8)--(6.95,1.2);
\draw[thick,dashed] (11.05,0.5)--(12,1.0)--(13,0.3);
\draw[<->,>=stealth] (4.8,2.45)--(4.8,3.95); \node[above left] at (4.0,4.0) {$H=H_r$}; \draw[thin] (4.8,3.2)--(5.4,4.35) node[right] {$1+H(q_r)-H(s_l)$};
\foreach \x/\t in {2.4/q_l,4.8/q_r,7/s_l,11/s_r} {\draw (\x,0.1)--(\x,-0.1); \node[below] at (\x,-0.1) {$\t$};}
\node at (9,3.8) {$\mathcal P$};
\end{tikzpicture}
\caption{Entering case 2. The old winners $q_l,\dots,q_r$ lie before the present ones $s_l,\dots,s_r$. Only one old row $H$ is used from now on. It is best at $q_r$, where we know nothing about the changes. So the rows outside of $\mathcal P$ are lowered (dashed) until none of them is better than the nearer end of $\mathcal P$.}\label{fig:old-row}
\end{figure}
Let $E_j=H_j-H$. For $j\le r$ this does not increase with the row. The \emph{potential} of the block is
\begin{equation}\label{eq:potential}
\Phi(a,b)=H(s_b)-H(s_a)+\osc_b(\mathcal P).
\end{equation}
For $s\in\mathcal P$ we have $H(s)-H(s_b)\le H_b(s)-H_b(s_b)\le D_b(s_b)-D_b(s)\le\osc_b(\mathcal P)$, first since $H-H_b$ does not decrease and $s\le s_b$, and then since $s_b$ is best for $K_b$. So
\begin{equation}\label{eq:potential-max}
0\le\max_{s\in\mathcal P}H(s)-H(s_a)\le\Phi(a,b).
\end{equation}

\emph{A trial in case 2.} For $\lambda=1,2,4,\dots$ we add to $Y$, in a new version, two functions: $D_j$ on $\Is_j$, continued with the values at the ends and lowered by $\lambda$ outside of $\Is_j$; and
\[ \max\{E_j(s),\,E_j(s_a)-\lambda\}\ \text{ for }s\in\mathcal P,\ \text{ continued with the values at the ends of $\mathcal P$.} \]
The second one falls by at most $\lambda$ in total, so we list its steps by binary searches. As $\Is_j\subseteq\mathcal P$, for a row outside of $\mathcal P$ no more is added than for the nearer end of $\mathcal P$. By~\eqref{eq:guard} it is not a best row. Let $s$ be the least best row. The trial is \emph{accepted} if $s\in\Is_j$ and $E_j(s)\ge E_j(s_a)-\lambda$. Then the sum at $s$ is $K_j(s)$, up to the stored number, and all rows of $\Is_j$ have at least the sum $K_j$. So $K_j(s)$ is at least the sum at $s_j$, and this is at least $K_j(s_j)$. Hence $s$ is best for $K_j$, and $s\ge s_j$. Also $s_j$ is a best row of the trial, so $s\le s_j$. Therefore $s=s_j$.

Let the trial not be accepted. The sum at $s$ is at least that at $s_j$, and so at least $K_j(s_j)$, which is at least $K_j(s_a)$ and $K_j(s)$. If $E_j(s)<E_j(s_a)-\lambda$, then
\[ H(s)+E_j(s_a)-\lambda+D_j(r')\ge H(s_a)+E_j(s_a)+D_j(s_a) \]
with a row $r'\in\Is_j$, so $\lambda\le\Phi(a,b)+\osc_j(\mathcal P)$ by~\eqref{eq:potential-max}. Otherwise $s\in\mathcal P\setminus\Is_j$, and $K_j(s)-D_j(s)+D_j(r')-\lambda\ge K_j(s)$ gives $\lambda\le\osc_j(\mathcal P)$. So the trials of this request take $\lle1+\nu_j+\operatorname{var}_j+\Phi(a,b)+\osc_j(\mathcal P)$ time.

\emph{Handing over.} The version of the block $[a,b]$, without the trial, is changed for the two halves. For $[a,j]$ all rows above $s_j$ are lowered by $1+\max_{\mathcal P}H-H(s_j)$, and for $[j,b]$ all rows below $s_j$ are lowered by the same number. Then~\eqref{eq:guard} holds for the halves. Since $K_j(s_a)\le K_j(s_j)$ and $E_j$ does not increase, $H(s_a)-H(s_j)\le\osc_j(\mathcal P)$. So with~\eqref{eq:potential-max} the number is at most $1+\Phi(a,b)+\osc_j(\mathcal P)$. Moreover
\begin{equation}\label{eq:potential-sum}
\Phi(a,j)+\Phi(j,b)\le H(s_b)-H(s_a)+\osc_j(\mathcal P)+\osc_b(\mathcal P)=\Phi(a,b)+\osc_j(\mathcal P).
\end{equation}

\emph{Entering case 2.} Let $\mathcal U$ be the interval $\mathcal P\cup\mathcal Q$ of the block above $[l,r]$. It contains $q_l,q_r,s_l$ and $s_r$. We lower the rows before $s_l$ in $H=H_r$ by $1+H(q_r)-H(s_l)$ and those behind $s_r$ by $1+H(q_r)-H(s_r)$. This gives~\eqref{eq:guard}. As $H_r-H_l$ does not decrease and $q_r<s_l$,
\begin{equation}\label{eq:enter}
H(q_r)-H(s_l)\le H_l(q_r)-H_l(s_l)\le D_l(s_l)-D_l(q_r)\le\osc_l(\mathcal U),
\end{equation}
and in the same way $H(q_r)-H(s_r)\le\osc_r(\mathcal U)$. The potential at the beginning is $H(s_r)-H(s_l)+\osc_r(\mathcal P)\le\osc_l(\mathcal U)+\osc_r(\mathcal U)$ by~\eqref{eq:enter}.

\emph{Sum.} For the blocks of one depth the intervals $\mathcal U$ of the blocks above, for every second one, form an ordered list by case 1, also with the requests $l$ or with the requests $r$. (Both halves of a block may enter case 2, so we count each $\mathcal U$ twice.) So the potentials that are created at one depth have the sum $\lle\Theta$, and by~\eqref{eq:potential-sum} the sum grows by at most $\sum_j\osc_j(\mathcal P)\le\Theta$ from a depth to the next. The $\Is_j$ form an ordered list, so the numbers $\operatorname{var}_j$ have at most the sum $\Theta$. There are $\lle1$ depths. So all trials and changes cost $\lle1+\ell+\sum_j\nu_j+\Theta$. A shift by a number $\xi$ is made as $\xi$ changes by one, each in $\lle1$ time by \cref{lem:live}.
\end{proof}

\begin{lemma}[Changes along intervals]\label{lem:along}
Let $F^\circ,F$ and $\sigma^\circ,\sigma$ be as in \cref{sec:hull}, with live maxima for all $F^\circ_i$. Suppose that one can get from the old to the present state by $k$ signed patches of $F$ and $\sigma$, through ordered states, and by adding one constant to all weights. Let $\varDelta\sigma$ have a service with the price $P$, with at most $P$ flags. Let an ordered list of $\ell$ boxes $\{i_j\}\times\Zs_j$ be given, and an ordered list of intervals $\Is_j$ of rows such that $\Is_j$ contains the least best rows of $g_{i_j}$ at all columns of $\Zs_j$. Let $\varDelta F_{i_j}$ on $\Is_j$ be given by runs, $\nu$ in total.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{al:points} If each $\Zs_j$ is a single column, then all maxima $g_{i_j}$ and their least best rows are found in $\lle1+\ell+\nu+k+P$ time.
\item\label{al:runs} In general $\varDelta g_{i_j}$ is found on all $\Zs_j$ by runs, at most $\ell+2k$ of them, in $\lle1+\ell+\nu+k+P$ time.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{al:points} We use \cref{lem:old-row} with $D_j=\varDelta F_{i_j}+\varDelta\sigma(\cdot,z_j)$. The second part comes by runs from~\eqref{eq:runs}, with at most $\ell+2k$ runs. A constant has no variation, so $\Theta\le2k$ by \cref{lem:patch-list}\ref{pl:chain}.

\ref{al:runs} By \cref{lem:product-patch} $\varDelta g$ is a constant plus a sum of $k$ signed patches, so along the list it has variation at most $2k$. We first join neighbouring runs of $\varDelta F_{i_j}$ with the same value. Then we halve the intervals $\Zs_j$ again and again, all at the same time; the column where we cut is an end of both halves. First we solve the first columns of all $\Zs_j$ by \ref{al:points}, with the intervals $\Is_j$. Then we solve the last columns in a second call, with the part of $\Is_j$ from the best row just found on. At each later depth we solve the columns in the middle. Their intervals of rows are cut at the best rows of both ends, so they form an ordered list. An interval $[z',z'']$ with at most two columns is finished: both values are known, and we record them separately. A longer interval is finished if $\varDelta g_{i_j}$ is equal at both ends, $\varDelta F_{i_j}$ is constant on the hull $\mathcal W$, the service returns a constant for $\varDelta\sigma$ on $\mathcal W\times[z',z'']$, and \cref{lem:hull} applies with $\Xs=\mathcal W$. The old least best rows come from the old live maxima. By \cref{lem:refusal,lem:patch-list} at each depth $\lle k+P$ intervals are not finished. At the end we join neighbouring runs.
\end{proof}

\subsection{A single column}\label{sec:one-column}
\begin{lemma}[One column]\label{lem:one-column}
Let $p$ run through $W$ pivots, by increasing heights, and let $z$ be a fixed end. Let $W\ge1$. If the old legs are read directly, then in $\lle1+W$ time one can build a structure with the following property. Let $x_1\le\dots\le x_\ell$ be sites, and let $\varDelta\fl$ and $\varDelta\sleg$ be sums of $k$ signed patches with services of the price $P$, with at most $P$ flags. Then the largest $\fl(x_j,p)+\sleg(p,z)$ over all $p$, and the least $p$ where it is attained, are found for all $j$ in $\lle1+\ell+k+P$ time.
\end{lemma}
\begin{proof}
The structure is the selector of \cref{lem:shared} with the pivots as rows, the sites as inputs, the weights $\fl^\circ(x,p)$, and the scores $\sleg^\circ(p,z)$ with the only column $z$. The family is ordered by \cref{lem:steep}\ref{st:ordered}. Since there is only one column, $\Sigma=0$.

For the requests we halve the list. By \cref{lem:product-patch} the least best pivots do not decrease with $j$. So at each depth we have an ordered list of intervals $\Is_j$ of pivots, between the results of the solved neighbours. On the segments $\{x_j\}\times\Is_j$ and $\Is_j\times\{z\}$ we find $\varDelta\fl$ and $\varDelta\sleg$ by runs, with~\eqref{eq:runs}. This cuts all $\Is_j$ into $\le2\ell+4k$ parts on which both are constant. In each part the old selector finds the best pivot, and we compare the present values. There are $\lle1$ depths.
\end{proof}

\section{Passing one group}\label{sec:group}
In this section a slab is cut into groups, and profiles pass from group to group. We compare the present date with an old one, the last \emph{save}. We say what must be known at a save, and then we pass a list of questions through one group.

\subsection{Calculations}\label{sec:calculation}
\begin{definition}[Calculation]\label{def:calculation}
A \emph{calculation} consists of a slab, a range $[h_-,h_+]$ of heights, cuts that divide the slab into \emph{groups} $1,\dots,t$ from west to east, and \emph{names} $i$ in an order. We write $T_f$ for the extended transfer of group $f$ on the range. Name $i$ has a \emph{first cut} $f_i$ and \emph{profiles} $F^f_i(z)$ on the range for $f_i\le f\le t$, and
\begin{equation}\label{eq:pass}
F^f_i(z)=\max_x\bigl(F^{f-1}_i(x)+T_f(x,z)\bigr)\qquad(f>f_i),
\end{equation}
where $x$ runs through the whole range. We demand:
\begin{enumerate}[label=(\roman*),nosep]
\item For each $f$ the names with $f_i\le f$ are a suffix of the order.
\item For each $f$ the profiles $F^f_i$ form an ordered family at every date, and an event changes it by at most three signed patches through ordered families.
\item Profiles grow by at most $\Omega$ from a height to the next and do not fall, and the least best $x$ in~\eqref{eq:pass} is at most $z$. It is the \emph{site} of $(i,z)$ in group $f$.
\end{enumerate}
\end{definition}
There are two kinds. In a \emph{leg calculation} the names are the vertices $v_1,\dots,v_p$ of an antichain, the \emph{sources}, by increasing heights, and $F^f_i(z)$ is the extended score from $v_i$ to $(a_f,z)$, where $a_f$ is the slot of cut $f$. Here $f_i$ is the group that contains $v_i$; a source on a cut belongs to the group west of it, and one on the western border to group $1$. Higher sources lie further west, so (i) holds. (ii) is \cref{lem:steep}\ref{st:ordered}, with one patch, and \eqref{eq:pass} and (iii) are \cref{lem:steep}\ref{st:product}. The profile $F^{f_i}_i$ behind the first group is a leg inside of this group. We call it the \emph{starting leg} of $i$. In a \emph{low calculation} all names have the first cut $0$; it is described in \cref{sec:low}.

An event \emph{concerns} a calculation if it lies in its slab and has a height in $(h_-,h_+]$. All other events change nothing.

\paragraph{Terms.} For each group the pairs $x\le z$ of the range are divided into \emph{terms} $\Xs\times\Zs$, products of an interval of sites and an interval of ends. A \emph{leaf} is $\Xs=\Zs=[h,h']$ and also contains its pairs $x>z$. In all other terms every site is smaller than every end. Each term belongs to a node of a binary tree of intervals of heights, and $\Xs$ and $\Zs$ lie in the interval of the node. The tree has $\lle1$ depths, the nodes of one depth are disjoint, and each has $\lle1$ terms. So an end is in $\lle1$ terms, and so is a site, and we find these terms by going down the tree. A term is \emph{ordinary} if $T_f$ is used as a whole, or \emph{high}. A high term has $Q$ layers of pivots, and it is dense at all dates in question (\cref{def:dense}). A layer without pivots makes no offer and hits no pair. We leave it out everywhere, and only count it among the layers that miss a pair. We always extend scores by~\eqref{eq:steep}. For a high term and a layer let
\begin{equation}\label{eq:two-products}
w_i(p)=\max_{x\in\Xs}\bigl(F^{f-1}_i(x)+\fl(x,p)\bigr),\qquad g_i(z)=\max_p\bigl(w_i(p)+\sleg(p,z)\bigr)\quad(z\in\Zs).
\end{equation}
By \cref{lem:steep}\ref{st:offer} $g_i(z)\le F^f_i(z)$. All pairs of $\Xs\times\Zs$ are feasible, so contacts are as in \cref{sec:layers}.

\paragraph{The desk.} At a save, the following is prepared. We call it the \emph{desk} of the calculation, and we mark its functions with $\circ$.
\begin{enumerate}[label=(D\arabic*),nosep]
\item\label{de:profiles} All profiles $F^{f\circ}_i$ are read directly, and so is $T_f^\circ$ on ordinary terms, and both legs of all pivots.
\item\label{de:live} For each ordinary term and each name $i$ with $f_i<f$ there is a live maximum for $F^{f-1,\circ}_i+T^\circ_f$ on $\Xs\times\Zs$. For each layer of a high term and each such name there are two live maxima for~\eqref{eq:two-products}, one for $w^\circ_i$ with the pivots as columns, and one for $g^\circ_i$ with the pivots as rows.
\item\label{de:edges} For each layer of a term with $\Zs=[c_0,c_1]$ there are the two structures of \cref{lem:one-column} for the columns $c_0$ and $c_1$.
\end{enumerate}
If no name has $f_i<f$, group $f$ needs nothing of \ref{de:live} and \ref{de:edges}. The desk can be read until the next save. A live maximum goes on reading the weights, the scores and the selector with which it was started; so these are kept as long as it is used.

From the desk, the old site of any $(i,z)$ is found in $\lle1$ time: we take the least site that reaches $F^{f\circ}_i(z)$ in one of the $\lle1$ terms and all their layers. \Cref{lem:contacts}\ref{co:hit} below, without neighbours, shows that a layer that hits gives the right one.

\paragraph{Helpers.} Let $k\ge1$ events have concerned the calculation since the save. Changes $\varDelta$ are from the save to the present date. Every smaller object whose change we need has a \emph{helper}, a service on ordered lists that gives present values and a screen of the change (\cref{sec:screens}). There are helpers for $T_f$ on each ordinary term, for the two legs of each layer, and for the starting legs in each group. The helper $c$ has the price $P_c$ and at most $C_c\le P_c$ flags, and $k_c$ events concern its object. If $k_c=0$, nothing has changed, and we use the change $0$ and ask no helper. A term is \emph{marked} if an event concerns it. The events lead to the marked terms, $\lle k$ in number.

\subsection{Edge contacts}\label{sec:contacts}
Fix a group $f$, a pair $(i,z)$ and its present site $x$. Suppose that two pairs $(i_-,z_-)$ and $(i_+,z_+)$ with
\[ i_-\le i\le i_+,\qquad z_-\le z\le z_+ \]
have been solved in this group, with the present sites $x_-$ and $x_+$. So $x\in[x_-,x_+]$. Let $\Xs\times\Zs$ be a term, $\Zs=[c_0,c_1]$, with $z\in\Zs$ and $\Xs\cap[x_-,x_+]\ne\emptyset$. We want to use it for $(i,z)$ and look only at sites in $[x_-,x_+]$, because only there we know $\varDelta F_i$. For a high term we use only the pivots between two contacts:
\begin{equation}\label{eq:edge-contacts}
\begin{tabular}{@{}l@{}}
if $x_-\in\Xs$, let $p_-$ be the first contact of $(x_-,\max(z_-,c_0))$;\\
if $x_+\in\Xs$, let $p_+$ be the first contact of $(x_+,\min(z_+,c_1))$.
\end{tabular}
\end{equation}
If a contact that we need does not exist, we do not use the layer. If $x_-\notin\Xs$ or $x_+\notin\Xs$, let $p_-$ or $p_+$ be the first or the last pivot. One or both of the solved pairs may be missing; then there is no condition on this side.

\begin{lemma}[Edge contacts]\label{lem:contacts}
At the present date the following holds.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{co:ordinary} For every term, the least best $x\in\Xs$ of $F^{f-1}_i(x)+T_f(x,z)$ lies in $[x_-,x_+]$.
\item\label{co:pivot} In a layer that is used, $p_-\le p_+$, and the least best pivot for $g_i(z)$ lies in $[p_-,p_+]$.
\item\label{co:site} For each pivot $p\in[p_-,p_+]$ the least best site for $w_i(p)$ lies in $[x_-,x_+]$.
\item\label{co:hit} If the site $x$ of $(i,z)$ is in $\Xs$ and the layer hits $(x,z)$, then $g_i(z)=F^f_i(z)$, the least best pivot is the first contact of $(x,z)$, and the least best site for this pivot is $x$.
\end{enumerate}
\end{lemma}
\begin{proof}
We write $F$ for $F^{f-1}$ and $T$ for $T_f$.

\ref{co:ordinary} Suppose $x_-\in\Xs$. Every $y<x_-$ is worse than $x_-$ for $(i_-,z_-)$, and so for $(i,z)$, since the family and $T$ are ordered. If $x_-\notin\Xs$, then $\Xs$, an interval that meets $[x_-,x_+]$, lies above $x_-$. For the upper bound a site $y>x_+$ is not better than $x_+$ for $(i,z)$.

\ref{co:site} \emph{Lower bound.} Let $x_-\in\Xs$ and $v=\max(z_-,c_0)\le z$. For $y\in\Xs$ with $y<x_-$ we have as in \ref{co:ordinary}
\begin{equation}\label{eq:at-edge}
F_i(y)+T(y,v)<F_i(x_-)+T(x_-,v)=F_i(x_-)+\fl(x_-,p_-)+\sleg(p_-,v).
\end{equation}
The left side is at least $F_i(y)+\fl(y,p_-)+\sleg(p_-,v)$, by \cref{lem:steep}\ref{st:offer}. So $y$ is worse than $x_-$ for $w_i(p_-)$, and also for $w_i(p)$ with $p\ge p_-$, since the first legs are ordered. \emph{Upper bound.} Let $x_+\in\Xs$ and $v=\min(z_+,c_1)\ge z$. In the same way a site $y>x_+$ is not better than $x_+$ for $w_i(p_+)$, and then not for $w_i(p)$ with $p\le p_+$.

\ref{co:pivot} \emph{Lower bound.} Let $x_-\in\Xs$, let $p<p_-$, and let $y$ be best for $w_i(p)$. If $y\ge x_-$, then
\[ \fl(x_-,p)+\sleg(p,v)<\fl(x_-,p_-)+\sleg(p_-,v), \]
since $p_-$ is the \emph{first} contact of $(x_-,v)$. From $x_-$ to $y$ and from $v$ to $z$ the higher pivot $p_-$ gains at least as much as $p$. So $p$ is worse than $p_-$ for the site $y$ and the end $z$, and $w_i(p)+\sleg(p,z)<w_i(p_-)+\sleg(p_-,z)$. If $y<x_-$, then by~\eqref{eq:at-edge} $w_i(p)+\sleg(p,v)\le F_i(y)+T(y,v)<w_i(p_-)+\sleg(p_-,v)$, and again $p_-$ gains at least as much from $v$ to $z$. \emph{Upper bound.} Let $x_+\in\Xs$, $p>p_+$, and $y$ best for $w_i(p)$. With $v=\min(z_+,c_1)$ the same two cases, $y\le x_+$ and $y>x_+$, give $w_i(p)+\sleg(p,z)\le w_i(p_+)+\sleg(p_+,z)$, now going back from $x_+$ to $y$ and from $v$ to $z$. So $p$ is not the \emph{least} best pivot.

\emph{Order.} Let $(x,z)$ and $(x',z')$ be pairs of the term with $x\le x'$, $z\le z'$ and with first contacts $p$ and $p'$. If $p'<p$, then by~\eqref{eq:crossing} for both legs the offers of $p'$ for $(x,z)$ and of $p$ for $(x',z')$ have at least the sum $T(x,z)+T(x',z')$, so $p'$ is a contact of $(x,z)$, a contradiction. So
\begin{equation}\label{eq:contact-order}
\text{first contacts do not decrease along an ordered list of pairs.}
\end{equation}
This gives $p_-\le p_+$ if both are contacts, and otherwise it is clear.

\ref{co:hit} Let $p$ be the first contact of $(x,z)$. Its offer is $F_i(x)+T(x,z)=F^f_i(z)$, so this is $g_i(z)$. Let $p'\le p$ be the least best pivot and $x'$ the least best site for $w_i(p')$. Then $F_i(x')+T(x',z)\ge F^f_i(z)$, so $x'$ is a best site, and $x'\ge x$. Least best sites do not decrease with the pivot, and for $p$ the site $x$ is best. So $x'\le x$. Hence $x'=x$, and $p'$ is a contact of $(x,z)$. So $p'=p$.
\end{proof}
Part \ref{co:site} is the reason for the choice~\eqref{eq:edge-contacts}: for the pivots in $[p_-,p_+]$ the function $w_i$ can be computed although $\varDelta F_i$ is known only in $[x_-,x_+]$. \Cref{fig:contacts} shows an example.
\begin{figure}[t]\centering
\begin{tikzpicture}[x=0.62cm,y=0.42cm,font=\footnotesize]
\draw[gray!60] (0,0) rectangle (13,11);
\fill[gray!12] (0,1) rectangle (13,5); \fill[gray!25] (0,2) rectangle (13,3.6);
\fill[gray!12] (0,7) rectangle (13,10);
\node[left] at (0,2) {$x_-$}; \node[left] at (0,3.6) {$x_+$};
\node[right] at (13,3) {$\Xs$}; \node[right] at (13,7) {$c_0$}; \node[right] at (13,10) {$c_1$}; \node[right] at (13,8.5) {$z$};
\draw[dashed] (0,2)--(13,2) (0,3.6)--(13,3.6) (0,7)--(13,7) (0,8.5)--(13,8.5) (0,10)--(13,10);
\foreach \x/\y in {11/1.6,2/9.6} \draw[fill=white] (\x,\y) circle (2.2pt);
\foreach \x/\y in {9.2/3,7.6/4.4,6/5.6,4.2/7.6} \fill (\x,\y) circle (2.2pt);
\node[below right] at (9.2,3) {$p_-$}; \node[below left] at (4.2,7.6) {$p_+$};
\draw[thick] (0,2) .. controls (4,2.1) and (7,2.4) .. (9.2,3) .. controls (10.5,4.5) and (12,6) .. (13,7);
\draw[thick] (0,3.6) .. controls (1.5,4) and (3,6) .. (4.2,7.6) .. controls (7,9) and (10,9.6) .. (13,10);
\draw[thick,dotted] (0,2.9) .. controls (3,3.2) and (5,4.2) .. (6,5.6) .. controls (8,7) and (11,8) .. (13,8.5);
\end{tikzpicture}
\caption{Edge contacts in a high term with $z_-<c_0$ and $z_+>c_1$. The two solid paths belong to the solved neighbours. They have been moved to the ends $c_0$ and $c_1$, and $p_-$ and $p_+$ are their first pivots. For a pair between them only the full pivots and the sites in the dark strip are needed (dotted path).}\label{fig:contacts}
\end{figure}

\paragraph{Lost layers.} A layer is lost for a pair if it missed a neighbour, or a neighbour of a neighbour, and so on. We count the pairs that can be reached in this way. A solved pair \emph{reports} its site $x$ and, if $(x,z)$ is in a high term, for each layer the first contact of $(x,z)$ or that there is none. For $z_-\ge c_0$ the contact $p_-$ in~\eqref{eq:edge-contacts} is one that $(i_-,z_-)$ has reported; for $z_-<c_0$ we find it by \cref{lem:one-column} at the column $c_0$. For $p_+$ it is the same. A layer that is not used for a pair, or does not hit it, reports nothing. The pairs of a list are solved in rounds, and the neighbours of a pair are the nearest pairs below and above it that were solved in an earlier round. So of the pairs that are reached from $(i,z)$ by going to a neighbour again and again, at most two were solved in each round: the nearest ones below and above $(i,z)$. If there are $\psi$ rounds before that of $(i,z)$, then each layer that is not used for $(i,z)$ does not hit one of at most $6\psi$ pairs that can be named before: for each of these $2\psi$ solved pairs the pair itself and the pairs of its site with $c_0$ and $c_1$. Hence at most $6\psi\eta Q$ layers are lost, and at most $\eta Q$ more do not hit $(x,z)$ itself, if it is in the term. Lists have at most $n^{O(1)}$ elements, and at each place at most two halvings follow one another. So $\psi\le\kappa\Lg$ with a constant $\kappa\ge1$, and for large $n$
\begin{equation}\label{eq:lost}
\text{at most $7\kappa\Lg^{-2}Q\le\tfrac18Q$ layers are lost for a pair $(i,z)$ or do not hit $(x,z)$.}
\end{equation}
From here to the end of \cref{sec:limits} let $n$ be so large that this holds; how large depends on $B$ only. \Cref{thm:below} treats smaller $n$ separately.

\subsection{Who pays for a patch}\label{sec:charge}
By (ii) the family $F^{f-1}$ has changed by at most $3k$ patches since the save. We may not count all of them again in each term. Let an ordered list of pairs or boxes be given, and for a term let $\mathcal N$ be the smallest interval of names that contains the names of all pairs of the list with $z\in\Zs$, or of all boxes of the list with $[z_1,z_2]\subseteq\Zs$. Let $k_{\mathrm t}$ be the number of events that concern the term plus the number of the patches of $F^{f-1}$ that contain some but not all pairs of $\mathcal N\times\Xs$.
\begin{lemma}[Charging]\label{lem:charge}
The sum of $k_{\mathrm t}$ over all terms whose ends are asked is $\lle k$. On $\mathcal N\times\Xs$ the family changes by $k_{\mathrm t}$ patches, through ordered families, and by adding one constant to all weights.
\end{lemma}
\begin{proof}
An event concerns $\lle1$ terms. The nodes of one depth are disjoint. So in the order of these nodes the products of $\mathcal N$ and the interval of the node form an ordered list of boxes. A patch contains some but not all pairs of at most two of them (\cref{lem:patch-list}\ref{pl:two}). If it contains some but not all pairs of $\mathcal N\times\Xs$, then the same is true for the larger box of the node. There are $\lle1$ depths and $\lle1$ terms in a node. A patch that contains all pairs of $\mathcal N\times\Xs$ adds a constant there, and one that contains none adds nothing.
\end{proof}
The same count applies to $w_i(p)$ for a layer and to the products: on the names $\mathcal N$ they change by at most $k_{\mathrm t}$ patches and one constant, by \cref{lem:product-patch}.

\subsection{Points}\label{sec:group-points}
\begin{lemma}[Points in one group]\label{lem:group-points}
Let an ordered list of $\ell$ pairs $(i,z)$ be given, each with two solved neighbours as in \cref{sec:contacts}, or with missing ones, such that between two pairs of the list there is a solved one that is the upper neighbour of the first and the lower neighbour of the second, or two such in order. Let $\varDelta F^{f-1}_i$ on $[x_-,x_+]$ be given by runs, $\nu$ for all pairs together. Then the present values $F^f_i(z)$, the sites and the reports of all pairs are found in
\begin{equation}\label{eq:group-points}
\lle1+\ell+\nu+k+\sum_cP_c
\end{equation}
time, where $c$ runs through the helpers of this group.
\end{lemma}
\begin{proof}
For each pair we go through the $\lle1$ terms with $z\in\Zs$ and $\Xs\cap[x_-,x_+]\ne\emptyset$. We treat all pairs that use the same term together. The intervals $[x_-,x_+]$ of different pairs form an ordered list.

\emph{Ordinary terms.} We use \cref{lem:along}\ref{al:points} with the rows $\Xs$ and the intervals $\Xs\cap[x_-,x_+]$. By \cref{lem:contacts}\ref{co:ordinary} they contain the least best sites. If the term is not marked, $\varDelta T=0$.

\emph{High terms.} First we find the missing contacts in~\eqref{eq:edge-contacts}, by \cref{lem:one-column} at the columns $c_0$ and $c_1$. A pivot is a contact if its offer is the largest one over all layers, because some layer hits the pair. We go on with the layers that are used. By~\eqref{eq:contact-order} the intervals $[p_-,p_+]$ of different pairs form an ordered list: if two pairs use the term, a solved site between them lies between a site of $\Xs$ in the interval of the first pair and one in that of the second, so it is in $\Xs$. Hence it gives both bounds.

Now \cref{lem:along}\ref{al:runs} for the first product, with the intervals $\Xs\cap[x_-,x_+]$ of rows and $[p_-,p_+]$ of columns, gives $\varDelta w_i$ on $[p_-,p_+]$ by runs. This is allowed by \cref{lem:contacts}\ref{co:site}. Then \cref{lem:along}\ref{al:points} for the second product, with the intervals $[p_-,p_+]$ of rows, gives $g_i(z)$ and the least best pivot, by \cref{lem:contacts}\ref{co:pivot}, and once more with the first product it gives the least best site for this pivot. The least best pivots of the pairs do not decrease (\cref{lem:product-patch}), so this is again an ordered list.

\emph{Result.} No value is larger than $F^f_i(z)$. The site $x$ of the pair is in $[x_-,x_+]$, and $(x,z)$ is in exactly one term, which is used. If it is ordinary, it gives the value and $x$. If it is high, then by~\eqref{eq:lost} most layers are used and hit $(x,z)$, and they give the value, $x$ and the first contact, by \cref{lem:contacts}\ref{co:hit}. So the largest value is right, and the least site with this value is $x$. The layers whose value and site are these report their pivot. It is a contact of $(x,z)$, and by \cref{lem:contacts}\ref{co:hit} the first one.

\emph{Time.} In a term, \cref{lem:along} costs $\lle1$ plus the numbers of pairs and of runs in $\Xs$, plus $k_{\mathrm t}$ and the prices of its helpers. By \cref{lem:terms} and the nodes of the terms, a pair and a run are counted $\lle1$ times; a run that contains several $\Xs$ is counted for a pair only in the $\lle1$ terms of its end. \Cref{lem:charge} gives the sum of the $k_{\mathrm t}$. Terms without a pair are not visited.
\end{proof}

\subsection{Boxes}\label{sec:group-boxes}
\begin{lemma}[Boxes in one group]\label{lem:group-boxes}
Let an ordered list of $\ell$ boxes $[i_1,i_2]\times[z_1,z_2]$ be given. Let the first and the last corner be solved, with the sites $x_1\le x_2$ and their reports, and let $\varDelta F^{f-1}$ be equal to a known constant $\xi_1$ on $[i_1,i_2]\times[x_1,x_2]$. In $\lle1+\ell+k+\sum_cP_c$ time one finds for all but $\lle k+\sum_cC_c$ boxes a constant that is the value of $\varDelta F^f$ on the whole box. The sums are over the helpers of this group.
\end{lemma}
\begin{proof}
Let $\mathcal W=[x_1,x_2]$, the hull of the box, and let $\mathcal W^\circ$ be the old hull. We \emph{refuse} a box if one of the following tests fails.

\emph{Corners.} $\varDelta F^f$ must have the same value $\xi$ at both corners. We know the present values, and the old ones are read. By (ii) and \cref{lem:patch-list} this fails for at most $6k$ boxes.

\emph{Place.} For each marked term $\Xs\times\Zs$ the product $\mathcal W\times[z_1,z_2]$ must be contained in $\Xs\times\Zs$ or be disjoint from it. The products $\mathcal W\times[z_1,z_2]$ form an ordered list, and $\Xs\times\Zs$ satisfies~\eqref{eq:mask}. So by \cref{lem:patch-list}\ref{pl:two} each marked term refuses at most two boxes, and as in the proof of \cref{lem:patch-list}\ref{pl:apply} we find these, and the boxes that are contained, in $\lle1+\ell+k$ time. There remain three cases.

\emph{No marked term.} Then $\varDelta T_f=0$ on $\mathcal W\times[z_1,z_2]$. We apply \cref{lem:hull} with $\Xs=\mathcal W$ and $\xi'=\xi_1$, and refuse the box if neither (a) nor (b) holds.

\emph{A marked ordinary term.} We ask its helper for $\varDelta T_f$ on $\mathcal W\times[z_1,z_2]$. If it returns a constant $\xi_2$, we go on as before, with $\xi'=\xi_1+\xi_2$. Otherwise we refuse.

By \cref{lem:refusal}, in these two cases a box that passes the other tests and gets a constant from the helper is refused only if $\varDelta F^{f-1}$ is not constant on $[i_1,i_2]\times\mathcal W^\circ$, or $\varDelta T_f$ is not constant on $\mathcal W^\circ\times[z_1,z_2]$. Both products form ordered lists, and there are at most $3k$ and $k$ patches. So these are $\lle k$ boxes, and the helpers have flagged $\sum_cC_c$ more.

\emph{A marked high term $\Xs\times\Zs$.} We look at the layers that have reported a contact at both corners, $p_1$ and $p_2$. By~\eqref{eq:contact-order} $p_1\le p_2$. By \cref{lem:contacts}\ref{co:hit} $x_1$ and $x_2$ are the least best sites for $w_{i_1}(p_1)$ and $w_{i_2}(p_2)$. So $\mathcal W$ is the hull of the box $[i_1,i_2]\times[p_1,p_2]$ for the first product of~\eqref{eq:two-products}. We ask the helper for $\varDelta\fl$ on $\mathcal W\times[p_1,p_2]$ and apply \cref{lem:hull} with the rows of $\mathcal W$. The values of $w$ at the corners are known: $w_{i_1}(p_1)=F_{i_1}(x_1)+\fl(x_1,p_1)$ now, and the desk has the old ones. If this succeeds, $\varDelta w$ is a constant $\xi_3$ on $[i_1,i_2]\times[p_1,p_2]$. This interval of pivots is the hull of the given box for the second product, again by \cref{lem:contacts}\ref{co:hit}. So we ask the helper for $\varDelta\sleg$ on $[p_1,p_2]\times[z_1,z_2]$ and apply \cref{lem:hull} once more. If this succeeds, too, the layer returns the constant value of $\varDelta g$ on the box.

If more than $\eta Q$ layers return the same number $\xi'$, we accept it. We claim that then, on the whole box, the maximum
\[ \bar F_i(z)=\max_{x\in\Xs}\bigl(F^{f-1}_i(x)+T_f(x,z)\bigr) \]
has changed by $\xi'$. Let $(i,z)$ be a pair of the box. At each date $g_i(z)\le\bar F_i(z)$ for every layer, with equality if the layer hits the pair of the least best site of $\bar F_i(z)$ and $z$; at most $\eta Q$ layers miss it. If $\varDelta\bar F_i(z)>\xi'$, then all layers that returned $\xi'$ have $g_i(z)<\bar F_i(z)$ now. If $\varDelta\bar F_i(z)<\xi'$, they have $g^\circ_i(z)<\bar F^\circ_i(z)$ at the save. In both cases more than $\eta Q$ layers miss one pair at one date, a contradiction.

Now $\mathcal W\subseteq\Xs$, so \cref{lem:hull} applies with this larger interval $\Xs$ of rows and with $\xi'$. If (a) or (b) holds, $\varDelta F^f=\xi$ on the box. Otherwise we refuse.

\emph{Counting.} Suppose that no layer that reported at both corners was refused in its own two tests. By~\eqref{eq:lost} these are at least $\frac34Q$ layers. All but $2\eta Q$ of them are right at both dates at the first corner. So more than $\eta Q$ of them have returned the same number, and it was accepted. Hence a box is refused here only if one of the $\lle1$ layers of the term was refused. For one layer these boxes are counted as before, by \cref{lem:refusal}: the boxes for both products form ordered lists, so there are $\lle k_{\mathrm t}+C_c+C_{c'}$ of them for the helpers $c,c'$ of the two legs. \Cref{lem:charge} gives the sum over the terms.

It remains to count the boxes whose number was accepted, but which fail the last test. For them neither (a) nor (b) holds for the interval $\Xs$. Then $\mathcal W^\circ$ meets $\Xs$, and it is not contained in $\Xs$, because then the old best sites of both corners would be in $\Xs$ and (a) would hold. So the product of $\Xs$ and all ends contains some but not all pairs of $\mathcal W^\circ\times[z_1,z_2]$. This happens for at most two boxes and each marked term.

\emph{Time.} All helpers are asked for ordered lists, each $\lle1$ times.
\end{proof}

\begin{lemma}[Intervals in one group]\label{lem:group-intervals}
In \cref{lem:group-points} let each pair be replaced by a name $i$ and an interval $[z',z'']$ of ends that lies between its neighbours. Then $\varDelta F^f_i$ is found on all these intervals by runs, at most $\ell+6k$ in total, in the time~\eqref{eq:group-points}.
\end{lemma}
\begin{proof}
By (ii) and \cref{lem:patch-list}\ref{pl:chain} the variations of $\varDelta F^f_i$ on all intervals together are at most $6k$. First we solve the left ends of all intervals, in one call of \cref{lem:group-points}. Then we solve all right ends in a second call; there the left end of the same interval is the lower neighbour. Then we halve the intervals. At each depth we solve the columns in the middle, in one call, and the two ends of the interval are their neighbours. An interval is a box with one name. If $\varDelta F^{f-1}_i$ is constant on its hull, which we see from the runs, we apply \cref{lem:group-boxes}. Otherwise, or if the box is refused, we halve it. Two neighbouring ends need no test. The hulls form an ordered list, so by \cref{lem:patch-list}\ref{pl:two} at each depth $\lle k+\sum_cC_c$ intervals are halved.
\end{proof}

\subsection{Making a desk}\label{sec:desk}
\begin{lemma}[Cold start]\label{lem:cold-desk}
Let the profiles $F^{f-1}_i$ at the present date be read directly for all names $i$ with $f_i<f$.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{cd:ordinary} Let an ordinary term with $m_*$ points in its span be read directly. After $\lle1+m_*$ time for preparation, the live maximum in~\ref{de:live} is started for any name in $\lle1$ time.
\item\label{cd:high} For a layer with $W$ pivots of a high term with $m_*$ points in its span, whose legs are read directly, $\lle1+m_*+W$ time is enough for~\ref{de:edges} and to start the two live maxima in~\ref{de:live} for any name in $\lle1$ time.
\end{enumerate}
\end{lemma}
So these times do not depend on the number of names. A live maximum that has never been changed is not stored; it is started when it is used.
\begin{proof}
A live maximum can be started if we have a selector for its initial weights and scores (\cref{lem:live}). The scores are extended, so we divide the given interval of rows into those that are feasible at the given column and the others, and compare the best rows of both parts.

\emph{Sites as rows.} This is the case in \ref{cd:ordinary} and for $w_i$; the columns are ends $z$ or pivots $p$, and row $x$ is feasible if $x\le z$ or $x\le p_2$. The weights $F^{f-1}_i$ do not decrease with the site. For feasible rows of a layer we use the first selector of \cref{lem:cold}. For an ordinary term we build the same one with the scores $T_f$: only the sites $x$ for which $x+1$ is the height of a point of the span, and the last site, are kept as rows, and for neighbours among them the scores differ by $0$ or $1$ (\cref{lem:transfer}\ref{tr:unit}). So in \cref{lem:shared} $W+\Sigma\lle1+m_*$. For rows that are not feasible the sum falls weakly with the site, because the weights grow by at most $\Omega$ in a step. So the first one is best, and binary search finds the last one with the same sum.

\emph{Pivots as rows.} All pivots have heights above the first site of $\Xs$, so each has a feasible site. The sites $x>p_2$ do not matter: by the last paragraph their sums are at most that of the site $p_2$. So $w_i$ is the weight in \cref{lem:cold}, for inputs with all sites of $\Xs$. The second selector there answers for the feasible rows $p_2\le z$. For the others the sum is $w_i(p)-\Omega p_2+\Omega z$. If $p'$ is a higher pivot than $p$, then $\fl(x,p')-\fl(x,p)\le\Omega(p'_2-p_2)$ for every site $x$: if $x>p_2$ this follows from~\eqref{eq:steep}, and otherwise the left side is less than $\Omega$. So $w_i(p)-\Omega p_2$ falls weakly with the pivot. Hence the first one of the interval is best, and binary search finds the last one with the same sum. The family $w_i$ is ordered by \cref{lem:product-patch}.
\end{proof}

\section{Passing all groups}\label{sec:calc}
Now we put the groups together. The result is a helper for the last profile of a calculation, made from helpers for its parts.

\subsection{The helper of a calculation}\label{sec:calc-helper}
\begin{theorem}[Calculation]\label{thm:calc}
Let a calculation with $t$ groups and its desk be given, and let $k\ge1$ events concern it since the save. For each group let the helpers of \cref{sec:calculation} be given, and if names have the first cut $0$, a helper for the change of the $F^0_i$. Let $c$ run through all these helpers. Then the change of the last profiles $F^t_i(z)$ since the save has a helper with
\begin{equation}\label{eq:calc}
C\lle tk+\sum_cC_c\ \text{ flags and the price}\quad P\lle t(k+C)+\sum_cP_c .
\end{equation}
\end{theorem}
\begin{proof}
A calculation without names has nothing to do. An ordered list may contain a pair or a box several times. We ask it only once, so all lists have at most $n^{O(1)}$ elements, as~\eqref{eq:lost} demands. We first describe a slower helper that takes $\lle1+t\ell+tk+\sum_cP_c$ time for a list of length $\ell$.

\emph{Paths.} For a pair $(i,z)$ at the last cut let $x^t=z$, and for $f=t,t-1,\dots,f_i+1$ let $x^{f-1}$ be the present site of $(i,x^f)$ in group $f$. This is the \emph{path} of $(i,z)$. Along an ordered list of pairs the paths are ordered at each cut that two of them have, by \cref{lem:product-patch}, used at one cut after the other.

\emph{Points.} Let an ordered list of $\ell$ pairs be given. We solve the middle one first and go on with the two halves, all blocks of a depth together. For the middle pair $(i,z)$ of a block the paths of its two solved neighbours are known, say $(i_-,z_-)$ and $(i_+,z_+)$ with the paths $x_-^f$ and $x_+^f$. At each cut $f$ with $f_i\le f<t$ we want to know $\varDelta F^f_i$ on
\begin{equation}\label{eq:bracket}
[x_-^f,x_+^f],
\end{equation}
where the end of the range is taken if a neighbour is missing or has no path at this cut. At the last cut we take $\{z\}$ instead. For one depth the intervals at a cut form an ordered list. For, the names that have a profile at this cut are a suffix of the order. So if a middle pair has one, then so have all solved pairs above it.

We begin at the first cut of each name. In a leg calculation the helper of the starting legs gives $\varDelta F^{f_i}_i$ on the interval by runs, with~\eqref{eq:runs}, also if $f_i=t$. For names with the first cut $0$ we do the same at this cut, with the helper for the $F^0_i$. Then we go through the groups from west to east. At group $f$ the pairs $(i_\pm,x^f_\pm)$ are solved pairs of this group with the sites $x^{f-1}_\pm$, by the definition of a path, and their reports are known. They lie on both sides of $\{i\}\times[x^f_-,x^f_+]$. (A neighbour whose source lies in group $f$ itself has no site there and counts as missing in this group.) So \cref{lem:group-intervals} gives $\varDelta F^f_i$ on the interval at cut $f$ from that at cut $f-1$. We join equal neighbouring runs. Since $\varDelta F^f$ is a sum of at most $3k$ patches, there are at most $\ell+6k$ runs at each cut, however many groups lie before it.

Then we go back from east to west: \cref{lem:group-points} for the one pair $(i,x^f)$ gives the site $x^{f-1}$ and the report. In this way the new paths are solved. The answers that \cref{lem:group-intervals} found inside of the intervals are forgotten. So before a pair is solved there are at most two series of $\lle1$ rounds: the halving of the list, and the halving inside of its interval. This is what~\eqref{eq:lost} needs. The value is $F^t_i(z)$ at the end.

At each depth, group $f$ costs $\lle1+\ell+k+\sum P_c$ with its own helpers. So all points take $\lle1+t\ell+tk+\sum_cP_c$ time.

\emph{Boxes.} Let an ordered list of $\ell$ boxes be given. We solve the first and last corner of each, with paths $x^f_1$ and $x^f_2$. A box whose names do not all have the same first cut is flagged. Since the names of a box are at most those of the next one, each change of the first cut in the order of the names flags at most one box. These are fewer than $t$ boxes.

For the other boxes we follow the intervals $[x^f_1,x^f_2]$ from west to east. At the first cut the helper of the starting legs, or at the cut $0$ that of the $F^0_i$, has to return a constant for $\varDelta F^{f_i}$ on $[i_1,i_2]\times[x^{f_i}_1,x^{f_i}_2]$. We make this test always, also if there is no further group. Then \cref{lem:group-boxes}, used in group $f$ with the box $[i_1,i_2]\times[x^f_1,x^f_2]$, gives a constant for $\varDelta F^f$ on it: the sites of its two corners are $x^{f-1}_1$ and $x^{f-1}_2$, and on the names of the box and the interval between them $\varDelta F^{f-1}$ is constant by the step before. As soon as a box is refused, it is flagged and goes no further. The boxes at each cut form an ordered list. At the last cut we have the constant for the given box.

There are at most $t+\sum_f\bigl(\text{refused in group }f\bigr)\lle tk+\sum_cC_c$ flags. This uses $k\ge1$. The time is as for points.

\emph{Long lists.} The old last profiles are read directly from the desk. So \cref{lem:compress}, with $q=t$ and with the number $C$ of flags in place of $k$, removes the factor $t$ from the length of the list, and the price becomes $\lle t(1+C)+tk+\sum_cP_c$.
\end{proof}
If $k=0$, the change is $0$, and all questions are answered from the desk.

The flags of a calculation contain $t$ times its own events, but only the plain sum of the flags of its parts. This is why the factor $t$ does not come again at each level of a recursion.
\begin{lemma}[Recurrence]\label{lem:recurrence}
Let $g\ge2$ and $t\le2g$. (In this paper $t\le g$.) Suppose that $C_c\le\Lambda_*\,g\,k_c$ and $P_c\le\Lambda_*\,g^2k_c$ for all helpers $c$ of \cref{thm:calc}, with a number $\Lambda_*\ge1$, and that every event concerns $\lle1$ of the parts. Then
\[ C\le\Lg^{\kappa}\Lambda_*\,g\,k,\qquad P\le\Lg^{\kappa}\Lambda_*\,g^2k \]
with a constant $\kappa$. In addition, if the helpers $c$ take at most $\Lambda_*(1+\ell+P_c)$ time for a list of length $\ell$, the new one takes at most $\Lg^\kappa\Lambda_*(1+\ell+P)$. So after $h$ such steps, which begin with helpers of price $\lle k_c$, we have $C\le\Lg^{\kappa(h+1)}gk$ and $P\le\Lg^{\kappa(h+1)}g^2k$.
\end{lemma}
\begin{proof}
We have $\sum_ck_c\lle k$. So $C\lle gk+\Lambda_*g\sum_ck_c\lle\Lambda_*gk$, and $P\lle g(k+C)+\Lambda_*g^2\sum_ck_c\lle\Lambda_*g^2k$. For the time, \cref{thm:calc} asks only helpers with $k_c\ge1$, so $\lle k\le P$ of them, and each $\lle1$ times, with lists whose lengths have the sum $\lle\ell+P$. (Here $P$ is the right side of~\eqref{eq:calc}.)
\end{proof}
\subsection{Comparison with a fixed date}\label{sec:fixed}
The desk of \cref{thm:calc} is prepared at each save, and the parts have helpers of their own. For a single slab and one fixed old date a much simpler structure is enough. It has no high terms and no random numbers, and nothing in it has to be renewed. We use it when a part of the main structure is worn out before the next save.
\begin{lemma}[Fixed date]\label{lem:fixed}
Let $2\le g\le S$, and let $h$ be a number with $g^h\ge n$. Let a slab, a range of heights and the $m$ points in it at a date $\tau_0$ be given, and either the transfer of the slab on this range, or the extended legs from $p\le S$ sources of an antichain to the eastern border. There is a structure that is built in $\Lg^{O(h)}(1+m+p)$ time, takes $\Lg^{O(h)}S$ time for each of the following events, and gives at any later date a helper for the change since $\tau_0$. Let $k\ge1$ events have concerned the slab and range since $\tau_0$, where $k$ is at most a fixed power of $n$. Then it has $\le\Lg^{O(h)}gk$ flags and the price $\Lg^{O(h)}g^2k$. The old scores are read directly.
\end{lemma}
\begin{proof}
For legs without a source there is nothing to do. The old scores are read by \cref{lem:static-index}. We use induction on $m$.

\emph{Names for a transfer.} For a transfer we use a calculation whose names are all heights $x$ of the range, in increasing order. The profile of $x$ at a cut is the extended transfer $T(x,\cdot)$ of the part of the slab west of this cut. The vertices $(a,x)$ on the western border $a$ are not an antichain, so this is not a leg calculation. But it is a calculation in the sense of \cref{def:calculation}. For (i), all names have the first cut $0$. There the profile of $x$ is $0$ for $z\ge x$ and $-\Omega(x-z)$ for $z<x$, the transfer of an empty slab, and it never changes. (ii) is \cref{lem:steep}\ref{st:ordered}. \eqref{eq:pass} and (iii) are \cref{lem:steep}\ref{st:product}, which speaks of one vertex at a time. The proof of \cref{thm:calc} uses nothing else about the names. Their number does not matter below, so we put $p=0$ for a transfer.

\emph{Few points.} Let $m\le S$. As long as $k\le S$, we compute after each event the signed rectangles of the present scores by \cref{lem:static-index} and prepare the difference to those of $\tau_0$ by \cref{lem:signed}. This takes $\lle1+m+p+k\lle S$ time. For $k>S$ we do this only when the helper is asked. For this we keep a list of all events since $\tau_0$. We sort the events and the points of $\tau_0$ by slot and height, and for each point the last event decides whether it is present. The sorting costs a factor $\log k\lle1$. So we need $\lle1+m+p+k\lle k$ time, which is within the price. The difference is a sum of $k$ signed patches by \cref{lem:event-mask}. So \cref{lem:history} with a single part gives a screen with $\lle k$ flags and price $\lle k$.

\emph{Many points.} Let $m>S$. We cut the slab after every $\lceil m/g\rceil$ points of the date $\tau_0$, so there are $t\le g$ groups. For legs this is a leg calculation, and for a transfer the calculation just described. In each group there is only \emph{one} term, an ordinary leaf with the whole range. Its helper is the structure of this lemma for the transfer of the group. If the group contains sources, the helper for their starting legs is the structure of this lemma for the group and these sources. For a transfer the change of the $F^0_x$ is always $0$.

The desk for $\tau_0$: the profiles at all cuts are scores from the sources to vertices, and \cref{lem:static-scores} makes them readable in $\lle1+m+p$ time; for a transfer we use the vertices of the proof of \cref{lem:static-index}\ref{si:all}. The live maxima are started on demand, by \cref{lem:cold-desk}\ref{cd:ordinary}, after $\lle1+m'$ time for a group with $m'$ points. There are no layers. So \cref{thm:calc} gives a helper, at any later date.

\emph{Sum.} In each step $m$ becomes $\lceil m/g\rceil$, so there are at most $h+1$ steps until $m\le S$. In one step a point, an event and a source belong to at most one group, and a group has two structures. A structure for legs is divided into structures for transfers and for legs, and one for a transfer only into those for transfers. So a point or an event belongs to at most $h+2$ structures in each step, a source to at most one, and a structure without a point, an event and a source costs nothing. This gives the times for the build and for an event. The prices follow from \cref{lem:recurrence}.
\end{proof}

\section{Low rectangles}\label{sec:low}
Let a low rectangle with the starts $[x_1,x_2]$ and the ends $[z_1,z_2]$ be given, $\mu=x_2+1=z_1$, in a slab with the transfer $T_\tau$, and let $T_\tau(x_1,z_2)\le V'$ at all dates $\tau$ while it is in use, with an integer $V'\ge1$.
A random rank may miss a short chain, so there are no layers here. We cut the slab into groups and send one input for each start through them. There can be many more starts than $V'$, but we choose the inputs such that at most $V'+1$ of them are different. Only events with a height in $(x_1,z_2]$ matter in this section.
\subsection{Few inputs for many starts}\label{sec:artificial}
Let
\begin{equation}\label{eq:artificial}
\dv_\tau(x)=T_\tau(\min(x,\mu),\mu),\qquad \omega^\tau_i(x)=\min\bigl(0,\dv_\tau(i)-\dv_\tau(x)\bigr)\qquad(x_1\le i\le\mu,\ x_1\le x\le z_2).
\end{equation}
So the \emph{divider profile} $\dv_\tau$ does not increase, it falls by at most $1$ from a height to the next, and it is $0$ from $\mu$ on. We have $\omega^\tau_i(x)=\dv_\tau(i)-\dv_\tau(x)$ for $x<i$ and $\omega^\tau_i(x)=0$ for $x\ge i$. Every input has all sites from $x_1$ on.
\begin{lemma}[Artificial inputs]\label{lem:artificial}
$\max_{x_1\le x\le z}\bigl(\omega^\tau_i(x)+T_\tau(x,z)\bigr)=T_\tau(i,z)$ for all $x_1\le i\le\mu\le z\le z_2$.
\end{lemma}
\begin{proof}
The site $x=i$ gives $T_\tau(i,z)$. For $x>i$ we have $\omega^\tau_i(x)=0$ and $T_\tau(x,z)\le T_\tau(i,z)$. For $x<i\le\mu\le z$, \eqref{eq:swap} gives $T_\tau(x,z)-T_\tau(i,z)\le T_\tau(x,\mu)-T_\tau(i,\mu)=\dv_\tau(x)-\dv_\tau(i)=-\omega^\tau_i(x)$.
\end{proof}
\paragraph{Example.} Let the slab contain the heights $3,1,4,2,5$ in this order, and let $x_1=0$, $\mu=3$ and $z_2=5$. Then $\dv=(2,1,1,0,0,0)$ for $x=0,\dots,5$. We cut the slab into two groups, $3,1$ and $4,2,5$, and send the four inputs through them.
\begin{center}\small
\begin{tabular}{@{}cccc@{}}\toprule
$i$ & input $\omega_i(x)$, $x=0,\dots,5$ & behind the first group & behind the second group\\\midrule
$0$ & $\phantom-0,\phantom-0,\phantom-0,\phantom-0,\phantom-0,\phantom-0$ & $\phantom-0,\phantom-1,\phantom-1,\phantom-1,\phantom-1,\phantom-1$ & $\phantom-0,\phantom-1,\phantom-2,\phantom-\mathbf2,\phantom-\mathbf2,\phantom-\mathbf3$\\
$1$ & $-1,\phantom-0,\phantom-0,\phantom-0,\phantom-0,\phantom-0$ & $-1,\phantom-0,\phantom-0,\phantom-1,\phantom-1,\phantom-1$ & $-1,\phantom-0,\phantom-1,\phantom-\mathbf1,\phantom-\mathbf2,\phantom-\mathbf3$\\
$2$ & \multicolumn{3}{c}{everywhere the same as $i=1$, since $\dv(2)=\dv(1)$}\\
$3$ & $-2,-1,-1,\phantom-0,\phantom-0,\phantom-0$ & $-2,-1,-1,\phantom-0,\phantom-0,\phantom-0$ & $-2,-1,\phantom-0,\phantom-\mathbf0,\phantom-\mathbf1,\phantom-\mathbf2$\\\bottomrule
\end{tabular}
\end{center}
The bold numbers are $T(i,z)$ for $z=3,4,5$. From the row $0$ to the row $1$ the numbers fall by $1$ for the first $1$, $3$ and $4$ sites, and from the row $2$ to the row $3$ for the first $3$, $6$ and $6$ sites. This is a general rule.

\begin{lemma}[The family]\label{lem:family}
Cut the slab into groups, and let $\omega^{\tau,f}_i$ be the profile of input $i$ behind the first $f$ groups.
\begin{enumerate}[label=(\alph*),nosep]
\item\label{fa:drops} Each family $\omega^{\tau,f}$ is ordered, with values between $-V'$ and $V'$, and each profile grows by $0$ or $1$ from a site to the next. If $\dv_\tau(i)=\dv_\tau(i-1)$, then the profiles of $i$ and $i-1$ are equal. Otherwise that of $i$ is less by $1$ on a non-empty prefix of the sites and equal elsewhere. There are at most $V'$ such $i$, called \emph{drops}.
\item\label{fa:event} An event changes each family $\omega^{\tau,f}$ by at most three signed patches, through ordered families.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $T'$ be the transfer of the first $f$ groups together. By \cref{lem:transfer}\ref{tr:concat} $\omega^{\tau,f}_i(z)$ is the maximum of $\omega^\tau_i(x)+T'(x,z)$ over $x_1\le x\le z$, and $T'(x,z)\le T_\tau(x,z)\le V'$.

(a) First let $f=0$. The function $\min(0,\cdot)$ is concave. For $i<i'$ and $x<x'$ the four numbers $\dv(i)-\dv(x')\ge\{\dv(i)-\dv(x),\dv(i')-\dv(x')\}\ge\dv(i')-\dv(x)$ have equal sums of the outer two and of the inner two. So the inner two have the larger sum after $\min(0,\cdot)$, and this is~\eqref{eq:inputs}. The other claims for $f=0$ can be seen in~\eqref{eq:artificial}: the values are at least $-\dv(x_1)\ge-V'$, and if $\dv(i)=\dv(i-1)-1$, then $\omega_i$ is less than $\omega_{i-1}$ by $1$ exactly at the sites $x\le i-1$. Since $\dv(x_1)\le V'$ and $\dv(\mu)=0$, there are at most $V'$ drops.

Now let $f\ge1$. The family is ordered by \cref{lem:product-patch}. The site $x=z$ gives $\omega^{f}_i(z)\ge\omega_i(z)\ge-V'$, and $\omega_i\le0$ gives $\omega^f_i(z)\le V'$. From $z$ to $z+1$ the sums at the old sites grow by $0$ or $1$, and the new site $z+1$ has the sum $\omega_i(z+1)\le\omega_i(z)+1\le\omega^f_i(z)+1$. So a profile grows by $0$ or $1$. Equal inputs give equal profiles. At a drop the input falls by $0$ or $1$, so the maxima fall by $0$ or $1$. The family is ordered, so $\omega^f_i(z)-\omega^f_{i-1}(z)$ does not decrease with $z$, and it is $-1$ on a prefix. This prefix contains $z=x_1$: there the only site is $x_1$, so the values are $\omega_i(x_1)$ and $\omega_{i-1}(x_1)$.

(b) Let $\dv\up$ and $\dv\dn$ be the divider profiles with and without the point of the event. By \cref{lem:event-mask,lem:ends} they differ by $1$ on an interval $[\underline s,\overline s]$ of starts, with $x_1\le\underline s$ and $\overline s<\mu$, or not at all. By~\eqref{eq:artificial} the inputs $\omega\up$ and $\omega\dn$ satisfy
\begin{equation}\label{eq:two-rectangles}
\omega\up_i(x)-\omega\dn_i(x)=[\,\underline s\le i\le\overline s,\ x<\underline s\,]-[\,i>\overline s,\ \underline s\le x\le\overline s\,],
\end{equation}
where a bracket is $1$ if its condition holds, and $0$ otherwise. Indeed, for $x<i$ the difference is that of $\dv(i)$ minus that of $\dv(x)$. For $x\ge i$ both inputs are $0$, and both brackets are $0$, too.

We go from one family to the other through the family $\omega^*$ that is $\omega\up_i$ for $i\le\overline s$ and $\omega\dn_i$ for $i>\overline s$. By~\eqref{eq:two-rectangles} $\omega^*-\omega\dn$ is the first bracket and $\omega^*-\omega\up$ is the second one. Both are $1$ on a product of two intervals and $0$ elsewhere, so they satisfy~\eqref{eq:mask}. We show that $\omega^*$ is ordered. It is enough to look at neighbours $i,i+1$, and only $i=\overline s$ is new. We have $\dv\up(\overline s)=\dv\dn(\overline s)+1$. The next value is the same in both states and at most $\dv\dn(\overline s)$, and since $\dv\up$ falls by at most $1$, it is equal to $\dv\dn(\overline s)$. So for $x\le\overline s$
\[
\omega^*_{\overline s+1}(x)-\omega^*_{\overline s}(x)=\bigl(\dv\dn(\overline s)-\dv\dn(x)\bigr)-\bigl(\dv\dn(\overline s)+1-\dv\up(x)\bigr)=
\begin{cases}-1&\text{for }x<\underline s,\\0&\text{for }\underline s\le x\le\overline s,\end{cases}
\]
and for $x>\overline s$ both inputs are $0$. So this difference does not decrease with $x$, and $\omega^*$ is ordered.

These two steps are patches of the first factor in $\max_x(\omega_i(x)+T'(x,z))$. If the event is in the first $f$ groups, then $T'$ changes by a patch as well (\cref{lem:event-mask}). We change the input first, with the old $T'$, and then $T'$. In each step one factor changes by a patch and both states are ordered. By \cref{lem:product-patch} the profiles change by at most one patch in each step.
\end{proof}
The order of the two steps matters. Let the slab contain the heights $2,1$, let $x_1=0$ and $\mu=2$, and let the point of height $2$ disappear. Then $\dv$ changes from $(1,1,0)$ to $(1,0,0)$. If we first subtract the first bracket of~\eqref{eq:two-rectangles} and then add the second one, we pass through a family with $\omega_1=(-1,0,0)$ and $\omega_2=(-1,-1,0)$. It is not ordered: with the scores $0$ and only the sites $0$ and $1$, the least best site is $1$ for $i=1$ and $0$ for $i=2$.

\subsection{The low calculation}\label{sec:low-calculation}
Let the slab be cut into groups. The \emph{low calculation} has the range $[x_1,z_2]$, the names $i\in[x_1,\mu]$ in increasing order, the first cut $0$ for all of them, and $F^0_i=\omega_i$. It is a calculation in the sense of \cref{def:calculation}: (i) is clear, (ii) is \cref{lem:family}\ref{fa:event}, and the profiles grow by $0$ or $1$ by \cref{lem:family}\ref{fa:drops}. With the extended transfer a row $x>z$ in~\eqref{eq:pass} is worse than the row $z$, since $\Omega>1$; so the products are those of \cref{lem:family}, and all best rows are at most $z$. By \cref{lem:artificial} the last profiles are the scores that we want: $F^t_i(z)=T(i,z)$ for $i\le\mu\le z$.

The inputs depend on the date by $\dv_\tau$. The turn of the grid maps the start $x$ to the end $n-x$ and the end $\mu$ to the start $n-\mu$. So $\dv_\tau$ is a profile with a single source in the turned grid, the vertex on the western border of the turned slab with the height $n-\mu$. We keep it by a leg calculation with one source, the \emph{divider calculation}, for the part of the slab with heights in $(x_1,\mu]$.
\begin{lemma}[Inputs]\label{lem:inputs}
Let $k\ge1$ events have concerned the low rectangle since the save, and let the divider calculation have a helper with the price $P\ge k$ and at most $P$ flags. Then the change of the inputs $\omega_i$ since the save has a helper with $\lle k$ flags and the price $\lle P$.
\end{lemma}
\begin{proof}
Each event changes $\dv$ by $\pm1$ on an interval, or not at all. So $\varDelta\dv$ has values between $-k$ and $k$ and variation at most $2k$. By~\eqref{eq:runs}, with one segment, we get it by runs in $\lle1+k+P$ time, and we write it as a sum of $\lle k$ functions that are $1$ or $-1$ on an interval $[\underline s,\overline s]$ with $\overline s<\mu$ and $0$ elsewhere. By~\eqref{eq:artificial}
\[
\varDelta\omega_i(x)=\varDelta\dv(i)-\varDelta\dv(x)\ \text{ for }x<i,\qquad\text{and }0\text{ for }x\ge i .
\]
This is linear in $\varDelta\dv$. So each of these intervals gives the two rectangles of~\eqref{eq:two-rectangles} with its sign, and $\varDelta\omega$ is a sum of $\lle k$ signed rectangles. (The partial sums need not belong to ordered families.) \Cref{lem:signed} prepares them in $\lle1+k$ time. By \cref{lem:family}\ref{fa:event} $\varDelta\omega$ is also a sum of at most $2k$ signed patches. So \cref{lem:history}, with one part, gives the screen.
\end{proof}

\subsection{The sweep}\label{sec:sweep}
At a save we make the whole desk of a low calculation anew, for all inputs together. The idea is to treat the inputs in increasing order and to change the live maxima from one input to the next. By \cref{lem:family} there is something to do only at the drops, and then only at one place of each group. The following remark makes it cheap. A term does not notice if the weights on all its sites change by the same number. So we \emph{normalise}: in a term with the first site $x'$ the live maxima use the weights $\omega_i(x)-\omega_i(x')$, and we add $\omega_i(x')$ to every result. If the weights fall by $1$ on the prefix of the sites below $x''$, then only the terms with sites on both sides, $x''-1$ and $x''$, are touched, and in them the normalised weights \emph{grow} by $1$ at the sites $x\ge x''$. By \cref{lem:terms} there are $\lle1$ such terms.
\begin{procedure}{$\op{Sweep}$. All scores belong to the date of the save.}
\pl{0}{\textbf{for} each term of each group: live maxima for the weights $0$ \hfill\emph{all terms and pivots, before any input}}
\pl{0}{find all drops of $\dv$ by binary searches}
\pl{0}{\textbf{for} each group $f$, from west to east:}
\pl{1.5}{\op{First}: \ $\op{Raise}(x'')$ for each $x''$ where $F^{f-1}_{x_1}$ grows, in increasing order; give these versions the number $x_1$;}
\pl{3}{find all places where $F^f_{x_1}$ grows, by binary searches; store it}
\pl{1.5}{\textbf{for} each drop $i$, in increasing order: \ $\op{Raise}(x'')$, where $x''-1$ is the last site at which $F^{f-1}$ falls from $i-1$ to $i$;}
\pl{3}{give the new versions the number $i$; find the last site at which $F^f$ falls, by a binary search;}
\pl{3}{$F^f_i$ is the version before it, less by $1$ up to this site}
\pl{0}{$\op{Raise}(x'')$: \ \textbf{for} each term that has the sites $x''-1$ and $x''$: add $1$ to the normalised weights at the sites $\ge x''$;}
\pl{1.5}{in a high term, for each layer with pivots: the first live maximum returns the interval of pivots where $w$ grows;}
\pl{1.5}{if there is one, add $1$ to the weights of these pivots in the second one}
\end{procedure}
\begin{lemma}[Sweep]\label{lem:sweep}
Suppose that at the date of a save the high terms are dense, and that $\dv$, the transfers of all ordinary terms and both legs of all pivots are read directly. Let $\psi$ be the number of terms and pivots in all $t$ groups, with repetitions. Then the desk of the low calculation is made, the scores $T(x,z)$ of the low rectangle at this date are made directly readable, and they are described by at most $2V'$ signed rectangles, in
\begin{equation}\label{eq:sweep}
\lle\psi+(1+t)(1+V')
\end{equation}
time. This does not depend on the number of starts.
\end{lemma}
\begin{proof}
\emph{Line 1.} For the ordinary terms and for the first product of a layer the rows are sites. The extended scores do not increase with the site. So with the weights $0$ the least best row in an interval of rows is its first one, and the greatest one is found by a binary search. This is a selector that needs no preparation, and \cref{lem:live} starts the live maximum. For the second product the first weights are $w(p)=\fl(x',p)$ with the first site $x'$. We put a balanced binary tree over the pivots. At a node, the columns at which the best pivot of the right half is at least as good as that of the left half form a suffix, since the scores are ordered. The same is true with ``better than''. We store the first columns of both suffixes, or the number behind the last column if a suffix is empty; if the children are ready, a binary search finds them. So the tree is built in $\lle1+W$ time for $W$ pivots, and it finds the least and the greatest best pivot in any interval of pivots. The structures of \cref{lem:one-column} cost $\lle1+W$ as well. This is $\lle\psi$ in total.

\emph{Reading.} For an input $i$, a term uses the last version with a number $\le i$. This is right: between this version and $i$ all changes in this term were uniform or outside, or there was no drop. The value $F^f_i(z)$ is the largest result of the $\lle1$ terms that contain $z$ as an end, and of all their layers. If the random numbers are bad, all layers of a high term may be without pivots. Then this term gives no result, and if no term gives one, we take $0$; the time does not depend on this. No result is too large, by \cref{lem:steep}\ref{st:offer}, and since high terms are dense, one of them is $F^f_i(z)$. The old versions stay readable. So after the sweep all live maxima of~\ref{de:live} are there.

\emph{Searches.} The profile of $x_1$ grows by $0$ or $1$, at most $V'$ times: $\omega_{x_1}=0$, so $F^f_{x_1}(z)$ is the transfer of the first $f$ groups from $x_1$ to $z$. So its places are found with $\lle1+V'$ reads. In \op{First} the places are treated in increasing order, so after $\op{Raise}(x'')$ the weights are those of the profile up to $x''$ and constant from there on. At a drop the profile falls by $1$ exactly on a prefix that is not empty (\cref{lem:family}\ref{fa:drops}), so one binary search finds its end. If it falls at all sites, then in the next group no term has both sites $x''-1$ and $x''$, and $\op{Raise}$ does nothing. It may also be that no $w(p)$ grows in a layer. For example, let the term have the sites $0$ and $1$, and let the slab contain the heights $1,2,\dots$ in this order. For the pivot of height $r$ the sums change from $(r,r-1)$ to $(r,r)$ in $\op{Raise}(1)$. Then the second live maximum stays as it is. There are at most $V'$ drops. Each cut keeps the profile of $x_1$ and one change for every drop, with versions. So the profile of any input is read directly. In each group there are $\lle1+V'$ calls of $\op{Raise}$ and searches. This gives~\eqref{eq:sweep}.

\emph{Results.} The profile of $x$ behind the last group is $T(x,z)$ for $z\ge\mu$. For the drop $i'$ let $\xi_{i'}$ be the last site where the last profile falls. Then for $x\in[x_1,x_2]$ and $z\in[z_1,z_2]$
\[
T(x,z)=T(x_1,z)-\#\{\text{drops }i'\le x:\ \xi_{i'}\ge z\}.
\]
Each drop is one rectangle with the sign $-$. The function $T(x_1,\cdot)$ is a sum of at most $V'$ indicator functions of suffixes of $[z_1,z_2]$, and each of them is a rectangle, too.
\end{proof}
In the example above the drop $1$ has $\xi_1=3$. So $T(1,3)=T(0,3)-1=1$ and $T(1,4)=T(0,4)=2$.

\section{Units, saves and suspension}\label{sec:units}
Now we build the whole structure for $S<\sqrt n$. It consists of units of different sizes. A unit contains calculations, and the groups of a calculation contain smaller units.

\subsection{Sizes}\label{sec:sizes}
Let $g$, $S$ and $n$ be integers with
\begin{equation}\label{eq:sizes}
\begin{gathered}
g\ge16,\qquad Mg^2\le S,\qquad S^2\le n,\\
R=\lceil n/S^2\rceil,\qquad u=\lfloor S/M\rfloor,\qquad D=g^2R,\qquad E=\lceil n/S\rceil .
\end{gathered}
\end{equation}
Let $h$ be the least integer with $(g/2)^h\ge n$. In this section and the next one we write $K$ for numbers of the form $\Lg^{\kappa(h+1)}$, where $\kappa$ depends on $B$ only and may be larger at each place. For $g$ a fixed power of $n$ the number $h$ is bounded, and $K\lle1$. A part of the grid with $m$ points at its birth has the \emph{size}
\begin{equation}\label{eq:size}
x=\max(1,\lceil m/S^2\rceil),\qquad\text{the lifetime }ux,\qquad\text{and }V=2MSgx,\quad V'=5MSgx .
\end{equation}

In this section $x$ alone is always a size; only in a pair $(x,z)$ is it a start.

\paragraph{Height trees.} A \emph{group} is a slab with a range of heights. We halve the range again and again until a node has at most $S^2$ points or only one height, as in \cref{lem:terms}. A node that is divided gives a \emph{crossing}, and one that is not divided gives a leaf. The crossings and the leaves are \emph{units}.
\begin{itemize}[nosep]
\item A \emph{leaf unit} is a small triangle (\cref{lem:small}). It has size $1$. Its terms are the terms of \cref{lem:small}, for all pairs of the node.
\item A \emph{crossing unit} belongs to the pairs $h_-\le x<\mu\le z\le h_+$ of its node. We divide them by \cref{lem:cells} with the threshold $V$, where $m$ is the number of points of the node. Its terms are at most one low rectangle and $\lle1$ high ones, with layers. It contains
\begin{itemize}[nosep]
\item for each layer a leg calculation for the second legs, with the pivots as sources, and one in the turned grid for the first legs, both with the slab of the group and the heights $[x_1,z_2]$ of the rectangle;
\item for the low rectangle the low calculation of \cref{sec:low-calculation} and the divider calculation.
\end{itemize}
\end{itemize}
Each calculation is cut into groups after every $\lceil m'/g\rceil$ of its $m'$ points at birth, so into $t\le g$ groups. (If $m'=0$, there is one group.) A cut is the slot of the last point before it, and the last cut is the eastern border. A calculation without sources is left out, and so is a layer without pivots. Each group has a height tree and so its own units. In a leg calculation each group with at least one source contains a further unit, the \emph{starting unit}, for the starting legs of its sources.
\begin{itemize}[nosep]
\item A \emph{starting unit} has the slab and the heights of its group. If it has at most $2S$ points at birth, it is a \emph{bottom} unit: after each event all its legs are computed anew. Otherwise it consists of one leg calculation, which is cut into groups as above.
\end{itemize}
The whole grid is one group, with all slots and the heights $[0,n]$. Its units have \emph{level} $0$, and the units in the calculations of a unit of level $j$ have level $j+1$. \Cref{fig:units} shows the nesting.
\begin{figure}[t]\centering
\begin{tikzpicture}[font=\footnotesize,
 b/.style={draw,rounded corners=2pt,align=center,inner sep=3pt},
 e/.style={->,>=stealth},node distance=6mm]
\node[b] (g) at (0,0) {group\\(slab and heights)};
\node[b] (l) at (-4.2,-1.7) {leaf unit\\$\le S^2$ points};
\node[b] (c) at (0,-1.7) {crossing unit\\size $x$};
\node[b] (s) at (5.2,-1.7) {starting unit\\of a leg calculation};
\node[b] (h) at (-2.6,-3.6) {two leg calculations\\for each layer};
\node[b] (d) at (1.1,-3.6) {low calculation and\\divider calculation};
\node[b] (k) at (5.2,-3.6) {one leg calculation, or a\\bottom unit ($\le2S$ points)};
\node[b] (gg) at (0,-5.4) {at most $g$ groups each, with at most $2/g$ of the points (plus $S$)};
\draw[e] (g)--(l); \draw[e] (g)--(c); \draw[e] (g)--(s);
\draw[e] (c)--(h); \draw[e] (c)--(d); \draw[e] (s)--(k);
\draw[e] (h)--(gg); \draw[e] (d)--(gg); \draw[e] (k)--(gg);
\draw[e] (gg.west)--(-6.2,-5.4)--(-6.2,0)--(g.west);
\end{tikzpicture}
\caption{How the structure contains itself. The whole grid is one group. After at most $h$ rounds only leaf units and bottom units are left.}\label{fig:units}
\end{figure}

\paragraph{Lifetimes.} A unit counts the events that concern its slab and its heights since its birth. This is its \emph{age}. It is used only until its age is $ux$. So for a crossing unit
\begin{equation}\label{eq:quota}
\begin{aligned}
ux&\le Sx/M\le V/M=\delta V\le\delta\Lambda&&\text{for high rectangles},\\
W&\le Mm_*/\Lambda\le MS^2x/(2MSgx)=S/(2g)&&\text{for the number of pivots in a layer},
\end{aligned}
\end{equation}
by~\eqref{eq:pivots}, and in its low rectangle $T\le2V+ux\le V'$ at all dates. The same quota holds in a leaf unit by \cref{lem:small}. So \cref{lem:dense} applies to all high terms, and all sources of a leg calculation together are $p\le S/(2g)$.

When a unit is replaced, the new unit has the same slab, heights and sources, and in a crossing the same $\mu$. The terms, the calculations and the size are new. A starting unit may change between a bottom unit and one with a calculation. A crossing remains one even if it has at most $S^2$ points now; then its size is $1$. If a leaf unit has more than $S^2$ points when it is replaced, its node is divided further. Nodes are never joined.

\begin{lemma}[Units]\label{lem:units}
\begin{enumerate}[label=(\alph*),nosep]
\item\label{un:depth} A unit of level $j$ has at most $(2/g)^jn+S$ points at birth. So there are only the levels $0,\dots,h$, and the units of level $h$ are leaf units and bottom units.
\item\label{un:event} An event concerns at most $K$ units, and in each calculation one group.
\item\label{un:sum} At each date the sizes of all crossing units have the sum $\le KR$. In a unit of size $x$ the sizes of all crossing units inside have the sum $\le Kx$.
\item\label{un:build} A unit of size $x$ is built, with everything inside, in $\le KS^2x$ time, and the outermost group in $\le Kn$ time.
\end{enumerate}
\end{lemma}
\begin{proof}
\ref{un:depth} The grid never has more than $n$ points, since their heights are different. Let a unit have $m$ points at birth. In its life there are at most $ux\le\frac SM(\frac m{S^2}+1)$ events. A group in it has at most $\lceil m/g\rceil+ux\le\frac{2m}g+\frac S2$ points at each date, and so has each unit in this group. The sum of $\frac S2(2/g)^{j'}$ over $j'\ge0$ is less than $S$. At level $h$ a unit has at most $1+S\le2S$ points. This is less than $S^2$, so there are no crossings, and starting units are bottom units.

\ref{un:event} A unit has $\lle1$ calculations. In a calculation the event lies in one group. There it concerns the units on one path of the height tree and perhaps the starting unit. There are at most $h+1$ levels.

\ref{un:sum} Consider one calculation in a unit of size $x$ with $m$ points at birth, and one depth of the height trees of its groups. In the life of the calculation at most $m+ux$ different points are there; a point that disappears and comes back counts twice. A node that has been divided had more than $S^2$ of them at this moment. The nodes of this depth in all groups are disjoint. So at most $(m+ux)/S^2$ of them have been divided. A crossing unit with $m_j$ points has size at most $m_j/S^2+1$, and the $m_j$ of the present units have at most the sum $m+ux$. So the sizes of this depth have at most the sum $2(m+ux)/S^2\le4x$, because $m\le S^2x$ and $u\le S^2$. The starting units with more than $S^2$ points are at most $(m+ux)/S^2$, and their sizes have at most the sum $4x$, too. A starting unit with $m\le S^2$ has size $1$, and its groups have at most $\lceil S^2/g\rceil+u\le S^2$ points, so no crossing is in it on any level. Hence from level to level the sum of the sizes of the crossing units and of the starting units with more than $S^2$ points grows by a factor $\lle1$. On level $0$ the argument is the same with the at most $n+E\le2n$ points of an epoch (\cref{sec:epochs}), and gives $\lle R$.

\ref{un:build} For a leaf unit this is \cref{lem:small}. In a unit the points are listed by slots, and all terms and layers are found in $\lle1+m$ time. A calculation with $p$ sources has its profiles at all cuts readable by \cref{lem:static-scores} after $\lle1+m+p$ time. The preparations of \cref{lem:cold-desk} cost $\lle1$ for each point and pivot in the terms of its groups, and $\lle1$ for each group. A low calculation is swept, which costs $\lle\psi+(1+g)(1+V')$ by \cref{lem:sweep}. Here $V'\lle Sgx$, and $\psi$ is $\lle g+Sx$: leaf units with $m_j$ points have $\lle1+m_j/S$ terms and pivots, and a crossing unit has $\lle1+S/g$. A bottom unit costs $\lle S$ plus the number of its sources.

We add this up. A point is in $\lle1$ units of each calculation on each level, so points contribute $\le K(1+m)$. Sweeps contribute $\le KSg^2x$ by \ref{un:sum}, and this is at most $KS^2x$. The number of leaves is at most the number of groups plus twice the number of crossings. It remains to count groups and starting units. In a leg calculation of a crossing unit the starting units of one level contain disjoint non-empty sets of the $p$ sources. So there are at most $p$ on each level, and all of them and their leg calculations have $\le(h+1)(p+1)g\le KS$ groups. The bottom units among them cost $\le K(p+1)S\le KS^2$. Hence groups, bottom units and sources contribute $\le KS^2$ for each crossing unit inside, together $\le KS^2x$ by \ref{un:sum}. For a starting unit it is the same with its own $p\le S/(2g)$ sources. The outermost group is the same with $R$ in place of $x$, and $S^2R\le2n$.
\end{proof}

\subsection{Periods}\label{sec:periods}
A \emph{save} takes place at the beginning of an epoch and then after every $D$ events in the grid, for the whole structure at the same date. The time between two saves is a \emph{period}. Units are born only at saves. But they can be worn out long before the next one. For example, let $S=n^{1/3}$. A period has about $g^2n^{1/3}$ events, and a leaf unit lives only for $n^{1/3}/M$ events, while the largest units live through many periods. A unit that is worn out is \emph{suspended} until the save. The words \op{Suspend}, \op{Finish} and \op{Advance} are explained below and in \cref{sec:finish}.
\begin{procedure}{$\op{Event}$, for each unit that the event concerns, those inside before those outside}
\pl{0}{write the event into the list of the unit; a leaf unit and a bottom unit compute their new scores}
\pl{0}{\textbf{if} the unit is not suspended and its age is $ux$ now: \op{Suspend} it, with the date $\tau_0$ of the last save}
\end{procedure}
After the last event of a period the save begins, when line~2 of \op{Event} has been done for all units. So a unit that reaches the age $ux$ at this event is suspended before, with the date $\tau_0$ of the \emph{old} save.
\paragraph{Suspension.} \op{Suspend} builds the structure of \cref{lem:fixed} for the date $\tau_0$: for a crossing or leaf unit for the transfer of its group on the heights of the node, and for a starting unit for the legs from its sources. Then it gives it all events since $\tau_0$ that concern the unit. Later events go only to this structure, and the calculations and units inside are forgotten. Suppose that the unit belongs to a group of a calculation. Then it was the supplier of some terms there. We replace all of them by \emph{one} ordinary term, for the old and for the present date: the leaf $[h_-,h_+]^2$, or the crossing $[h_-,\mu-1]\times[\mu,h_+]$. Its old scores are read from the structure. Its live maxima are started on demand by \cref{lem:cold-desk}\ref{cd:ordinary}, from the old profiles, which the calculation still has. This is right for the profiles of all names, also in a low calculation, because the partition into terms does not matter for a product. The unit is a helper with the bounds of \cref{lem:fixed}. So a term that is new in the middle of a period is always ordinary, and \cref{lem:cold-desk}\ref{cd:high} is used only at births and for the new terms at a save. For a starting unit only the helper is replaced.

\begin{procedure}{$\op{Save}$, after the last event of a period. The old save is the one at the beginning of this period.}
\pl{0}{\textbf{for} each unit that is not suspended and has an age of at least $ux/2$: \op{Suspend} it, with the date $\tau_0$ of the old save}
\pl{0}{\textbf{for} each unit with an event in the period that is not inside of a suspended one, those inside before those outside:}
\pl{1.5}{\textbf{if} it is a leaf unit, a bottom unit or suspended: \op{Finish} it, and go on with the next unit}
\pl{1.5}{\op{Advance} each of its leg calculations and its divider calculation: new profiles, finished helpers, and the live maxima of the terms that stay, all with the \emph{old} desk, the \emph{old} terms and the finished helpers of the units in the groups}
\pl{1.5}{replace the suspended units in the groups of its calculations by new ones, each built with everything inside; their terms take the place of the old ones}
\pl{1.5}{prepare the new terms in the desks of its leg calculations and its divider calculation (\cref{lem:cold-desk})}
\pl{1.5}{\op{Sweep} its low calculation, with the \emph{new} terms, and \op{Finish} it}
\pl{0}{replace the suspended units of level $0$}
\end{procedure}
We refer to these lines by numbers and names: line~2 is the order of the loop, line~3 \op{Finish}, line~4 \op{Advance}, line~5 the replacement, line~6 the new terms, line~7 the \op{Sweep}. A starting unit has only one leg calculation; for it line~7 is empty. A suspended unit is still a part of the old desk in line~4 (\op{Advance}), with one term. It is replaced in line~5, when nobody needs it any more. A unit inside of a suspended unit is not treated at all, because it is forgotten.
\begin{lemma}[Suspension]\label{lem:suspend}
All suspensions and replacements together cost $\le KS$ for each event.
\end{lemma}
\begin{proof}
Let a unit of size $x$ be suspended. At $\tau_0$ it had at most $S^2x+ux\le2S^2x$ points and at most $S$ sources. Let $k$ events have concerned it since $\tau_0$. The suspension costs $\le K(S^2x+S+Sk)$, and $S+Sk$ is paid by these $k\ge1$ events: if there was none, the unit would have been suspended at the save before. Its age is at least $ux/2\ge Sx/(4M)$, so $S^2x\le4MS\cdot(\text{age})$. We charge $KS$ to each event of its life. Let $k'$ events have concerned the unit between its suspension and the save. (A period may have more than $S^2$ events, so $k'$ may be larger than $S^2$.) At the save there are at most $S^2x+ux+k'$ points. So by \cref{lem:units}\ref{un:build} the unit that replaces it costs $\le KS^2x+Kk'$, since $x\ge1$ and $u\le S^2$. The second part is $K$ for each of the $k'$ events. If a leaf is divided, the same bound holds for all the new units of its node together. By \cref{lem:units}\ref{un:event} an event is charged for $\le K$ units, and each unit is suspended and replaced at most once in its life. (The new unit in its place has a new life with its own events. If a unit around it is suspended later, some work was done twice, and paid twice.) A calculation has to look at each term that is new in one of its groups; this is one step for each, and the term is paid already. The events after a suspension cost $\le KS$ each.
\end{proof}

\subsection{Helpers during a period}\label{sec:helpers}
\begin{lemma}[Prices]\label{lem:prices}
Assume that at the last save every calculation got its desk. Let $k\ge1$ events have concerned a calculation, a term, a layer or a starting unit since then. Then it has a helper with at most $Kgk$ flags and a price of at most $Kg^2k$.
\end{lemma}
\begin{proof}
\emph{Units without calculations.} In a leaf unit \cref{lem:small} returns for each event the patch on each ordinary term as a union of $O(S)$ products, and the patches of the legs of the pivots of a layer as unions of at most $W\le2MS$ products. We prepare them by \cref{lem:ends} at once, in $\lle S$ time for an event. By \cref{lem:patch-list}\ref{pl:apply} this gives a screen of the change with at most $2k$ flags and the price $\lle k$; for values we take points as boxes, which are never flagged. A bottom unit has at most $2S+u$ points while it is in use. After each event we describe its legs by \cref{lem:static-index}\ref{si:legs} and prepare the difference to the last save by \cref{lem:signed}, in $\lle S$ time. With \cref{lem:history} the flags and the price are $\lle k$. For suspended units it is \cref{lem:fixed}.

\emph{Calculations.} We go from the units inside to those outside. The helpers that \cref{thm:calc} needs are those of the units in the groups: a term in a crossing unit has as its helper the low calculation, or the two leg calculations of each layer. The turned grid reverses an ordered list. So the helper of the first legs is that of a leg calculation in the turned grid. For the inputs of a low calculation we have \cref{lem:inputs}, with the helper of the divider calculation. Then \cref{lem:recurrence} gives the claim, since there are at most $h+1$ levels, two steps on each.
\end{proof}

\subsection{Finishing a period}\label{sec:finish}
At the save the helpers are used a last time, to make the desk for the next period. After that we want a cheaper description of the whole change of the period, with price $\lle k$. We say that an object is \emph{finished} if its scores at the date of this save are read directly, and if its change in the period has a helper with $\lle k$ flags and the price $\lle k$, for the $k$ events that concerned it.

This section describes the lines 3 to 7 of $\op{Save}$. Units without events have nothing to do. In line~3 (\op{Finish}), a leaf unit and a bottom unit are finished by \cref{lem:prices}. For a \emph{suspended} unit we compute the scores of the present date by \cref{lem:static-index} and prepare the difference to $\tau_0$ by \cref{lem:signed}. There are at most $2S^2x+k$ points. So this costs no more than the suspension and $K$ for each of the $k$ events, some of which may have come after the suspension. The price is $\lle k$ by \cref{lem:history}. Now let a unit survive the save. Because of the order of the loop (line~2), all units in the groups of its calculations are finished when we come to line~4 (\op{Advance}), and those that are suspended have not yet been replaced.

\begin{lemma}[Advance]\label{lem:advance}
Let a leg calculation with $p$ sources and $t\le g$ groups be in use, let $k\ge1$ events have concerned it in the period, and let all units in its groups be finished. Line~4 of $\op{Save}$ (\op{Advance}) takes
\begin{equation}\label{eq:advance}
\lle(1+p)\,g\,k+\sum(1+W)\lle Sk
\end{equation}
time, where the sum is over the layers of marked terms. After it the calculation is finished, too, and its desk for the new date is ready, except for the terms of suspended units. The terms that replace these are prepared in line 6, and this is counted in \cref{lem:suspend}.
\end{lemma}
\begin{proof}
\emph{Profiles.} For each source $i$ alone we follow $\varDelta F^f_i$ on the whole range from its first cut on, by \cref{lem:group-intervals} with one interval and without neighbours. We use the old desk with the old terms, and the finished helpers. All events of one group cost $\lle k$, so the $t$ groups cost $\lle t(1+k)+\sum_cP_c\lle gk$. At each cut the change is found by runs. Its variation is at most $2k$, so we write it as $\lle1+k$ changes by one on suffixes of heights into the store (\cref{sec:stores}) of this profile. The initial values of the store are the static scores of the birth. So a new profile is read directly.

\emph{Finished helper.} At the last cut the changes of all $p$ sources are $\lle p(1+k)$ signed rectangles in the pairs $(i,z)$. \Cref{lem:signed} prepares them, and by \cref{lem:steep}\ref{st:ordered} they are a sum of $k$ signed patches. So \cref{lem:history} gives the price $\lle k$.

\emph{Live maxima.} We treat only the terms of the units that are not suspended. In a term let the weights of name $i$ be normalised as in \cref{sec:sweep}: we subtract the value of the profile at the first site of the term. So something changes for name $i$ only if the term is marked or if $\varDelta F^{f-1}_i$ jumps inside of $\Xs$. We find these terms from the events and from the jumps. Let $k'$ be the number of events that concern the term plus the variation of $\varDelta F^{f-1}_i$ on $\Xs$. For an ordinary term, \cref{lem:renew} renews the live maximum in $\lle1+k'$ time. (There the price of the screens is $1$. A price $\lle k'$ is only added to the time.) In a high term it renews the first live maximum of each layer and returns $\varDelta w_i$ by runs, with variation at most $2k'$. With this change of the weights and with the change of the second legs it renews the second one. \Cref{lem:renew} reads only the scores of the last save and of this one, and the stores with their initial functions. So no chain of older states arises. For a fixed name the sum of $k'$ over all terms of a group is $\lle k$, and over all groups $\lle gk$.

\emph{The rest.} For each marked layer we build the two structures of \cref{lem:one-column} again, in $\lle1+W\lle S$ time. There are $\lle k$ of them, since an event marks $\lle1$ terms.
\end{proof}
In line~7 (\op{Sweep}) a low calculation with at least one event in the period is swept again. At this moment the divider calculation has been advanced (line 4), and the units in the groups have been finished (line 3 or earlier rounds of the loop) and replaced (line 5). The sweep uses only new terms and needs no old desk. So at this save $T$ is read directly on the low rectangle, and with the description by at most $2V'$ rectangles at both saves \cref{lem:signed,lem:history} give the finished helper, in $\lle1+V'$ time.

\begin{lemma}[Time of the structure]\label{lem:structure-time}
Suppose that all high terms are dense while they are in use. Then for every $k$ the first $k$ events of an epoch, with all saves, cost $\le KkS$ time, and at each date every present calculation has the desk of the last save.
\end{lemma}
\begin{proof}
An event concerns $\le K$ units, and costs $\le KS$ in each leaf, bottom or suspended unit. Suspensions and replacements are \cref{lem:suspend}. The advances cost $\lle S$ for each event and calculation. A sweep in a unit of size $x$ costs $\lle g^2Sx$ (proof of \cref{lem:units}\ref{un:build}). By \cref{lem:units}\ref{un:sum} all sweeps of one save cost
\[ \le K\,g^2S\,R=K\,SD, \]
and they are paid by the $D$ events of the period that has just ended. The preparations in line 6 cost no more than the build of the new units, by \cref{lem:units}\ref{un:build}. The desks are right by \cref{lem:advance,lem:sweep,lem:cold-desk}.
\end{proof}
The parts of the structure are always the same: a list of questions meets a calculation, which asks the units in its groups. \Cref{tab:needed} says who supplies what.
\begin{table}[ht]\centering
\footnotesize\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\linewidth}>{\raggedright\arraybackslash}p{0.43\linewidth}>{\raggedright\arraybackslash}p{0.27\linewidth}@{}}\toprule
Needed & Supplied by & Cost\\\midrule
old profiles at all cuts & \cref{lem:static-scores} at the birth, then changed by runs (\cref{lem:advance}); low: the sweep (\cref{lem:sweep}) & $\lle1+m+p$; $\lle pgk$; $\lle g^2Sx$\\
old scores of ordinary terms & leaf: \cref{lem:small}; low: the sweep; suspended: \cref{lem:static-index} & $\lle S$ per event; $\lle g^2Sx$; $\lle1+m$\\
old legs of the pivots & last profiles of leg calculations; leaf: \cref{lem:small} & as above\\
old live maxima & \cref{lem:cold-desk} on demand, then \cref{lem:renew}; low: versions of the sweep & $\lle1+m_*+W$; $\lle pgk$\\
one-column structures & \cref{lem:one-column}, new if the layer is marked & $\lle1+W$\\
helper of a leaf unit, of a bottom unit & patches of the events (\cref{lem:small,lem:patch-list}); static scores (\cref{lem:static-index}) & price $\lle k$\\
helper of a low rectangle, of legs, of starting legs & \cref{thm:calc}, one level lower & price $\lle g^2k$\\
helper of a suspended unit & \cref{lem:fixed} & price $\lle g^2k$, $\lle S$ per event\\
helper over a whole period & leaf unit, bottom unit: as above; legs: \cref{lem:advance}; low: \cref{lem:sweep}; suspended: \cref{lem:static-index}; the last three with \cref{lem:signed,lem:history} & price $\lle k$\\\bottomrule
\end{tabular}
\caption{What a calculation needs, who supplies it, and what it costs. Here $p$ is the number of sources, $m$ the number of points, $x$ the size of a unit, and $k$ the number of events in a period. Factors $\Lg^{O(h)}$ are left out.}\label{tab:needed}
\end{table}

\section{Queries and the proof of the theorems}\label{sec:rates}
\subsection{Queries}\label{sec:queries}
A query is a pair $(x,z)=(l-1,r)$, and by~\eqref{eq:below-answer} the answer is $T(x,z)$ for the slab of all slots at the present date. The pair belongs to one unit of level $0$ and to one term in it. We assume that all high terms are dense while they are in use. Then the answer in a high term is the largest offer of its $Q\lle1$ layers. If there is no offer, the query returns $0$; this can happen only if the term is not dense. Let
\[ \ell_*=\Bigl\lceil\sqrt{n/S}\,\Bigr\rceil . \]

\paragraph{Selectors on level $0$.} A leaf unit of level $0$ gets the selectors of \cref{lem:pick} with $k_*=\lceil\Lambda/S\rceil$ for all its layers. In a crossing unit of level $0$ each layer with $W>\ell_*$ pivots gets the two selectors in the proof of \cref{lem:pick}, for the legs of the date when they are built. We build them at the birth of the unit, and for all such layers together at each save when at least $\ell_*$ events have happened in the grid since the last time. They are read directly at a save. We keep the finished helpers of both leg calculations for the periods since then.
\begin{lemma}[Query]\label{lem:query}
A query takes $\le K\bigl(\sqrt{n/S}+g^4R\bigr)$ time. The selectors do not change the bounds of \cref{lem:structure-time,lem:units}.
\end{lemma}
\begin{proof}
We find the term in $\lle1$ time by going down the height tree. At most $D=g^2R$ events have happened since the last save. So each helper has a price of at most $Kg^2D=Kg^4R$, by \cref{lem:prices}.

\emph{Suspended unit, low rectangle, ordinary term of a leaf unit.} In the first two cases we ask the helper for one value, in $\le Kg^4R$ time. In the last case the score is read directly.

\emph{High term of a leaf unit.} It has at most $S^2$ points in its span at birth. By \cref{lem:pick} a layer takes $\lle1+\sqrt{S^2/S}\lle\sqrt{n/S}$ time, since $S^2\le n$. The selectors cost no more than the leaf unit itself.

\emph{High term of a crossing unit, $W\le\ell_*$.} The pivots with $x\le p_2\le z$ are consecutive. If there are none, the layer makes no offer. Otherwise the pairs $(x,p)$ form an ordered list, and so do the pairs $(p,z)$. The helpers of the two leg calculations return the present legs in $\le K(\ell_*+g^4R)$ time, and we take the largest sum.

\emph{High term of a crossing unit, $W>\ell_*$.} Let $\tau_1$ be the date of the present selectors. Since then there have been two parts of time: fewer than $\ell_*$ events in finished periods, where a price is only the number of events, and at most $D$ events in the present period, where it is about $g^2$ times as much. The change of $\fl(x,\cdot)$ from $\tau_1$ to the last save is a sum of the changes in complete periods, and those are finished: a period with $k_f\ge1$ events is a sum of $k_f$ signed patches and is prepared by \cref{lem:signed}. So \cref{lem:history} screens all these periods together with the price $\lle\ell_*$. For the time since the last save we have the helper of the leg calculation, with the price $Kg^4R$. We halve the list of the pivots with $x\le p_2\le z$ until both screens return constants; a single pair is never flagged by the first screen, and for the second one we ask for its value. So we find the change of $\fl(x,\cdot)$ since $\tau_1$ by runs, as in~\eqref{eq:runs}, at most $1+2(\ell_*+D)$ of them, and that of $\sleg(\cdot,z)$ in the same way. We cut the list at the ends of all runs and at $\mu$. In each part all offers have changed by the same number since $\tau_1$, so the selector finds the best pivot of the part. This takes $\le K(\ell_*+D+g^4R)$ time.

\emph{Cost of the selectors.} By the proof of \cref{lem:pick} two selectors are built in $\lle1+W+\Lambda$ time. At the birth of the unit this is $\lle S^2x$, since $W$ and $\Lambda$ are at most the number of points of the span. Later all of them together are paid by at least $\ell_*$ events. The spans of the present terms of level $0$ were read at different births. In an epoch there are at most $n+E\le2n$ points, if a point that comes back is counted again, and each is in the spans of $\lle1$ of these terms. So the numbers $m_*$ of all these terms have a sum $\lle n$. By~\eqref{eq:pivots} we have $\Lambda\le Mm_*/W\le Mm_*/\ell_*$ and, since $\Lambda\ge V\ge S$, also $W\le Mm_*/S$. So all selectors cost $\lle n/\ell_*+n/S\le\ell_*S+\ell_*^2$. If there is such a layer, then $\ell_*<W\le S$, so each of the $\ell_*$ events pays $\lle S$. Descriptions of finished periods are only kept, and this costs nothing.
\end{proof}

\subsection{Epochs}\label{sec:epochs}
After every $E=\lceil n/S\rceil$ events the outermost group is built again from the present points, and everything else is forgotten. The time between two builds is an \emph{epoch}. In an assignment we first compute its events and change the file (\cref{lem:file}). Then the events are carried out in the grid, one after the other; the grid has its own copy of the slots. So an epoch may begin in the middle of an assignment. A query is asked between two assignments, when all positions are in the grid. It is answered in private memory and changes nothing.
\begin{lemma}[Assignments]\label{lem:assignments}
Let the high terms be dense while they are in use. Then preprocessing takes $\le Kn$ time, the space is $\le Kn$, and for every $t$ the first $t$ assignments take $\le KtS$ time.
\end{lemma}
\begin{proof}
The file is built in $\tO(n)$ time, the random numbers have $Q\Lg\lle1$ bits, and the first group is built in $\le Kn$ time by \cref{lem:units}\ref{un:build}. The first $t$ assignments have $\lle t$ events, by \cref{lem:file}, and the file takes $\lle t$ time for them. By \cref{lem:structure-time} the first $k$ events of an epoch cost $\le KkS$. The build of the next epoch costs $\le Kn$, and since $n\le ES$, this is $\le KS$ for each of the $E$ events of the epoch that has just ended.

A step writes $O(1)$ words. So what the present epoch has written is $\le K(n+ES)\le Kn$ words, with all old versions. While a new group is built, the old one still exists. A query writes no more than it takes time, and gives the memory back.
\end{proof}

\subsection{Limits}\label{sec:limits}
So far the bounds hold if all high terms are dense. To have them for every outcome of the random bits, the algorithm counts its steps and stops a computation that takes too long (\cref{sec:versions}). Let the number $h$ of \cref{sec:sizes} be at most a constant, as in \cref{thm:below}. Then in the dense case our analysis gives numbers $\xi$ and $\kappa$ that depend on $B$ and this constant only, and not on $n$, $S$ and the random bits, such that
\begin{itemize}[nosep]
\item the first build takes at most $\xi\Lg^\kappa n$ steps, and a query at most $\xi\Lg^\kappa(\sqrt{n/S}+g^4R)$;
\item for every $k\le E$ the first $k$ events of an epoch take at most $\xi\Lg^\kappa kS$ steps together, where the build of the next epoch is included if $k=E$.
\end{itemize}
The program contains these numbers and uses the right-hand sides as limits. In an epoch, what earlier events have not used may be used by later ones. The work of the file is not under a limit, since it does not depend on the random bits. To count costs a constant factor. We say that a computation \emph{reaches} its limit if its next step would exceed it.

If a query reaches its limit, this one query answers $0$. It has written only to private memory, so nothing else changes, and later queries are answered as usual. If a build or an event reaches its limit, we keep only the array, the file and the copy of the slots, and answer every later query with $0$. So nobody reads what the stopped computation has written. If a term is not dense, the conclusions of our lemmas may also fail in other ways: a call returns ``none'' where a lemma promises a result, for example if no layer has an offer for the pair of a query; an index lies outside of its array; or a number has more than $\xi'\Lg$ bits, with a constant $\xi'$ of the program. We test for these three cases before the result is used, and treat each of them like a limit that was reached at this place: in a query only this query answers $0$, and in a build or an event all later queries do. A search or a maximum that may be empty by its lemma is not such a case (\cref{sec:prelim}, ``Searches''). Whether a layer \emph{hits} a pair we cannot test, and we do not have to: if there are offers, but none of them is large enough, then the answer is too small. In the dense case none of the three cases occurs. For the third one this is so because all numbers that we store are slots, heights, dates, scores, weights, and sums of polynomially many numbers $\pm1$, or multiples of the number $\Omega$ of~\eqref{eq:steep}, which are polynomial in $n$. The dates are numbers of events in the present epoch, so they are at most $E\le2n$, however many operations there were before.

So for every outcome the time is bounded as in the dense case, and so is the space, since a step writes $O(1)$ words.

\subsection{Below the square root}\label{sec:below}
\begin{theorem}[Below the square root]\label{thm:below}
Let $B\ge1$ and $0<c\le\frac1{16}$. There is a number $\kappa$ with the following property for all integers $n\ge2$ and $S$ with $n^{3c}\le S\le\sqrt n$. There is a randomised structure with the operations and with part~\ref{main:right} of \cref{thm:main}. For every outcome of the random bits, preprocessing time and space are $O(n\log^\kappa n)$, a query takes
\begin{equation}\label{eq:below}
O\Bigl(\bigl(\sqrt{n/S}+n^{4c}\cdot n/S^2\bigr)\log^\kappa n\Bigr)
\end{equation}
time, and for every $t$ the first $t$ assignments take $O(t\,S\log^\kappa n)$ time together. One can take $\kappa=\kappa_B/c$, where $\kappa_B$ and the number of random bits, which is $\polylog n$, depend on $B$ only. The constants in $O(\cdot)$ depend on $B$ and $c$.
\end{theorem}
\begin{proof}
For $n$ below a constant that depends on $B$ and $c$ we store only the array and compute every answer from scratch in $O(1)$ time. So let $n$ be large, and let $g=\lceil n^c\rceil$. Then $g\ge16$, and $Mg^2\le4Mn^{2c}\le n^{3c}\le S$. So~\eqref{eq:sizes} holds. For large $n$ we have $g/2\ge n^{c/2}$, so $h\le1+2/c$, and $K=\Lg^{\kappa'(h+1)}$ with a number $\kappa'$ that depends on $B$ only. This is a power of $\log n$ with an exponent of the form $\kappa_B/c$. In addition $R\le2n/S^2$ and $g^4\le16n^{4c}$. So \cref{lem:query,lem:assignments} and the limits of \cref{sec:limits} give all bounds. The number $g$ is found by comparing integers if $c$ is rational. If it is not, we take a rational number between $c/2$ and $c$ in its place.

\emph{The answers.} The $Q$ random numbers have $Q\Lg$ bits and are drawn once. If the adversary uses random bits of its own, we fix them and take the average at the end. So let the adversary be deterministic. By \cref{lem:dense}, with probability at least $1-n^{-B_0}\ge1-n^{-B}$ all high rectangles, in the grid and in the turned grid, are dense in the true history until more than $\delta\Lambda$ events have concerned them. This lemma speaks of every slab, birth date and threshold. So it holds for the rectangles in all units and calculations, although these depend on the random numbers. By~\eqref{eq:quota} and \cref{lem:small} no rectangle is used longer. We consider such an outcome and show by induction that all answers are right. Suppose that all answers so far are right. Then all operations up to the next answer are those of the true history. So all high terms have been dense while they were in use, no limit was reached, and the next answer is right by \cref{lem:query}.
\end{proof}

\subsection{The curve}\label{sec:curve}
\begin{theorem}[Above one third]\label{thm:above-third}
Let $0<\varepsilon\le\frac16$ and $B\ge1$. There is a number $\kappa=\kappa_B/\varepsilon$, where $\kappa_B$ depends on $B$ only, such that \cref{thm:one-level} holds with this $\kappa$ for all integers $n\ge2$ and $S$ with $n^{1/3+\varepsilon}\le S\le n$. The constants in $O(\cdot)$ depend on $\varepsilon$ and $B$ only.
\end{theorem}
\begin{proof}
For $S\ge\sqrt n$ this is \cref{thm:one-level}. For $S\le\sqrt n$ we use \cref{thm:below} with $c=\frac38\varepsilon\le\frac1{16}$. We have $3c\le\frac13+\varepsilon$, and
\[ n^{4c}\cdot\frac n{S^2}\le\sqrt{\frac nS}\iff S^{3/2}\ge n^{1/2+4c}\iff S\ge n^{1/3+8c/3}=n^{1/3+\varepsilon} . \qedhere\]
\end{proof}
For example, for a fixed $\alpha$ with $\frac13<\alpha<1$ and $S=\lceil n^\alpha\rceil$, the first $t$ assignments take $O(t\,n^\alpha\log^\kappa n)$ time together, and a query takes $O(n^{(1-\alpha)/2}\log^\kappa n)$ time. Our $\kappa$ grows like $1/(\alpha-\frac13)$ when $\alpha$ tends to $\frac13$.

\begin{proof}[Proof of \cref{thm:main}]
We may assume $\varepsilon<1$. In each case we choose a number $\alpha_0<\alpha$. Then a power of $\log n$ times $n^{\alpha_0}$ is $O(n^\alpha)$.

\emph{The case $\alpha>\frac13$.} Let $\frac13<\alpha_0<\alpha$ and $\alpha-\alpha_0\le\varepsilon$, and use \cref{thm:above-third} with $S=\lceil n^{\alpha_0}\rceil$ and $\min(\frac16,\alpha_0-\frac13)$ in place of $\varepsilon$. A query takes $\tO(n^{(1-\alpha_0)/2})=O(n^{(1-\alpha)/2+\varepsilon})$ time.

\emph{The case $\alpha\le\frac13$.} Let $0<\alpha_0<\alpha$ with $\alpha-\alpha_0\le\frac\varepsilon8$, let $c=\min(\frac{\alpha_0}3,\frac\varepsilon{16})$, and use \cref{thm:below} with $S=\lceil n^{\alpha_0}\rceil$. (For small $n$, when $S>\sqrt n$ is possible, we compute from scratch.) A query takes
\[ \tO\bigl(n^{(1-\alpha_0)/2}+n^{1-2\alpha_0+4c}\bigr)=\tO\bigl(n^{1-2\alpha+\varepsilon/2}\bigr)=O(n^{\beta(\alpha)+\varepsilon}) \]
time, because $\frac{1-\alpha_0}2\le1-2\alpha_0$ for $\alpha_0\le\frac13$, and $2(\alpha-\alpha_0)+4c\le\frac\varepsilon2$.

In both cases preprocessing and space are $\tO(n)$, and the first $t$ assignments take $\tO(t\,n^{\alpha_0})=O(t\,n^\alpha)$ time. The keys are compared only in the file, and everything else works with slots and heights. So values are only compared and copied.
\end{proof}
\begin{remark}
The logarithms can be moved from the assignments to the queries. Let $\kappa$ belong to $\varepsilon/2$ in \cref{thm:above-third}, and use $\lceil S/\Lg^\kappa\rceil$ in place of $S$. For large $n$ this number is at least $n^{1/3+\varepsilon/2}$. Then the first $t$ assignments take $O(t\,S)$ time together, and a query takes $O(\sqrt{n/S}\,\log^{3\kappa/2}n)$ time.
\end{remark}

\section{Empty positions, insertions and deletions}\label{sec:indel}
So far every position holds an integer, and the positions are fixed. Now positions may be empty, and we insert and delete elements, which moves all later ones. Both are turned into assignments, and nothing changes inside of the structure. Let $\bot$ be a symbol that is smaller than all integers. It may be used as a value, since the structure only compares and copies values. More precisely, fix the initial array, the number of operations and an adversary without random bits. There are finitely many outcomes of the random bits of the structure, so only finitely many integers can occur, and $\bot$ stands for an integer below all of them. The random bits of an adversary are fixed first, as in the proof of \cref{thm:main}.

\begin{lemma}\label{lem:two-cells}
Let $A[1..n]$ be an array in which positions may be empty, and let $\bot$ be smaller than all values. Let $A'[1..2n]$ have, for $1\le h\le n$, $A'[2h-1]=\bot$ and $A'[2h]=A[h]$, or $A'[2h]=\bot$ if position $h$ of $A$ is empty. Then $\LIS(A'[2l-1..2r])=\LIS(A[l..r])+1$ for $1\le l\le r\le n$.
\end{lemma}
\begin{proof}
The subarray of $A'$ begins with $\bot$. All values of $A$ are larger, so we can put this $\bot$ in front of any increasing subsequence of $A[l..r]$, also of the empty one. Conversely, an increasing subsequence of $A'[2l-1..2r]$ contains $\bot$ at most once, because it increases strictly. Without it, it is an increasing subsequence of $A[l..r]$.
\end{proof}

A \emph{list} has \emph{places}, and each of them holds an integer or is empty. An \emph{update} assigns an integer to a place, empties a place, inserts a new place in front of any place or at the end, or deletes a place. A query $(l,r)$ asks for the LIS of the places $l,\dots,r$.

\begin{corollary}[Lists]\label{cor:lists}
\Cref{thm:main,cor:third,thm:one-level,thm:above-third} also hold for lists that never have more than $n$ places, with the updates ``assign to a place'', ``empty a place'', ``insert a place'' and ``delete a place'' instead of assignments.
\end{corollary}
\begin{proof}
We keep the places in the file of \cref{lem:file}, now in the order of the list. A place is stored with its integer or with a mark that says that it is empty. The proof of \cref{lem:file} uses keys only to find where a new element belongs, and here this is given. So the file has $X$ slots with $n\le X\le12n$, it is built in $\tO(n)$ time, and the first $t$ insertions and deletions change $\tO(t)$ slots, but a single one at most $4X$. The file gives them as a list, with their new contents. To assign to a place or to empty it changes one slot. The slots are an array of $X$ positions, some of them empty. For this array we take the array $A'$ of \cref{lem:two-cells}, with $2X$ positions. To change one slot is one assignment in $A'$. A query for the places $l,\dots,r$ is one for the slots from that of $l$ to that of $r$, because between them there are only these places and empty slots. The two slots are found in $\lle1$ time.

\emph{Bounds.} For \cref{thm:main} let $\alpha'=\alpha-\min(\frac\alpha2,\frac\varepsilon4)$. We use the structure for $2X$ in place of $n$, $\alpha'$ in place of $\alpha$ and $\varepsilon/2$ in place of $\varepsilon$. As $2X\le24n$, its bounds grow only by a constant factor. The first $t$ updates are $\tO(t)$ assignments. They take $\tO(t\,n^{\alpha'})=O(t\,n^\alpha)$ time. A query takes $O(n^{\beta(\alpha')+\varepsilon/2})=O(n^{\beta(\alpha)+\varepsilon})$ time, since $\beta(\alpha')\le\beta(\alpha)+2(\alpha-\alpha')$. \Cref{cor:third} is the case $\alpha=\frac13$. For \cref{thm:one-level} we use $2X$ in place of $n$ and $\min(5S,2X)$ in place of $S$. This number is at least $\sqrt{2X}$, because $\sqrt{2X}\le\sqrt{24n}\le5S$. The bound for a query becomes $\sqrt{2X/\min(5S,2X)}\le\max(\sqrt{24n/(5S)},1)=O(\sqrt{n/S})$, and the factor $\tO(1)$ for the updates only makes $\kappa$ larger. The same works for \cref{thm:above-third}, since $(2X)^{1/3+\varepsilon}\le(24n)^{1/3+\varepsilon}\le5n^{1/3+\varepsilon}\le5S$ for $\varepsilon\le\frac16$.

\emph{Answers.} An adversary for the list gives one for $A'$: from an answer $k$ for $A'$ it computes the answer $\max(0,k-1)$ for the list, and it makes the assignments that belong to the next update. We use $B+2$ in place of $B$. This is enough: $t\le n^B$ operations on the list are at most $4Xt\le(2X)^{B+2}$ operations on $A'$, and an error has probability at most $(2X)^{-(B+2)}\le n^{-B}$.
\end{proof}

\begin{corollary}[Lists of any length]\label{cor:growth}
\Cref{cor:lists} for \cref{thm:main} holds for lists that have at most $n$ places at the start and no bound later, if we replace $n$ by the larger one of $n$ and the present number of places in the bounds for time and space. The number of operations is still at most $n^B$. The preprocessing and the first $t$ updates together take at most $O(n^{1+\varepsilon})$ time more than the sum of the bounds of these updates, where the bound for an update with $\xi$ in place of $n$ is $O(\xi^\alpha)$. The structure is built again from time to time, and every build draws $\polylog n$ new random bits.
\end{corollary}
\begin{proof}
Let $\xi$ be the larger one of $n$ and the number of places at the start. We build the structure of \cref{cor:lists} for lists with at most $2\xi$ places. After $\lfloor\xi/2\rfloor+1$ insertions and deletions we forget everything but the list and build anew, with the $\xi$ of this moment. Until then the number of places is at most $\xi+\lfloor\xi/2\rfloor+1\le2\xi$. It falls by at most $\xi/2+1$, so $\xi$ is always at most a constant times the larger one of $n$ and the present number of places. We may assume $\varepsilon\le\alpha$, since a smaller $\varepsilon$ gives a stronger claim. A later build takes $O(\xi^{1+\varepsilon})$ time. This is $O(\xi^\varepsilon)=O(\xi^\alpha)$ for each insertion and deletion since the last build, so it is within the bound for these updates. The first build is the preprocessing; it is paid by the term $n^{1+\varepsilon}$.

The number of places is at most $n+n^B$, so each build draws $\polylog n$ random bits. We use $2B$ in place of $B$; then $n^B\le(2\xi)^{2B}$, so one structure may be used for all remaining operations. Fix everything that happened before a build. Then its list is fixed, and the operations that follow come from an adversary that sees only the answers. So this structure gives a wrong answer with probability at most $(2\xi)^{-2B}\le(2n)^{-2B}$. There are at most $n^B+1\le2n^B$ builds, so some answer is wrong with probability at most $2n^B(2n)^{-2B}\le n^{-B}$.
\end{proof}

\section{What is machine-checked}\label{sec:formal}
The main theorems and the corollaries of this paper are proved in Lean~4 with Mathlib. The Lean theorems are about programs that are written down in Lean and count their own steps. For \cref{thm:below}, and so for $\alpha\le\frac12$ in \cref{thm:main}, this is \lean{thePieces}. It follows \crefrange{sec:file}{sec:rates}, up to the differences below. For \cref{thm:one-level}, and so for $\alpha>\frac12$, it is \lean{tradeText}, a structure as in \cref{sec:one-level}. For small $n$ every answer is computed from scratch. The theorems have no unproved hypotheses, and they use no axioms beyond the three standard ones of Lean. The right answer to a query is defined by brute force. AI systems wrote the Lean proofs. The conditional optimality argument in \cref{rem:omv} is outside this formalisation.

\paragraph{The theorems.}\begingroup\emergencystretch=3em  \Cref{thm:main} is \lean{the_curve_uniform}; \cref{cor:third} is \lean{the_third_uniform}, \cref{thm:one-level} is \lean{one_level}, \cref{thm:below} is \lean{the_below_uniform}, and \cref{thm:above-third} is \lean{the_above_uniform}. \Cref{cor:lists} is \lean{the_lists_uniform}, \lean{the_third_lists_uniform} and \lean{the_above_lists_uniform}, and \cref{cor:growth} is \lean{the_grow_uniform}. All these names are in \lean{RangeLIS.Short}. For \cref{thm:one-level}, \cref{cor:lists} is \lean{RangeLIS.PaperText.XGap.list_trade}. The best place to begin reading is \lean{the_plain_uniform}, with \cref{thm:main} in elementary words. \Cref{tab:lean} says what is in the theorems. The file \lean{SHORT.md} of the library lists all numbered statements with their Lean names and the differences.\par\endgroup

\Cref{lem:static-scores,lem:general}, which we cite from the companion paper, are proved in the same library. There is also a second proof of \cref{thm:main}, by a longer algorithm: \lean{RangeLIS.Curve.curve_text}. It shares \cref{thm:one-level}, the limits of \cref{sec:limits} and most of \crefrange{sec:prelim}{sec:maxima} with this one, but not \crefrange{sec:rows}{sec:units}.

\begin{table}[ht]\centering
\small\setlength{\tabcolsep}{5pt}\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.60\linewidth}>{\raggedright\arraybackslash}p{0.355\linewidth}@{}}\toprule
Claim of \cref{thm:main,thm:above-third} & Lean\\\midrule
With probability at least $1-n^{-B}$ all answers to $t\le n^B$ operations are right, for each adversary that is a function of the earlier answers; all $n\ge2$ & in the theorem\\
The same if the adversary also draws random bits & average over these bits; not formal\\
Time of the preprocessing, of every query and of the assignments of every prefix, for every outcome of the random bits & in the theorem, in steps\\
Space at every moment, for every outcome & in the theorem: array cells plus steps\\
There are $\polylog n$ random bits & in the theorem\\
They are drawn once; the values are only compared and copied & by reading\\
A step is a constant number of operations of a word RAM & by reading\\
All other stored numbers have $O(\log n)$ bits & only in part, for \cref{thm:main}: \lean{the_sized_uniform}\\\bottomrule
\end{tabular}
\caption{What is proved in Lean and what is not. ``By reading'': only AI systems have read the program for this.}\label{tab:lean}
\end{table}

\paragraph{Where text and Lean differ.}
\begin{itemize}[nosep]
\item \emph{Lemmas.} These differences do not weaken the theorems above, which have no unproved hypotheses. They matter only to a reader who compares single lemmas. In Lean \cref{thm:calc} speaks of helpers that all have the same rates for flags and price. So do \cref{lem:group-points,lem:group-boxes,lem:group-intervals}. \Cref{lem:recurrence} is proved with the sums of \cref{thm:calc} as a hypothesis, which no Lean theorem supplies; the main theorem uses a version for rates. In \cref{lem:group-points,lem:group-boxes,lem:group-intervals} it is a hypothesis that three quarters of the layers can be used; \cref{thm:calc} supplies it. \Cref{lem:fixed} is proved under the conditions~\eqref{eq:sizes} and for at most $S/(2g)$ sources, which is all that we use, \cref{lem:cells,lem:terms} if $M$ divides $V$ and $V$ is the same in the whole tree, \cref{lem:small} with the sum over all terms for at most $S^2$ points, as in the units, and \cref{lem:cold} with one more assumption, which is not needed where we use the lemma. In \cref{lem:sweep} there may be one rectangle more. \Cref{lem:fixed,lem:inputs} are proved for dense samples only. \Cref{lem:units,lem:suspend,lem:assignments} are there in parts; the rest of them is inside other proofs. The second half of \cref{lem:structure-time} is not a theorem of its own.
\item \emph{Epochs.} An epoch has $S\lceil n/S^2\rceil$ events in Lean. Dates count all events since the start, and what an assignment does not use of its limit may also be used in later epochs. So these numbers have $O(\log n)$ bits for $t\le n^B$, but not for every $t$. Of the tests in \cref{sec:limits}, the program has only the limits of the steps.
\item \emph{Constants.} Lean proves only that good constants exist: ten natural numbers that depend on $\alpha$, $\varepsilon$ and $B$, but not on $n$. One program, \lean{theCurve}, works for all $n$. In the preprocessing it computes $S$, $g$ and all limits from $n$, and these steps are counted. Its $S$ is a power of two within a factor $4$ of a rational power of $n$. In \cref{thm:below,thm:above-third,thm:one-level}, $S$ is an input. The logarithm of a number that is polynomial in $n$, and a power of two of this size, count as one step. For lists, $\bot$ is a given integer below all values.
\end{itemize}

\paragraph{What is trusted.} There is no machine in these theorems. A program that computes every answer by brute force and does not count this work satisfies the same bounds, and Lean proves this, too. So the theorems say something about time only together with the text of the program. A reader has to check that a step pays for a constant number of operations, that arrays are changed in place and never read in a state from before such a change, that stored functions use only values that a machine can keep, and that numbers stay small.

\paragraph{How it was checked.} All checks were made by AI systems and by programs that they wrote. They do not replace a human reader.
\begin{itemize}[nosep]
\item \emph{Proofs.} The checker of Lean accepted a build of the $438$ files of this proof from nothing; Mathlib and the older parts of the library had been built before. Three other checkers, \lean{nanoda}, \lean{con-leche} and \lean{con-ron}, accepted $93$ theorems with everything that they use. Among them are all theorems that this section names, except \lean{curve_text}, which the same three accepted in an earlier check.
\item \emph{Work that is not counted.} One program reads the compiled definitions with everything that they call, and refuses all work that is not paid, except what is on a list with reasons. Another one looks for arrays that are read in an old state. The first one accepts all $565$ programs, but the reasons on the list were judged only by AI systems that read them. It refused all $22$ planted false programs. The second one refused all $17$, and in our program it names $68$ places to look at. A system that had written none of the proofs read them all, and none is an error.
\item \emph{Work that is counted.} The parts of the program were run on small inputs, and their steps were compared with bounds computed separately. All parts kept their bounds, and $33$ planted programs that do too much work were refused. Most parts were run alone, with the prices of the parts inside them taken from the contracts.
\item \emph{Numbers.} For $n$ above a constant, \lean{the_sized_uniform} bounds most numbers that are stored between operations. The numbers computed at the start are at most $(n+2)^e$ with a constant $e$. If $\alpha>\frac12$, this holds for all numbers of the structure. If $\alpha\le\frac12$, those in the file and in the outer frame are at most $(n+t+2)^e$ after $t$ operations. Both hold for all $t$ and all random bits. In the groups of all levels the second bound holds for all $t\le n^B$ with probability at least $1-n^{-B}$. Not covered are the values of the array, stored functions, numbers used only during one operation, the lists of changed rectangles and the old versions inside a leaf unit, and in a low calculation what it keeps of the terms besides their rectangles, and the numbers of the items. These were only looked at by a reader.
\item \emph{Readers.} Two AI systems that had written none of the proofs read the result. One compared the final theorems, with the one about the sizes of numbers, and most of the numbered lemmas with this paper; the other one read all definitions that the program reaches. No uncounted work was found that would change a bound. Neither of them reviewed the proofs; for these we rely on the checkers. Four AI systems that had not written the text read all of it, each an earlier version. The third one found a wrong step in the proof of \cref{lem:suspend}: some events were not counted. It is repaired; the Lean proof did not have this error. The fourth one found no wrong step in the version that it read. Google's Gemini then checked \crefrange{sec:rows}{sec:rates} line by line and found small slips, which are repaired. The fourth one then read the changes that followed, and found no wrong step in them. Some sentences of this section are newer. No human has read the text or the Lean proofs yet.
\item \emph{Tests against brute force.} They say nothing about large $n$ or the real constants. A separate program runs the whole recursion of the text with toy numbers, mostly for $n\le32$ and up to five calculations deep. It computes the desk at each save by brute force, takes the maxima of \cref{lem:old-row,lem:one-column} directly, leaves out \cref{lem:compress}, and has no high terms in leaf units. So it tests how the parts fit together, and not \cref{lem:renew,lem:sweep} or the time. It gave $40\,508$ answers, and none was wrong. Of seven planted errors it noticed six. The seventh accepts a number in \cref{lem:group-boxes} already if one layer returns it. But an example in Lean, \lean{vote_sharp}, shows that $\eta Q$ equal votes can be wrong. The parts of the Lean program were also run alone on small inputs, and gave no wrong value after the last repairs. The whole Lean program for the groups was also run, with small numbers in place of its constants, and so with very few random layers. Then all layers can miss a pair, and the theorem does not exclude this. With tables in place of the legs and the low rectangles, one of $511\,768$ answers was wrong. With every part real, four were wrong in $69$ histories; but in the larger ones a part gets the right values of the parts inside it, because full runs take too long. Smaller batches had $25$ more wrong answers. A separate program confirmed that in all these cases every layer misses the pair. With dense layers, and tables for the legs, the histories of the first five gave no wrong answer. One question took up to $3.6\cdot10^9$ steps at $n=8$.
\end{itemize}

\paragraph{Where it is.} The Lean project, which also holds the proofs of the companion paper, is at \url{https://github.com/Matistjati/dynamic-lis}, version \texttt{v1}.

\section{Open problems}\label{sec:open}
\begin{enumerate}[nosep]
\item \textbf{Only logarithms.} Can the factor $n^\varepsilon$ in \cref{thm:main} be replaced by a power of $\log n$ also for $\alpha\le\frac13$? For $\alpha>\frac13$ it can (\cref{thm:above-third}), with an exponent that grows without bound when $\alpha$ tends to $\frac13$. For $\alpha\le\frac13$ the depth of our recursion grows when $\varepsilon$ gets smaller, and every level costs one more fixed power of $\log n$. We have not checked what happens if $\varepsilon$ tends to $0$ with $n$.
\item \textbf{Worst-case assignments.} Our bound for assignments is amortised, for two reasons: a single assignment may move many elements of the sorted file, and saves, replacements of units and epochs are paid for by earlier events but carried out at once when they are due. The same holds for insertions and deletions (\cref{cor:lists}). This paper gives no worst-case bound below the time for computing everything again.
\item \textbf{No random bits.} The sampled ranks are the only place where random bits are used. This paper gives no deterministic structure with the exponents of \cref{thm:main}. It also gives no structure with random bits that is always right and only fast in expectation.
\end{enumerate}
\paragraph{The whole array.}
If only $\LIS(A[1..n])$ is wanted after every assignment, the companion paper has a structure with $\tO(n^{1/3})$ time~\cite[Theorem~1.1]{AnderssonWhole26}, and under OMv it excludes exponents below $\frac15$~\cite[Theorem~11.1, Remark~1.2]{AnderssonWhole26}.
Can the gap between $\frac15$ and $\frac13$ be made smaller?

\paragraph{Acknowledgements.}
This is independent work, done outside any course and unsupervised. Thanks to Harry Zhang for donating some spare tokens.

{\footnotesize
\bibliographystyle{plainurl}
\bibliography{refs}
}

\appendix
\crefalias{section}{appendix}
\small
{\footnotesize\section{Symbols}\label{app:symbols}
\begin{multicols}{2}\raggedcolumns\raggedright\setlength{\parindent}{0pt}\setlength{\parskip}{0pt plus .5pt}
\newcommand{\sy}[2]{$#1$: #2\par}
\sy{A[h],\ h,\ y}{array, position, value}
\sy{n,\ \Lg}{length, $\lceil\log_2(64(n+2))\rceil$}
\sy{X}{number of slots}
\sy{c=(c_1,c_2),\ \cs}{point, point that appears or disappears}
\sy{u,\ v,\ \ch(u,v)}{vertices, score}
\sy{(a,b],\ T,\ T_0,\ T_f}{slab, transfer, at birth, of group $f$}
\sy{x,\ z}{start or site, end}
\sy{\omega,\ \sigma,\ g}{weights, scores, maxima}
\sy{\zeta(s),\ \fx_i}{first column of a row, first site of an input}
\sy{\Pat,\ \underline s,\overline s,\underline z,\overline z}{patch and its ends}
\sy{\Xs,\ \Zs,\ \Is}{interval of sites (rows), of ends, of pivots}
\sy{\alpha,\ \beta(\alpha),\ \varepsilon,\ B}{exponents and numbers of \cref{thm:main}}
\sy{c}{exponent of $g$ in \cref{thm:below}; also a helper}
\sy{\kappa,\ K}{constant exponent, $\Lg^{\kappa(h+1)}$}
\sy{t}{number of operations; in bounds for the time number of assignments; number of groups}
\sy{\tau,\ \tau_0}{date, last save}
\sy{k}{events or patches between two dates}
\sy{\ell,\ \nu}{length of a list, number of runs}
\sy{\varDelta}{present minus old}
\sy{C,\ P}{number of flags, price of a list}
\sy{S,\ R,\ E}{amortised budget of an event, $\lceil n/S^2\rceil$, events of an epoch}
\sy{g,\ h}{number of groups, of levels}
\sy{D}{events of a period, $g^2R$}
\sy{x,\ u}{size of a unit; lifetime $ux$, $u=\lfloor S/M\rfloor$ (\cref{sec:units})}
\sy{M,\ \delta,\ \eta}{$256\Lg^6$, $1/M$, $\Lg^{-3}$}
\sy{V,\ V'}{threshold of low scores, bound for them later}
\sy{[h_-,h_+],\ \mu}{node of heights, its division}
\sy{\Lambda,\ m,\ m_*}{score of a rectangle at birth; numbers of points, of the span}
\sy{\chi_\gamma,\ Q,\ B_0}{random number, number of layers, $\lceil B\rceil$}
\sy{p,\ W,\ \fl,\ \sleg}{pivot (or number of sources), pivots of a layer, first and second leg}
\sy{\Omega}{slope for pairs that are not feasible}
\sy{\slk,\ \con,\ \wit,\ \hat\omega}{slack, contact, witness of a row, largest harmless weight}
\sy{\mathcal W,\ \mathcal W^\circ}{present and old hull}
\sy{H_j,\ D_j,\ K_j,\ q_j,\ s_j}{old row, change, present row, old winner, best row (\cref{lem:old-row})}
\sy{\mathcal P,\ \mathcal Q,\ \Phi,\ \lambda}{intervals of a block, potential, depth of a trial}
\sy{i,\ f_i,\ F^f_i}{name, first cut, profile behind group $f$}
\sy{w_i,\ g_i}{first and second product of a layer}
\sy{p_-,\ p_+}{edge contacts}
\sy{k_{\mathrm t},\ k_c,\ C_c,\ P_c}{changes in a term; events, flags, price of a helper}
\sy{\dv}{divider profile}
\sy{\ell_*}{$\lceil\sqrt{n/S}\,\rceil$}
\sy{\circ}{at the last save (old date)}
\end{multicols}
\par}
\end{document}